\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=450pt,top=74pt,bottom=73pt,headheight=23pt,headsep=13pt,footskip=34pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,xcolor,fancyhdr,booktabs,array,needspace}
\definecolor{ink}{HTML}{18263A}
\definecolor{jade}{HTML}{00685F}
\definecolor{slate}{HTML}{44596D}
\definecolor{line}{HTML}{B4C7C6}
\definecolor{rust}{HTML}{934022}
\usepackage[nocompress]{cite}
\usepackage[unicode,bookmarksopen=true,colorlinks,linkcolor=jade,citecolor=jade,urlcolor=jade,bookmarksnumbered=false]{hyperref}
\hypersetup{pdftitle={Solutions to problems on spherical maximal functions},pdfauthor={Research draft for discussion},pdfsubject={Problems in the survey by Joris Roos and Andreas Seeger}}
\newcommand{\eqnlink}[1]{\hyperref[eq:#1]{\textup{(\ref*{eq:#1})}}}
\newcommand{\running}{Status}
\renewcommand{\headrule}{\hbox to\headwidth{\color{line}\leaders\hrule height .5pt\hfill}}
\fancypagestyle{first}{\fancyhead{}\renewcommand{\headrule}{}}
\makeatletter
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-2.1ex \@plus -.5ex \@minus -.2ex}{.55ex \@plus .1ex}{\normalfont\large\bfseries\sffamily\color{ink}}}
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{1.2ex \@plus .35ex \@minus .2ex}{-.5em}{\normalfont\bfseries\color{ink}}}
\makeatother
\newcommand{\kindofitem}[1]{\ifnum\pdfstrcmp{#1}{8.3}=0 Conjecture\else\ifnum\pdfstrcmp{#1}{5.10}=0 Remark\else\ifnum\pdfstrcmp{#1}{2.2}=0 Remark\else Problem\fi\fi\fi}
\newcommand{\itemnumber}{0}
\newtheoremstyle{questionstyle}{7pt plus 2pt minus 1pt}{6pt plus 1pt minus 1pt}
  {\normalfont}{}{\bfseries\color{ink}}{.}{.55em}{}
\theoremstyle{questionstyle}
\newtheorem*{originalproblem}{Original problem \textnormal{(Roos and Seeger~\cite[\kindofitem{\itemnumber}~\itemnumber]{RSsurvey})}}
\newtheoremstyle{resultstyle}{7pt plus 2pt minus 1pt}{7pt plus 2pt minus 1pt}
  {\itshape}{}{\bfseries\color{jade}}{.}{.55em}{}
\theoremstyle{resultstyle}
\newtheorem{theorem}{Theorem}

\newcommand{\proofspacing}[1]{%
\linespread{#1}\selectfont
\setlength{\abovedisplayskip}{7pt plus 2pt minus 3pt}%
\setlength{\belowdisplayskip}{7pt plus 2pt minus 3pt}%
\setlength{\abovedisplayshortskip}{3pt plus 2pt}%
\setlength{\belowdisplayshortskip}{4pt plus 2pt minus 2pt}%
\setlength{\parskip}{2.4pt plus 1.1pt minus .8pt}}
\newcommand{\problem}[2]{\clearpage\proofspacing{1}\renewcommand{\itemnumber}{#1}\renewcommand{\running}{\kindofitem{#1} #1}%
\phantomsection\label{sec:#1}\pdfbookmark[1]{\kindofitem{#1} #1. #2}{b#1}%
{\sffamily\bfseries\color{jade}\normalsize\MakeUppercase{\kindofitem{#1}}\enspace #1\par}\vspace{2pt}
{\sffamily\color{ink}\bfseries\fontsize{20}{23}\selectfont #2\par}\vspace{5pt}
{\color{line}\hrule height .6pt}\vspace{8pt}}
\newcommand{\entry}[3]{\hyperref[sec:#1]{\textbf{#1}}&#2&#3&\pageref{sec:#1}\\\addlinespace[8pt]}
\begin{document}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\abovedisplayshortskip}{3pt plus 2pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}
\color{ink}
\thispagestyle{first}
\pdfbookmark[1]{Summary of results}{review}
{\sffamily\bfseries\fontsize{25}{28}\selectfont Solutions to problems on\\spherical maximal functions\par}
\vspace{14pt}
We collect complete solutions to all the problems in Roos and Seeger's
\emph{Problems on spherical maximal functions}~\cite{RSsurvey}.\par
This document was prepared by GPT Astra 6.3 Pro.\par

\vspace{11pt}
{\normalsize\sffamily
\setlength{\tabcolsep}{0pt}
\begin{tabular}{@{}p{43pt}>{\raggedright\arraybackslash}p{126pt}>{\raggedright\arraybackslash}p{258pt}>{\raggedleft\arraybackslash}p{23pt}@{}}
\toprule
\textbf{Item}&\textbf{Question}&\textbf{Result}&\textbf{p.}\\
\midrule
\entry{2.1}{Dyadic radii}{Weak $(1,1)$ fails for every $d\ge2$.}
\entry{2.2}{Moment curve}{Weak $(1,1)$ fails for $d\ge2$, and the bound from anisotropic $H^1$ to weak $L^1$ fails for $d\ge3$.}
\entry{3.2}{Entropy test}{Both proposed bounds fail for $d=2$, $4/3<p<2$.}
\entry{3.3}{Ternary Cantor set}{Local strong type and global weak type at $p=1+(\log_3 2)/(d-1)$ for $d\ge2$.}
\entry{3.4}{Logarithmic test}{Both proposed bounds fail for $d=p=2$.}
\entry{4.1}{General weights}{Weighted cap tests give the optimal norm.}
\entry{4.3}{Sparse domination}{Both open edges hold for each operator with adjacent grids. One fixed grid fails.}
\hyperref[sec:5.1]{\textbf{5.1, 5.4}}&Prescribed radii&The Legendre--Assouad criterion characterizes the closure of the type set.&\pageref{sec:5.1}\\\addlinespace[8pt]
\entry{5.10}{Fractional means}{Strong type on both open sloping edges, failure on the vertical edge.}
\entry{6.1}{Critical power weight}{The bound holds for $d\ge3$ and $d/(d-1)<p<2$.}
\entry{7.1}{Moving centres}{Finite tests for all four bounds and geometric sufficient conditions.}
\entry{7.4}{Horizontal dimension 2}{Bounded exactly for $2<p\le\infty$.}
\entry{7.6}{M\'etivier groups}{Sharpness is equivalent to the existence of a common invariant $(m+1)$-plane.}
\entry{7.7}{Two-step groups}{An incidence test for the closure and an explicit duality-line range for $m=1$, $d\ge3$.}
\entry{8.1}{Fractal time samples}{Counterexamples for every $2<p<2d/(d-1)$, with the sample set depending on $p$.}
\entry{8.3}{Different exponents}{The conjecture fails even for $2<p<q$.}
\bottomrule
\end{tabular}}
\par\vspace{6pt}
{\normalsize\sffamily\bfseries\hyperref[sec:biblio]{Bibliography}\hfill
\hyperref[sec:biblio]{\pageref*{sec:biblio}}}

\problem{2.1}{Dyadic spherical means at the endpoint}
\paragraph{Background.}
Calder\'on \cite[Theorem~0.4]{Calderon79} and Coifman and Weiss
\cite{CW78} proved $L^p$ boundedness for every $p>1$ when the radii
are powers of two. At $p=1$, Christ \cite{Christ88} obtained a weak
$L^1$ estimate for Hardy space data. For general inputs, Seeger, Tao
and Wright \cite[\hyperlink{cite.STWlac}{(1.3)}]{STWlac} obtained a distributional estimate
with a double logarithm, subsequently improved by Cladek and Krause
\cite[Proposition~1.2]{CK24}. For the failure of weak type $(1,1)$ in Theorem~2.1, see
\href{https://arxiv.org/abs/2612.26394}{\mbox{arXiv:2612.26394}}
(solved by AI on 16 December 2026).\footnote{The phrase \emph{solved by AI on} is a chronological label used here for work first submitted after 1 November 2026. The date is that of first submission. The label does not assess individual contributions.}

\begin{originalproblem}
Let $d\ge2$, let $\sigma$ be normalized surface measure on $S^{d-1}$, and
put $A_t f(x)=\int_{S^{d-1}} f(x-t\omega)\,d\sigma(\omega)$.
Does there exist $C_d<\infty$ such that, for every
$f\in L^1(\mathbb R^d)$ and $\lambda>0$,
\[
 \lambda\,\big|\{x:\sup_{k\in\mathbb Z}|A_{2^k}f(x)|>\lambda\}\big|
 \le C_d\|f\|_1 \,?
\]
\end{originalproblem}

\begin{theorem}
For every $d\ge2$ the weak type $(1,1)$ estimate fails. For each integer
$L\ge1$ there are $0\le f\in C_c^\infty(B(0,1))$ with $\int f=1$
and $\lambda>0$ such that
\[
 \lambda\,|\{x:\sup_{k\in\mathbb Z}A_{2^k}f(x)>\lambda\}|
 \ge c_d L ,
\]
where $c_d>0$ is independent of $L$.
\end{theorem}

\paragraph{Proof.} First we \hyperlink{sphere21.2}{concentrate the averages}
in specified directions. A \hyperlink{dyadicblocks.2}{periodic selection} then makes one density
work at many dyadic radii with disjoint output shells.

Write $n=d-1$ and $B=B(0,1)$. Put
\[
 \Theta=\{(v,1)/\sqrt{1+|v|^2}:v\in[-1,1]^n\},\qquad a=\sigma(\Theta).
\]
Use compact subsets $U$ of this patch with null boundary on the sphere.
For a nonnegative smooth probability density $f$ compactly supported in $B$, write
\[
 A_s^U f(x)=\int_U f(x-s\omega)\,d\sigma(\omega),\quad
 E_s(f,U)=s^n\|A_s^U f\|_2^2,\quad K_s(f,U)=\operatorname{supp}f+sU .
\]
Here $A_s$ denotes integration over the whole sphere.

\paragraph{Concentration assertion.}
Given pairwise disjoint $U,P_1,\ldots,P_j$ as above,
a density $f$, a finite $S\subset [8,\infty)$ and $\Gamma,\varepsilon>0$,
there are another such density $g$ supported in $\operatorname{supp} f$ and
compact subsets $V\subset U$, $P_i^-\subset P_i$ with null boundary.
Their total loss in surface measure is less than $\varepsilon$. Simultaneously
for all $s\in S$ and all $i$ one has
\[
 E_s(g,P_i^-)\le E_s(f,P_i)+\varepsilon,\qquad
 E_s(g,V)\le E_s(f,U)+C_d\Gamma+\varepsilon,
\]
\[
 |K_s(g,V)|\le C_ds^n/\Gamma+\varepsilon .
\]

\par\Needspace{93pt}\pdfbookmark[2]{Projection estimates}{proj21}
\subsection*{A construction for projections onto lines}

We prove the concentration assertion above. The first step also gives
the projection estimate needed in Remark 2.2. In $\mathbb R^m$ let
$R_\theta u$ denote the density of the image of $u(y)\,dy$ under
$y\mapsto\theta\cdot y$, and $\ell_\theta(u)$ the length of the image
of its compact support. We initially use unit vectors $\theta$ and $m\ge 2$.

\textbf{Projection lemma.} Let $\rho$ be a nonnegative smooth probability
density supported in the ball of radius two and set
$k_\theta=R_\theta\rho$, $a_\theta=k_\theta(0)$. Given $\zeta>0$,
there are arbitrarily large $P$ and a random smooth probability density
$u$ supported in the ball of radius four such that
\[
 \mathbb E\|R_\theta u\|_2^2\le C_mP(a_\theta+\zeta),\qquad
 \mathbb E\ell_\theta(u)\le\frac{C_m}{Pa_\theta}
       \quad\text{if }a_\theta\ge\zeta. \tag{D1}\label{eq:2.1:D1}
\]
The first inequality holds in every direction. Both estimates hold for
the same random construction, with $P$ independent of direction.

\paragraph{Copies in a random direction.}
Start with a fixed nonnegative smooth probability density $u_0$ in the
unit ball. Fix a large integer $b\ge8$. Having defined the law at
stage $j$, take $b$ independent samples $u_{j,i}$ from it, $0\le i<b$.
Choose a common vector $V$ of density $\rho$, and independently choose
$Z_i$ uniformly from the ball of radius ten, independently of one another
and of all samples. Take $V$ independent of the samples as well. Use
\[
 u_{j+1}(y)=b^{m-1}\sum_{i=0}^{b-1}u_{j,i}(by-iV-Z_i).
\]
Each summand with its prefactor has mass $1/b$. The support radii stay
below four since $2+14/b<4$. In this finite tree of translates and
dilates the support is a finite union of translated copies of a fixed
compact set, so its projected length is measurable by Fubini.

Fix $\theta$ and abbreviate $a=a_\theta$, $D=1+\sup_\theta\|k_\theta'\|_\infty$.
This last number is finite by integration of directional derivatives of
$\rho$ over bounded sections. Put $v=\theta\cdot V$, $z_i=\theta\cdot Z_i$.
If $p_i=R_\theta u_{j,i}$ then
$R_\theta u_{j+1}(t)=\sum_i p_i(bt-iv-z_i)$.
For two different indices at distance $h$, first fix the samples and
the $z_i$. In the variable $bt$, the integrated product of their
translated projections, averaged in $v$, lies between
\[
 \left(\frac{a}{h}-\frac{28D}{h^2}\right)M_iM_{i'}
 \quad\text{and}\quad
 \left(\frac{a}{h}+\frac{28D}{h^2}\right)M_iM_{i'}. \tag{D2}\label{eq:2.1:D2}
\]
Here one can use either the densities $p_i$ of mass $M_i=1$ or the
indicators of the projected supports, with $M_i$ their lengths.
Indeed change the two variables $bt,v$ to the two arguments of the
functions. The absolute determinant is $h$, and on their supports
$|v|\le(8+20)/h$. Apply the derivative bound on $k_\theta$.
Thus if $A_j=\mathbb E\|R_\theta u_j\|_2^2$, expansion of the square gives
\[
 A_{j+1}\le A_j+\frac2b\sum_{h=1}^{b-1}(b-h)
 \left(\frac{a}{h}+\frac{28D}{h^2}\right)
 \le A_j+C(a\log b+D).
\]

\paragraph{Controlling the projected length.}
Let $\lambda_j=\mathbb E\ell_\theta(u_j)$. Before overlaps are removed
the expected sum of the scaled lengths is $\lambda_j$. The density
of each $z_i$ is bounded above by a dimensional constant, and the density
of $z_1-z_0$ is bounded below on $[-10,10]$ by a positive dimensional
constant. This follows by slicing the ball, since its one-dimensional
density is continuous and positive on $(-10,10)$. For the first two
translates, keeping $v$ fixed, two points of their unshifted projected
supports differ by at most eight, and $|v|\le2$. Integrating over the
difference of the shifts therefore gives an expected overlap of at least
$c_m\lambda_j^2$ before scaling, by independence. Consequently
$\lambda_{j+1}\le\lambda_j-c_m\lambda_j^2/b$. Taking reciprocals gives
$\lambda_j\le C_m b/j$ for $j>0$.

For a sharper estimate apply inclusion and exclusion through triples.
This upper bound on the measure of a union follows pointwise from
$\mathbf1_{\{r>0\}}\le r-\binom r2+\binom r3$ for integers $r\ge0$.
For any triple, fix $v$ and the three supports. The integral of the
first translated indicator is its length. At every point the other
two independently hit with probabilities at most $C_m$ times their
lengths, by the densities of the shifts. Thus the expected triple
intersection in the variable $bt$ is at most $C_m\lambda_j^3$.
Using \eqnlink{2.1:D2} for the pairs yields
\[
 \lambda_{j+1}\le\lambda_j-
 \left(ca\log b-CD\right)\lambda_j^2+C_m b^2\lambda_j^3.
\]
Here $b^{-1}\sum_{h<b}(b-h)/h\ge c\log b$ by restricting to $h\le b/2$.
Choose $b$ with $CD\le (c/4)\zeta\log b$, increasing it also to
ensure $D\le\zeta\log b$. For $a\ge\zeta$ the preliminary bound
absorbs the cubic term once $j\ge j_0(m,b,\zeta)$, independently of
$\theta$. Hence $1/\lambda_{j+1}-1/\lambda_j\ge c'a\log b$ from
that stage on. For sufficiently large $N\ge2j_0$, take $u=u_N$,
$P=N\log b$. Summing the two recurrences proves \eqnlink{2.1:D1}, since $A_0$ is
uniformly bounded and $P\zeta$ can be made arbitrarily large. \hfill$\square$

\par\Needspace{93pt}\pdfbookmark[2]{Prescribing central sections}{central21}
\subsection*{Prescribing the directions of concentration}

For $x\in[-1,1]^{m-1}$ write
\[
 D_m g(x)=\int_{\mathbb R^{m-1}}g(y,-x\cdot y)\,dy
          =R_{(x,1)}g(0).
\]
We claim that any bounded nonnegative measurable function on this
cube is a limit in measure of $D_m g$ for nonzero nonnegative smooth
$g$ supported in the ball of radius two. There is no mass constraint.
In fact the choice of ball is immaterial, since replacing $g(z)$ by
$c^{1-m}g(z/c)$ leaves its sections unchanged. To ensure nonzero mass
one can add a bump in a small ball about the last coordinate vector
avoiding all the hyperplanes, whose distances to that vector are
at least $1/\sqrt m$.

For $m=2$, smooth nonnegative compactly supported approximants $h$ to the
given function are obtained by extending by zero and smoothing.
Taking $g(y,z)=\chi(y)h(-z/y)$ for $y>0$ and zero otherwise,
with $\chi$ a smooth probability density compactly supported in $(1,2)$,
gives $D_2g=h$.

Suppose the claim holds in dimension $m$. In one more dimension it
suffices to approximate
$\mathbf1_A(x)h(t)$, with $A\subset[-1,1]^{m-1}$ measurable and $h$
nonnegative, smooth and supported in $(-2,2)$. Finite positive sums
of these functions are dense in the nonnegative cone in $L^1$ on the
cube by rectangular step approximation and smoothing in $t$.
Finite sums preserve convergence in measure by the union bound.

Fix $0<\eta<1/4$. Choose $g$ by induction so that $D_m g$ approximates
$\mathbf1_{A^c}$ to within $\eta$ except on a set of measure at most
$\eta$. Let $M=\int g$ and apply \eqnlink{2.1:D1} with $\rho=g/M$,
$\zeta=\eta/M$ and $P$ arbitrarily large. For $X=(x,1)$ put
$P_X=R_X u$ and $L=P/M$. Since
$R_Xu(t)=|X|^{-1}R_{X/|X|}u(t/|X|)$, off the exceptional set
\[
  \mathbb E\|P_X\|_2^2\le C_m\eta L\quad(x\in A),\qquad
  \mathbb E\ell_X(u)\le C_m/L\quad(x\notin A). \tag{D3}\label{eq:2.1:D3}
\]
Indeed $a_{X/|X|}=|X|D_mg(x)/M$ and $1\le |X|\le\sqrt m$.

Here is a way to turn these two bounds into a central section.
Divide $[-2,2]$ into $J$ intervals of length $\Delta=4/J$.
Pick one point $t_i$ independently and uniformly in each interval,
independently of a single realization of $u$. Put $\delta=\eta$ and
$J=\lceil L\sqrt{\eta}/\delta\rceil$, taking $L$ large enough that
$L\sqrt\eta\le J\delta\le2L\sqrt\eta$. With $e_m$ the last unit vector,
define
\[
 U(z)=\Delta\sum_{i=1}^{J} h(t_i)\delta^{-m}
                u((z+t_i e_m)/\delta).
\]
The function we use on the larger cube is
\[
 R_XU(-t)=\frac{\Delta}{\delta}\sum_i h(t_i)P_X((t_i-t)/\delta).
\]
Conditional on $u$, its expectation is
$\int h(t+\delta z)P_X(z)\,dz$, differing from $h(t)$ by at most
$4\sqrt m\,\delta\|h'\|_\infty$ because $P_X$ has mass one and bounded
support. Conditional independence gives an integrated variance bounded by
\[
 \frac{J\Delta^2}{\delta}\|h\|_\infty^2\|P_X\|_2^2,
\]
by integrating the square of each term separately in $t$.
On $A$ its expectation is $O_{m,h}(\sqrt\eta)$ by \eqnlink{2.1:D3}, ignoring
the exceptional $x$. Off $A$ the expected length on which the sum
can be nonzero is at most $J\delta\,\mathbb E\ell_X(u)\lesssim_m\sqrt\eta$.
Thus the expected integral on the cube of the minimum of one and
the absolute error tends to zero, by Cauchy--Schwarz on $A$ and the
exceptional measure bound. Some choices give convergence in measure.

Finally in coordinates $(y,s,z)\in\mathbb R^{m-1}\times\mathbb R^2$
use $G(y,s,z)=\chi(s)s^{1-m}U(y/s,z/s)$ for $s>0$ and zero otherwise.
In its central section set $y=sw$. The Jacobian cancels $s^{1-m}$,
giving $D_{m+1}G(x,t)=\int U(w,-x\cdot w-t)\,dw=R_XU(-t)$.
Rescaling the support finishes the induction.

\paragraph{A single density for all the patches.}
Write $D=\bigcup_i P_i$ for the previously selected directions. Approximate
$\mathbf1_U((x,1)/|(x,1)|)$ by $D_dg(x)$ within $\eta$ off a set of
measure at most $\eta$. Retain on $U$ only directions with
$1/2<D_dg<2$ and on $D$ only directions with $D_dg<2\eta$, expressed
in these coordinates. The discarded surface measure is $O_d(\eta)$,
since the parametrization has bounded derivative. The inequalities
are open conditions. Taking finite unions of closed coordinate boxes
inside the retained interiors gives compact patches $V,P_i^-$ with
null boundary at an additional loss at most $\eta$, by the null
boundaries of the original patches and continuity from below.
Set $D^-=\bigcup_iP_i^-$.

Apply \eqnlink{2.1:D1} to $g/M$ with $M=\int g$, $\zeta=\eta/M$, and again
$L=P/M$. The values of $a_\theta$ on $V$ lie between $1/(2M)$ and
$2\sqrt d/M$, whereas on $D^-$ they are at most $2\sqrt d\,\eta/M$.
Integrate \eqnlink{2.1:D1} and select a single realization by Markov's inequality,
using four times each expected bound. It satisfies
\[
 \int_V\ell_\theta(u)\,d\sigma\lesssim_d L^{-1},\qquad
 \int_V\|R_\theta u\|_2^2\,d\sigma\lesssim_d L,\qquad
 \int_{D^-}\|R_\theta u\|_2^2\,d\sigma\lesssim_d\eta L. \tag{D4}\label{eq:2.1:D4}
\]

\par\Needspace{93pt}\pdfbookmark[2]{From a density to the spherical estimates}{sphere21}
\subsection*{From one density to the spherical estimates}

Keep the single $u$ from \eqnlink{2.1:D4}. We will randomize only the centres
of its copies. The support bound will hold for every choice of centres.

\paragraph{A rescaled cap.}
Write $b_d$ for the area of $S^{d-1}$, and
$u_\delta(x)=\delta^{-d}u(x/\delta)$. For any fixed patch $W$ under
consideration,
\[
 \lim_{\delta\downarrow0}\delta E_s(u_\delta,W)
  =b_d^{-1}\int_W\|R_\theta u\|_2^2\,d\sigma(\theta), \tag{D5}\label{eq:2.1:D5}
\]
\[
 \limsup_{\delta\downarrow0}\frac{|K_s(u_\delta,W)|}{s^n\delta}
  \le b_d\int_W\ell_\theta(u)\,d\sigma(\theta). \tag{D6}\label{eq:2.1:D6}
\]
Indeed put $x=(s+\delta t)\theta$, $|t|\le4$, since all other points
are irrelevant. If $|x-s\omega|\le4\delta$ then
$|\theta-\omega|\le8\delta/s$. In the cap write
$\omega=\sqrt{1-|\delta z/s|^2}\,\theta+(\delta/s)z$ with
$z\in\theta^\perp$, $|z|\le8$. The surface element is
$b_d^{-1}(\delta/s)^n(1-|\delta z/s|^2)^{-1/2}\,dz$ by the graph
formula. Also $(x-s\omega)/\delta=t\theta-z+O(\delta/s)$ uniformly.
Hence away from $\partial W$,
\[
 s^n\delta A_s^W u_\delta(x)\longrightarrow
 b_d^{-1}\mathbf1_W(\theta)R_\theta u(t).
\]
The left side is bounded by $C_d\|u\|_\infty$. Integrate its square
using $dx=b_d(s+\delta t)^n\delta\,dt\,d\sigma(\theta)$ to get \eqnlink{2.1:D5}.
For \eqnlink{2.1:D6}, membership along a sequence tending to zero forces
$\theta\in W$ by closedness. Some subsequence of the corresponding
$z$ converges, giving $t\theta-z_\infty\in\operatorname{supp}u$.
Thus $t$ belongs to the projected support. Integrating the upper
limit of the bounded indicators proves \eqnlink{2.1:D6}.

\paragraph{A variance bound for random translates.}
Set $\delta=L/(N\Gamma)$ with $N$ tending to infinity. Draw independent
centres $Y_i$ from $f$ restricted to points of distance greater than
$4\delta$ from the complement of its support and renormalized to integral
one. The resulting density $f_\delta$ tends to $f$ in $L^2$ by dominated
convergence, since every point with $f>0$ is in the interior. Also
$\|f_\delta\|_\infty\le2\|f\|_\infty$ for large $N$. Put
\[
 g_N=N^{-1}\sum_{i=1}^N u_\delta(\,\cdot-Y_i).
\]
This stays inside the required support. By subadditivity of volume,
\eqnlink{2.1:D6} and \eqnlink{2.1:D4},
\[
 \limsup_{N\to\infty}|K_s(g_N,V)|
 \le b_ds^n(L/\Gamma)\int_V\ell_\theta(u)\,d\sigma(\theta)
 \lesssim_d s^n/\Gamma .
\]

Fix $s,W$ and let $v=s^{n/2}A_s^W u_\delta$, $m_0=\mathbb E v(\cdot-Y_1)$
and $Z_i=v(\cdot-Y_i)-m_0$ in the real Hilbert space $L^2$.
Here $m_0=s^{n/2}A_s^W(f_\delta*u_\delta)$ tends to $s^{n/2}A_s^W f$
in $L^2$, by continuity of translations and $\|A_s^W\|_{2\to2}\le1$.
For any deterministic $w\in L^2$, Young's inequality gives
\[
 \mathbb E|\langle Z_i,w\rangle|^2
 \le \|f_\delta\|_\infty\|v\|_1^2\|w\|_2^2\le C_{s,f}\|w\|_2^2,
\]
because $\|v\|_1=s^{n/2}\sigma(W)$. On the other hand
$\|Z_i\|_2^2\le4\|v\|_2^2=O(N)$ by \eqnlink{2.1:D5}, with all parameters
except $N$ fixed.

Expand $\|m_0+N^{-1}\sum_iZ_i\|_2^2$. The linear part has variance
$O(1/N)$ by the preceding inequality. The sum of the squares divided
by $N^2$ has variance $O(N\cdot N^2/N^4)$ by independence. For
$i<j$, the inner products $\langle Z_i,Z_j\rangle$ are pairwise
uncorrelated, since any two distinct pairs have an index occurring
only once and the vectors have mean zero. Conditioning on $Z_j$
bounds their second moments by $C_{s,f}\mathbb E\|Z_j\|_2^2=O(N)$.
Thus the remaining part has variance $O(N^2\cdot N/N^4)$.
It follows that $E_s(g_N,W)$ differs by a quantity tending to zero
in probability from its mean
\[
 (1-N^{-1})\|m_0\|_2^2+N^{-1}\|v\|_2^2
 \ \longrightarrow\ E_s(f,W)+\frac{\Gamma}{b_d L}
               \int_W\|R_\theta u\|_2^2\,d\sigma(\theta).
\]
The extra term is $O_d(\Gamma)$ for $V$ and $O_d(\eta\Gamma)$ for
each $P_i^-$ by \eqnlink{2.1:D4}. Choose $\eta$ initially small enough for both
the discarded measure and the latter term to be below $\varepsilon/2$.
Positivity gives $E_s(f,V)\le E_s(f,U)$ and likewise on the older
patches. Since the family of pairs $(s,W)$ is finite, all required
bounds hold together for some choice of centres for large $N$.
This proves the concentration assertion. \hfill$\square$

\par\Needspace{93pt}\pdfbookmark[2]{Combining dyadic blocks}{dyadicblocks}
\subsection*{Combining dyadic blocks}

\paragraph{Selecting directions for a block of powers of two.}
Fix an integer $L\ge1$, set $D=2^L$, $\beta=D^{-n}$, and take
$s=R2^l$ for $0\le l<L$. Write $\rho=R/s$.
We claim that given $g,V$ and a finite list of fixed patches $W$,
one can find a density $h$ supported in $\operatorname{supp}g$ and
a patch $P\subset V$ with
\[
 |\sigma(P)-\beta\sigma(V)|<\varepsilon,\qquad
 |E_s(h,W)-E_s(g,W)|<\varepsilon
\]
for the fixed patches and all $s\in S$, and, for the radii of the block,
\[
 |K_s(h,P)|\le C_d\rho^n|K_s(g,V)|+\varepsilon,\qquad
 E_s(h,P)\le C_d\beta^2\rho^{-n}E_s(g,V)+\varepsilon .
 \tag{1}\label{eq:2.1:1}
\]

Choose a nonnegative smooth function supported in $(0,1)^n$ of integral one.
Multiply it by $D^n$ and extend with period $D$ in each variable, calling
the result $w$. It has mean one and supremum at most $C_dD^n$.
Writing primes for the first $n$ coordinates and brackets for reduction
modulo one, set
\[
 h_j(y)=c_j^{-1}g(y)w(jy'),\quad c_j=\int g(y)w(jy')\,dy,\qquad
 P_j=\{\omega\in V:[jR\omega']\in[0,D^{-1}]^n\}.
\]
These patches have null boundary since the extra boundaries lie in finitely
many hyperplane sections. We use the elementary fact that for $H\in L^1$
and any family of uniformly bounded periodic functions $b_j$ with common
period $D$ in each direction and means $\bar b_j$,
\[
 \int H(u)b_j(ju)\,du-\bar b_j\int H(u)\,du\longrightarrow0 .
\]
For a bounded rectangle, complete period cells integrate exactly and the
boundary cells have total volume tending to zero. Approximation by finite
linear combinations of such indicators proves the assertion. This argument
also works with any fixed positive multiple of $j$.

Consequently $c_j\to1$ and $\sigma(P_j)\to\beta\sigma(V)$, since the
projection $\omega\mapsto\omega'$ has bounded density on $\Theta$.
For fixed $x,s,W$ change variables to $u=s\omega'$. The integrand of
$A_s^W g(x)$ including the Jacobian is a nonnegative $L^1$ function
$H_x(u)$, taken to be zero off the projected patch. The added multiplier
$w(jx'-ju)$ has mean one as a function of $ju$. This gives pointwise convergence
$A_s^W h_j\to A_s^W g$, also in $L^2$ by domination by $2\|w\|_\infty A_s^W g$.

For the moving patch let $T=A_s^Vg$ and $T_j=A_s^{P_j}h_j$. In the
same coordinates the multiplier before normalization is
\[
 w(jx'-ju)\,\mathbf1_{[0,D^{-1}]^n}([j\rho u]).
\]
Its period in $ju$ is $D$ because $\rho D$ is an integer. In one period
the first factor is supported on a translated unit box modulo $D$.
On a unit interval in each coordinate the second condition selects
length at most $D^{-1}/\rho$ (the image has length $\rho\le1$ on the
unit circle). Hence its product mean is at most $C_d\beta\rho^{-n}$.
Periodic averaging gives $\limsup_j T_j\le C_d\beta\rho^{-n}T$ pointwise.

If $x=y+s\omega$ contributes to $K_s(h_j,P_j)$, then
$[j\rho x']=[j\rho y'+jR\omega']$ belongs to the image $I$ of
$[0,\rho+D^{-1}]^n$ in the unit torus. Thus $|I|\le 2^n\rho^n$.
Periodic averaging against the indicator of $K_s(g,V)$ proves the first
bound of \eqnlink{2.1:1} in the limit. For the other, the positive part of
$T_j-C_d\beta\rho^{-n}T$ tends to zero in $L^2$ by the same domination
as before. Since $T_j$ vanishes outside $[j\rho x']\in I$, averaging
against $T^2$ yields
\[
 \limsup_j\|T_j\|_2^2\le C_d\beta^2\rho^{-2n}|I|\,\|T\|_2^2 .
\]
This proves \eqnlink{2.1:1} by choosing one sufficiently large $j$ for the finite list.

\paragraph{Iteration and the level set.}
Take $K=D^n$ blocks starting at $R_b=8D^{b-1}$, $1\le b\le K$, and
let $S$ be the union of their radii. Start with a fixed smooth probability
density $f_0$ in $B$ and unused patch $\Theta$. At step $b$ apply the
concentration assertion to the current density, unused patch and all
previously chosen patches, with
\[
 \Gamma_b=R_b^n/\beta,\qquad \varepsilon=a\beta/(1000K).
\]
Next apply \eqnlink{2.1:1} for this block, using the retained older patches and $V$ as
the fixed list. Keep the resulting $h$ as $f_b$. Cut the new patch down
to measure $a\beta/4$ by intersecting with a coordinate half-space, possible
by continuity since hyperplane sections are null. Choose the next unused
patch inside the interior of $V$ minus this closed patch, losing at most
a further $\varepsilon$ by inner approximation by finitely many closed
coordinate boxes. Before every step the unused measure is at least
$a-K(a\beta/4+2\varepsilon)>a/2$, so the cut is always possible by the
measure estimate for $P$. Each selected patch retains at least $a\beta/5$
until the end.

The initial energies are bounded uniformly in $s$, since the directions
that hit $B$ lie in a cap of measure $O_d(s^{-n})$, and $\|A_sf_0\|_1=1$.
On the unused patch the increase per step is at most
$C_d\Gamma_b+2\varepsilon$ by the two estimates and positivity.
Since $\Gamma_{b+1}\ge2\Gamma_b$, at selection $E_s(g,V)\lesssim_d\Gamma_b$.
For $s$ in this block \eqnlink{2.1:1} now bounds the support volume by
$C_d\rho^ns^n/\Gamma_b+O_d(\varepsilon)\lesssim_d\beta$ and the energy
by $C_d\beta^2\rho^{-n}\Gamma_b+\varepsilon\lesssim_d\beta s^n$.
Subsequent supports only shrink and the subsequent energy increase is at
most $2K\varepsilon$. Thus for the final density $f_K$ and the retained
patch of that block the nonnegative function $H=A_s^P f_K$ has
\[
 \int H\ge a\beta/5,\quad |\operatorname{supp}H|\le C_d\beta,\quad
 \int H^2\le C_d\beta .
\]
With $\lambda=a/(10C_d)$ at least $a\beta/10$ of the integral lies
above $\lambda$, so Cauchy--Schwarz gives $|\{A_sf_K>\lambda\}|\gtrsim_d\beta$.
The shells $||x|-s|\le1$ are disjoint. Adding over the $KL$ radii gives
a weak norm at least $c_d KL\beta=c_d L$ on a unit $L^1$ input.
Letting $L\to\infty$ proves the assertion. \hfill$\square$

\problem{2.2}{The moment curve and anisotropic Hardy space}
\proofspacing{.948}
\setlength{\abovedisplayskip}{5pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{5pt plus 1pt minus 2pt}
\paragraph{Background.}
For averages along the parabola, Christ \cite{Christ88} proved a
weak $L^1$ estimate on the Hardy space associated with the dilations
$(x_1,x_2)\mapsto(ux_1,u^2x_2)$. The distinction between the plane and
higher dimensions enters the construction through cancellation. A third
coordinate lets us impose mean zero while retaining concentration
in a two-dimensional projection.

For $d\ge2$ write $\gamma_d(t)=(t,t^2,\ldots,t^d)$ and
\[
 \mathcal D_d f(x)=\sup_{k\in\mathbb Z}
 \left|2^{-k}\int_0^{2^k} f(x-\gamma_d(t))\,dt\right|.
\]
Use the atomic Hardy space $H^1$ for $x_i\mapsto u^i x_i$~\cite{CW77}.
An atom has mean zero, is supported on a translate of
$\prod_{i=1}^d[-u^i,u^i]$ for some $u>0$ and is bounded by the
reciprocal volume of that box. The norm is the infimum of the sums of
absolute coefficients over atomic decompositions.

\begin{originalproblem}
Does $\mathcal D_d$ map $H^1(\mathbb R^d)$ boundedly to
$L^{1,\infty}(\mathbb R^d)$ for $d\ge3$? For $d\ge2$, does the same
estimate hold with $L^1(\mathbb R^d)$ as the domain?
\end{originalproblem}

\begin{theorem}
Neither estimate holds. For every $d\ge2$ and integer $J\ge1$ there is
$f\in C_c^\infty(\mathbb R^d)$ with $\|f\|_1=1$ and
$\|\mathcal D_d f\|_{1,\infty}\ge c_d J$. For $d\ge3$ one can instead
normalize $\|f\|_{H^1}=1$ and obtain the same lower bound.
\end{theorem}

\paragraph{Proof.} For $d\ge3$ we impose cancellation in the first coordinate and prescribe
projections in the next two. For $d=2$ we use both coordinates for the
projections. We use $R_\theta g$ and $k_\theta=R_\theta\rho$ as in
\eqnlink{2.1:D1} of \hyperref[sec:2.1]{Problem 2.1}.

\paragraph{Prescribing a range of projection sizes.}
Fix $a=1$ or $2$, and write $\Gamma(t)=(t^a,t^{a+1})$,
$V(t)=|\Gamma'(t)|$ and $\theta(t)=((a+1)t^a,-at^{a-1})/V(t)$.
Take an arbitrary integer $J\ge1$. For $T=2^j$, $1\le j\le J$,
use $I_T=[T,3T/2]$. We claim that for some $L>0$, a smooth probability density
$g$ supported in the ball of radius four and an absolute $c>0$,
\[
 \sum_T\frac1T\left|\left\{t\in I_T:
 \left|\{z\in[-16,16]:R_{\theta(t)}g(z)>cLT^{a+1}\}\right|
 \ge \frac{c}{LT^{a+1}}\right\}\right|\ge cJ. \tag{M}\label{eq:2.2:M}
\]
To arrange this, choose $\rho$ so $k_{\theta(t)}(0)=c_J t^{a+1}$ for all
$t\in\bigcup_T I_T$ with one $c_J>0$. Indeed the unit tangent
$\Gamma'(t)/V(t)$ has slope $(a+1)t/a$. On the circle take a smooth
nonnegative angular function equal to $(a\,\mathrm{slope}/(a+1))^{a+1}$
on this compact arc and supported inside the open first quadrant, using
a smooth cutoff. Multiply by a nonzero nonnegative smooth radial cutoff
supported in $(1,2)$ and normalize the integral to one. The central line
integral of this density has the stated value since only its positive
ray contributes.

Apply \eqnlink{2.1:D1} with $\zeta=c_J$ and put $L=c_J P$. Write $g$ for the
resulting random density. At each $t\in I_T$ the expected
squared norm and expected length are at most $CLT^{a+1}$ and $C/(LT^{a+1})$,
respectively. With probability at least $1/2$ both bounds hold with
$4C$ in place of $C$, by Markov's inequality. Since the integral is
one, the mass above $LT^{a+1}/(8C)$ is at least $1/2$ on this event.
Cauchy--Schwarz gives length at least $1/(16CLT^{a+1})$ above this level.
Integrating the probabilities and taking a realization proves \eqnlink{2.2:M}.
Measurability follows by Fubini and continuity of the projections.

\subsection*{From lines to the moment curve}
Keep $g,L,J$ fixed. For sufficiently small $\epsilon>0$ write
$g_\epsilon(y)=\epsilon^{-2}g(y/\epsilon)$ and use planar points
\[
 y=\Gamma(t)+\epsilon z\theta(t),\qquad t\in I_T,\quad |z|\le16 .
\]
This change of variables is one-to-one on the indicated union for small
$\epsilon$ and has absolute Jacobian at least $\epsilon V(t)/2$.
Indeed the map $(t,w)\mapsto\Gamma(t)+w\theta(t)$ has determinant of
absolute value $V(t)>0$ at $w=0$. If injectivity failed for arbitrarily
small widths, compactness would yield two equal points of the central
arc, hence identical limiting parameters by strict monotonicity of the
first component. This contradicts local invertibility near that parameter.

Uniformly in these parameters,
\[
 \epsilon V(t)\int_0^{2T}g_\epsilon(y-\Gamma(s))\,ds
 \ \longrightarrow\ R_{\theta(t)}g(z).
\]
In fact support requires $|t^a-s^a|\le32\epsilon$, hence
$|s-t|\le32\epsilon/t^{a-1}$ for $a=1,2$ and $s\ge0$. Substitute
$s=t+\epsilon u/V(t)$. The contributing $u$ are in a fixed bounded
interval for fixed $J$, and the integration limits eventually include
that interval. Taylor's formula and uniform continuity give the limit
$\int_\mathbb R g(z\theta(t)-u\Gamma'(t)/V(t))\,du$, exactly the
claimed projection.

Write $Y$ for the image of the pairs counted in \eqnlink{2.2:M}, including for
each such $t$ all $z$ above the threshold. On $I_T$ we have
$V(t)\asymp T^a$ with absolute constants. The length in $z$ is at least $c/(LT^{a+1})$, and the projection on it is at least $cLT^{a+1}$. Integrating the Jacobian
and using \eqnlink{2.2:M}, we obtain
\[
 |Y|\gtrsim J\epsilon/L,\qquad
 \frac1{2T}\int_0^{2T}g_\epsilon(y-\Gamma(s))\,ds
 \gtrsim L/\epsilon
 \quad(y\in Y\text{ from }I_T).
\]

For $a=1$ the endpoints $2T$ are dyadic, so
$\|\mathcal D_2 g_\epsilon\|_{1,\infty}\gtrsim J$ whereas
$\|g_\epsilon\|_1=1$. This disproves the planar bound.

\subsection*{The Hardy space counterexample}
\enlargethispage{5pt}For $d=3$ take $a=2$, $r=\epsilon^{3/4}$, and choose a fixed smooth
function $b$ supported in $[-1,1]$ with integral zero and equal to one
on $[-1/2,1/2]$. Subtracting a multiple of a bump away from the inner
interval constructs one. Use the signed function
\[
 f(x_1,y)=r^{-1}b(x_1/r)g_\epsilon(y),\qquad y=(x_2,x_3).
\]
For $y\in Y$ from parameter $t$, allow $|x_1-t|\le r/4$.
Every contributing $s$ obeys $|s-t|\le32\epsilon$ by the support
calculation. Thus $b((x_1-s)/r)=1$ for small $\epsilon$. We have
\[
 \mathcal D_3 f\gtrsim L/(r\epsilon)
 \quad\text{on a set of volume at least }c'J r\epsilon/L .
\]
Here no absolute value was taken inside the average.

Partition the $y$ plane into boxes $P$ of side lengths $r^2,r^3$.
Each $f\mathbf1_P$ has integral zero by the first factor and is an atom
times a coefficient at most
$8\|b\|_\infty |P|\sup_P g_\epsilon$. The sum of the quantities
$|P|\sup_P g_\epsilon$ tends to one. Indeed these form the upper
Riemann sum for $g$ on a mesh with sides $r^2/\epsilon,r^3/\epsilon$
tending to zero. The choice of $\epsilon$ comes after fixing $g$, so
the total bound is independent of $J$.

For $d>3$ take $B=2(2^{J+1})^d$ and multiply by a smooth cutoff
$\chi(x_i/B)$ for each $4\le i\le d$, with $0\le\chi\le1$, equal to
one on $[-1,1]$ and zero outside $[-2,2]$. For $|x_i|\le B/2$ and
$0\le s\le2^{J+1}$ these factors stay one. The level set volume gains
$B^{d-3}$ and the atomic norm is at most $C_d B^{d-3}$ by the same
partition, using sides $r^i$ in the additional coordinates.
The weak norm divided by the atomic norm is therefore at least
$c_d J$ in every $d\ge3$. Each atom has $L^1$ norm at most one, so
this also gives failure on $L^1$ in these dimensions.

\paragraph{Maximal function definition of the space.}
Set $Q=d(d+1)/2$, $|x|_* =\max_i |x_i|^{1/i}$ and
$\phi_u(x)=u^{-Q}\phi((x_i/u^i)_i)$ for a fixed Schwartz function.
For an atom $a$ centred at zero at scale $r$, on $|x|_*\le 2r$ the
supremum of $|\phi_u*a|$ is at most $C r^{-Q}$ by the integral of
$|\phi|$. Outside, put $R=|x|_*$. Along the segment from $x$ to
$x-y$ for $y$ in the atom box the anisotropic distance from zero
is at least $R/2$, by the coordinate attaining $R$.
Subtract $\phi_u(x)$ in the integral. The mean value theorem gives
\[
 |\phi_u*a(x)|\le C\sum_{i=1}^d
 r^i u^{-Q-i}(1+R/u)^{-Q-d-1}\lesssim r R^{-Q-1}.
\]
This is integrable with a uniform bound by summing on dyadic shells
of volume $O(R^Q)$. The proof is uniform over bounded Schwartz
families. Translation and the triangle inequality give the asserted
Hardy bound for the constructed inputs. \hfill$\square$

\problem{3.2}{Entropy below the Stein exponent}
\proofspacing{.965}\paragraph{Background.}
Seeger, Wainger and Wright \cite{SWW95} determined the range of
$L^p$ boundedness away from the critical exponent using covering
numbers. For $1<p<d/(d-1)$ their radial results
\cite[Theorems~1.1 and~1.2]{SWWrad} give precisely the proposed
local strong and global weak criteria on radial functions. Seeger,
Tao and Wright \cite[Theorems~I and~II]{STWend} obtained corresponding
results for general functions under an additional regularity hypothesis
on the radii. The question is whether the covering numbers alone
suffice. We test this with nonradial functions supported near a line.

Write $M_E f=\sup_{t\in E}|A_tf|$ for the maximal operator formed from
normalized spherical averages. Let $N(E,\delta)$ be the least number
of intervals of length $\delta$ covering $E$. For radii
$\mathcal E\subset(0,\infty)$ put
$\mathcal E_R=R^{-1}(\mathcal E\cap[R,2R])$.

\begin{originalproblem}
Let $d\ge2$ and $1<p<d/(d-1)$. Do the following comparisons hold
with constants depending only on $d,p$?

\textup{(i)} For every $E\subset[1,2]$,
\[
 \|M_E\|_{L^p\to L^p}
 \asymp\sup_{0<\delta<1}\delta^{(d-1)(1-1/p)}N(E,\delta)^{1/p}.
\]
\textup{(ii)} For every $\mathcal E\subset(0,\infty)$,
\[
 \|M_{\mathcal E}\|_{L^p\to L^{p,\infty}}
 \asymp\sup_{R>0}\sup_{0<\delta<1}
 \delta^{(d-1)(1-1/p)}N(\mathcal E_R,\delta)^{1/p}.
\]
\end{originalproblem}

\begin{theorem}
Both comparisons fail for $d=2$ and every $4/3<p<2$. For each such
$p$ there is a compact $E\subset[1,2]$ with
\[
  N(E,\delta)\asymp_p \delta^{-(p-1)}\quad(0<\delta<1),\qquad
  \|M_E\|_{L^p\to L^{p,\infty}}=\infty .
\]
The right side in \textup{(ii)} is finite for both $\mathcal E=E$
and $\mathcal E=\bigcup_{k\in\mathbb Z}2^k E$.
\end{theorem}

\paragraph{Proof.} Fix $4/3<p<2$ and put $\beta=p-1$.
We use complementary digits, as in the example for a
different operator in \cite[\S8.2]{STWend}.
For circular means one must also account for the range of directions for
which addition of the center and radius approximates the circle.

\paragraph{A geometric estimate.}
For a set $D\subset\{1,2,\ldots\}$ of digit positions write $m_j=\#(D\cap[1,j])$ and put
\[
 B=\left\{\sum_{j\in D}\varepsilon_j2^{-j}:\varepsilon_j\in\{0,1\}\right\},
 \qquad E=1+\left\{\sum_{j\notin D}\varepsilon_j2^{-j}:\varepsilon_j\in\{0,1\}\right\}.
\]
Both sets are compact by uniform convergence on the compact digit space.
Truncation after $j$ places covers $B$ and $E$ respectively by $2^{m_j}$
and $2^{j-m_j}$ intervals of length $2^{-j}$. The distinct truncated
sums are $2^{-j}$-separated points of the respective sets, so these
counts are sharp up to a factor of two.

For $n\ge2$ write $h=2^{-n}$. There is a measurable set $X_n$ of area
at least $c(1+m_n)^{-1/2}$ such that for each $x\in X_n$ one can choose
a single pair $(b,t)\in B\times E$ with
\[
  \big|\,|x-be_1|-t\,\big|\le h,\qquad e_1=(1,0).
\]
To prove this, split the $n$ binary digits of $kh$ between $D$ and its
complement, obtaining $b_k+t_k=1+kh$ for $0\le k<2^n$.
The digit at position $j$ changes at most $2^j$ times as $k$ increases.
Writing $\Delta$ for the forward difference in $k$, we get
\[
 \sum_{k=0}^{2^n-2}|\Delta b_k|\le m_n,\qquad
 \sum_{k=0}^{2^n-2}|\Delta t_k|\le 1+m_n.
\]
The second bound uses $\Delta t_k=h-\Delta b_k$.
On a ray in direction $u=(\cos\theta,\sin\theta)$, the outer intersection
of the circle of radius $t$ centered at $be_1$ with the ray has radial coordinate
\[
 R(b,t)=b\cos\theta+\sqrt{t^2-b^2\sin^2\theta}.
\]
For $|\theta|\le 1/4$, $0\le b\le 1$ and $1\le t\le2$, let $G=R-b-t$.
The square root is at least $1/2$. Consequently
\[
 |\partial_bG|\le 1-\cos\theta+2\sin^2\theta,\qquad
 |\partial_tG|=\frac{b^2\sin^2\theta}
 {\sqrt{t^2-b^2\sin^2\theta}\,(t+\sqrt{t^2-b^2\sin^2\theta})}
 \le 2\sin^2\theta .
\]
Set $R_k=R(b_k,t_k)$, $G_k=G(b_k,t_k)$. The mean value bound gives
$\sum_k|\Delta G_k|\le C\theta^2(1+m_n)$. Choose an absolute $c_0>0$
small enough that this sum is at most $1/8$ whenever
$|\theta|\le c_0(1+m_n)^{-1/2}$.

For each such angle, $R_{2^n-1}-R_0\ge 1-h-1/8$.
Every point of $[R_0,R_{2^n-1}]$ outside $\bigcup_k[R_k,R_k+h]$ lies
in a forward gap $(R_k+h,R_{k+1})$, by taking the first index at which
the sequence crosses the point from below. Monotonicity is unnecessary.
The sum of the lengths of those gaps is at most
$\sum_k(\Delta R_k-h)_+\le\sum_k|\Delta G_k|\le1/8$.
Thus the union has length at least $1/2$. Take $X_n$ to be the union
of these radial intervals over the indicated angles. This is a finite
union of compact sets, and $R_k\ge1/2$, so polar integration gives the
claimed area bound. The reverse triangle inequality applied at $R_ku$
proves the distance assertion for all $x=ru$ with $R_k\le r\le R_k+h$.

\paragraph{A test at all resolutions.}
Write $W=(1+m_n)^{1/2}$ and $J=\max(2,\lceil\log_2 W^2\rceil)$. We use
$n$ large enough that $J\le n$. For $J\le j\le n$ let $B_j$ consist
of the truncations of elements of $B$ at place $j$. With $0\le\phi\le1$
smooth, equal to one on $[-10,10]^2$ and supported in $[-11,11]^2$,
set
\[
 f_n(y)=\sum_{j=J}^n \frac{2^ja_j}{W}\sum_{v\in B_j}
 \phi\left(2^j(y_1-v),2^jy_2/W\right).
\]
Here $a_j>0$ and $2^{j+1}a_{j+1}\ge (4/3)2^ja_j$.
At a fixed $j$ the supports overlap at most $23$ times by separation
of the first coordinates. At each $y$ the sum of the coefficients over
the contributing indices is at most four times the last contributing
coefficient. Raising to the power $p$ and bounding by the sum of the
$p$th powers times an absolute factor depending on $p$, we get
\[
 \|f_n\|_p^p\lesssim_p W^{1-p}\sum_{j=J}^n 2^{j(p-2)+m_j}a_j^p,
\]
because each rectangle has area $22^2 W2^{-2j}$.

For $x=ru\in X_n$ take an index $k$ with $R_k\le r\le R_k+h$, and
put $(b,t)=(b_k,t_k)$. The point $z=be_1+(r-R_k)u$ lies on the
circle with center $x$ and radius $t$. Write $\omega=(z-x)/t$.
Then $|\omega_2|=R_k|\sin\theta|/t\le3/W$. Rotating $\omega$
through an angle $s$ with $|s|\le W2^{-j}$ gives a point $z_s$ on
the same circle. The cosine and sine addition formulas give
\[
 |(z_s-z)_1|\le 2(s^2/2+3|s|/W)\le 7\cdot2^{-j},
 \qquad |(z_s-z)_2|\le 2W2^{-j},
\]
using $W^22^{-j}\le1$. For the $j$-place truncation $v$ of $b$,
$|z-ve_1|\le h+2^{-j}$. Hence all these points are in the rectangle
where the corresponding cutoff is one. The arc has normalized
measure $W2^{-j}/\pi$, and the radius $t$ is common to all $j$.
Consequently
\[
 M_E f_n(x)\ge \pi^{-1}\sum_{j=J}^n a_j,\qquad
 \|M_E f_n\|_{p,\infty}^p\gtrsim_p
 W^{-1}\left(\sum_{j=J}^n a_j\right)^p .
\]

\par\Needspace{295pt}
\paragraph{Part (i).}
Take $D$ to consist of the indices where $\lfloor(1-\beta)j\rfloor$
increases, starting at $j=1$ with initial value zero. Thus
$m_j=\lfloor(1-\beta)j\rfloor$ and $N(E,2^{-j})\asymp 2^{\beta j}$.
Monotonicity gives the claimed two-sided count at all intermediate
scales. The proposed right hand side is finite, since its $p$th power
is $\sup_{0<\delta<1}\delta^{p-1}N(E,\delta)$. Take $a_j=1$. The preceding
estimates, $p-2=\beta-1$, $W\asymp_p\sqrt n$ and $J=O(\log n)$ yield
\[
 \|f_n\|_p^p\lesssim_p nW^{1-p},\qquad
 \frac{\|M_Ef_n\|_{p,\infty}^p}{\|f_n\|_p^p}
 \gtrsim_p n^{p-1}W^{p-2}\asymp_p n^{(3p-4)/2}\longrightarrow\infty .
\]
This proves the failure using smooth compactly supported test functions.

\paragraph{Part (ii).}
Take $\mathcal E=E$. If $\mathcal E_R=R^{-1}(\mathcal E\cap[R,2R])$
is nonempty, then $1/2\le R\le2$, whence
$N(\mathcal E_R,\delta)\le N(E,\delta/2)$. This verifies the uniform
hypothesis, and the same tests disprove the weak bound. The conclusion
also holds if one requires radii accumulating at zero. Indeed, take
$\mathcal E=\bigcup_{k\in\mathbb Z}2^k E$. At most three copies meet
$[R,2R]$, and $2^k/R\in[1/2,2]$ for each such copy. The count is then
at most $3N(E,\delta/2)$ and the operator dominates $M_E$.

These examples disprove the assertions with their stated quantifiers.
They leave the planar range $1<p\le4/3$ and higher dimensions undecided.
\hfill$\square$

\problem{3.3}{The middle-third Cantor set}
\paragraph{Background.}
Seeger, Tao and Wright \cite[remark after Corollary~1.3]{STWend}
singled out the middle-third Cantor set because it meets the covering
condition at the critical exponent but fails their regularity hypothesis.
Their restricted weak estimate \cite[Proposition~1.4]{STWend}
applies both to the translated Cantor set and to the union of its
dyadic dilates. Problem~3.3 asks for estimates on all $L^p$ inputs.
We use the ternary digits to sum contributions from different scales
while retaining cancellation in the spherical kernels.

\begin{originalproblem}
Let $C$ be the middle-third Cantor set in $[0,1]$. Set $E=1+C$,
$\mathcal E=\bigcup_{m\in\mathbb Z}2^mE$ and $p=1+(\log_3 2)/(d-1)$
for $d\ge2$. Write $A_tf=f*\sigma_t$ for normalized surface measure
$\sigma_t$ on the sphere of radius $t$.

\textup{(i)} Does $f\mapsto\sup_{t\in E}|A_t f|$
map $L^p(\mathbb R^d)$ to weak $L^p$, or even to $L^p$?

\textup{(ii)} Does the supremum over $\mathcal E$ map $L^p$ to weak $L^p$?
\end{originalproblem}

\begin{theorem}
For every integer $d\ge2$ and $f\in L^p(\mathbb R^d)$ at this exponent,
\[
 \left\|\sup_{t\in E}|A_tf|\right\|_p\le C_d\|f\|_p,\qquad
 \left\|\sup_{t\in\mathcal E}|A_tf|\right\|_{p,\infty}\le C_d\|f\|_p .
\]
The supremum over $\mathcal E$ fails to be of strong type $(p,p)$
even on radial functions.
\end{theorem}

\paragraph{Proof.} Chebyshev's inequality gives the local weak estimate
from the local strong one. Throughout this proof write
\[
 \beta=\log_3 2,\qquad \alpha=1-\beta,\qquad
 p=1+\frac{\beta}{d-1},\qquad q=p'=1+\frac{d-1}{\beta}.
\]

\paragraph{Counting.}
At stage $j$ the set $C$ is covered by $2^j$ closed intervals of length
$3^{-j}$ separated by gaps of at least $3^{-j}$. Their left endpoints
belong to $C$, so $N(C,3^{-j})=2^j$. Comparing adjacent scales gives
$N(E,\delta)\asymp\delta^{-\beta}$. In the dyadic annulus
$[2^k,2^{k+1}]$, the global set coincides with $2^kE$, since the
neighbors add only endpoints already in that copy.

The weak target in (ii) is sharp even for radial functions, as also
follows from \cite[Theorem~1.2]{SWWrad}. Here is the direct test.
Take $f=\mathbf1_{B(0,1)}$. For $R=4^j$, $j\ge1$, the covering count
gives $\gtrsim R^\beta$ radii in $RE$ separated by one. Indeed a
maximal such family covers $RE$ by intervals of length two.
On each shell $\big||x|-t\big|<1/2$ about one of these radii,
a cap of angular radius $1/(4R)$ gives $A_t f(x)\gtrsim R^{1-d}$.
The shells are disjoint, also across the chosen $R$. For each $R$
their contribution to the $p$th power of the global maximal norm is
$\gtrsim R^{\beta+d-1-(d-1)p}=1$, so strong type fails.

Put $\delta_j=3^{-j}$. The $u$-neighborhood of $E$ has length
$O(u^\alpha)$ for $0<u\le1$ by the covering bound. We use
$3/5<\beta<2/3$ since $2^5>3^3$ and $2^3<3^2$.

\paragraph{Plan of proof.}
For a measurable selection $t(x)\in E$, integrate the selected spherical
measures against $\mathbf1_X(x)\,dx$, giving the adjoint measure
$\lambda_X$. Use triadic frequency bands $P_j$ at spatial scales
$\delta_j$. At a fixed scale, count the cubes of side $\delta_j$
that contain a point where $|P_j\lambda_X|\ge a\delta_j^{-\beta}$.
Multiplying by $\delta_j^\alpha$ gives $O_d(a^{-2}|X|)$ by
Plancherel and the covering bound.

The main estimate \eqnlink{3.3:G} bounds the \emph{sum} of these weighted counts
by $C_{d,\varepsilon}a^{-2-\varepsilon}|X|$. To see why the exponent
matters, observe that $\delta_j^{-\beta q}\delta_j^d=\delta_j^\alpha$.
A bound with any power below $q$ makes the sum over dyadic heights
converge in $L^q$. Even for $d=2$ we have $q>5/2$.

We retain the signs of the kernels in the counting argument. A change
of radial coordinate puts the signed sum on a line, where a block of
$L$ ternary digits of the selected radius acts by translation.
The loss from replacing these digits by fair independent bits is
summable by the entropy chain rule. The oscillation of the actual
radial density is summable by orthogonality of differences of cube
averages. Estimate \eqnlink{3.3:CL} below combines the two. It allows a restriction
of the measure being counted, which is essential to keep the error
proportional to the volume of the thin shells.

The use of even powers of translation averages was inspired by the
upper bound, up to logarithmic factors, for the Favard length of the
four-corner Cantor set in \href{https://arxiv.org/abs/2612.32861}{arXiv:2612.32861}
(solved by AI on 20 December 2026).
We prove the ternary estimate in full. Its two applications are
\hyperlink{sub5.2}{local strong type} and \hyperlink{sub7.2}{global weak type}.

\par\Needspace{93pt}\pdfbookmark[2]{A stable estimate for Cantor sums}{cantorclip}
\subsection*{A stable estimate for Cantor sums}

Let $s$ be a positive integer, $L$ a sufficiently large integer depending
on $s$, $m=\lfloor L/2\rfloor$, and $\mu_L$ the uniform probability on
\[
 \mathcal C_L=\left\{\sum_{i=0}^{L-1}\epsilon_i3^i:
                 \epsilon_i\in\{0,1\}\right\}.
\]
Set $T_i f(x)=f(x+3^i)$ and
\[
 B_i=I-\tfrac12(T_i+T_i^{-1}),\qquad
 B=m^{-1}\sum_{i=0}^{m-1}B_i .
\]
For a finite positive measure $\nu$ on the line and $U>0$ assume
$\nu([b-1,b+1])\le C_* 2^L U$ for all $b$. Write
$f_0=\phi*\mu_L*\nu$, with $\phi$ a smooth compactly supported
nonnegative probability density bounded below by a positive constant
on $[-1,1]$. Let $0\le G\le U$ be measurable with $D=\int(\sqrt{f_0}-\sqrt G)^2<\infty$.
For every positive submeasure $\nu'\le\nu$ we claim, with constants
allowed to depend on $s,\phi,C_*$,
\[
 2^{-L}\iint_{|b-b'|\le1}d\nu'(b)d\nu'(b')
 \ \lesssim\ \langle G,B^{2s}G\rangle+
 U\big(L^{-s/2}\nu'(\mathbb R)+\log^{C_s}(2L)D\big).
 \tag{CL}\label{eq:3.3:CL}
\]
Here is the reason for using the even power $B^{2s}$. On the law of
a difference of two Cantor words, a single application of $B$ may have
either sign. For most differences, far apart shifts change disjoint
digits. Their contributions approximately factor. Raising the resulting
real number to an even power leaves a nonnegative main term, strictly
positive at difference zero. We must preserve that term when the
density of the model sum exceeds the bound for the actual density.

\paragraph{Truncating the density.}
Since $G\le 2f_0+2(\sqrt{f_0}-\sqrt G)^2$ and $G\le U$, we have $G\in L^1\cap L^2$. Put
$A=\{f_0\le2U\}$ and $F=f_0\mathbf1_A$. On $A^c$ the difference of
the square roots has magnitude at least $(1-1/\sqrt2)\sqrt{f_0}$.
Thus $\int_{A^c}f_0\lesssim D$, $U|A^c|\lesssim D$ and
$\|F-G\|_2^2\lesssim UD$, using
$|f_0-G|\le(1+\sqrt2)\sqrt U|\sqrt{f_0}-\sqrt G|$ on $A$.
Self-adjointness and $\|B\|_{2\to2}\le2$ give
\[
 \langle F,B^{2s}F\rangle
 \le 2\langle G,B^{2s}G\rangle+C_sUD.
 \tag{CL1}\label{eq:3.3:CL1}
\]

\paragraph{Integer differences and carries.}
Every integer $k$ has unique balanced ternary digits in $\{-1,0,1\}$,
obtained by successive reduction modulo three and division of the
remainder by three. Let $w(k)$ be their number of nonzero entries and
$M(k)=2^{-w(k)}$. Let $b(k)$ be the longest run of identical nonzero
digits, with $b(0)=0$. Adding $3^i$ flips a string of digits $1$ into
$-1$ and increases the next digit by one. Subtraction has the reflected
rule. Hence a single shift changes $w$ by at most one and changes the
longest run to one of length at most $3b(k)+1$, by allowing the changed
string and one more digit to join runs on either side.

Take $r=\lceil4^{2s}(s+4)\log_2(2L)\rceil$ and call $k$ good if
$|k|\le K=(3^L-1)/2$ and $b(k)<r$. During any sequence of at most $2s$
shifts by $\pm3^i$, $i<m$, starting from a good $k$, all runs have length
at most $H=4^{2s}(r+1)$ by the preceding bound. Each shift only changes
digits with indices between $i$ and $i+H$. In particular all intermediate
integers have magnitude at most $K$ since $m+H<L$ for sufficiently
large $L$.

At any good $k$ we have
\[
 (B^{2s}M)(k)\ge \big(c_s\mathbf1_{\{k=0\}}-C_s(H/m)^s\big)M(k).
 \tag{CL2}\label{eq:3.3:CL2}
\]
To see this, fix the numbers $a_i=(B_iM)(k)/M(k)$ and
$a=m^{-1}\sum_{i<m}a_i$, and put $S_i=B_i-a_iI$. These coefficients
are bounded since the shift ratios are at most two. In a product of
$n\le 2s$ of the $S_i$, call an occurrence isolated if its index differs
from every other index by more than $H$. A product with an isolated occurrence applied to $M$
vanishes at $k$. Indeed expand all other factors into shifts first,
using commutativity. Each resulting argument agrees with $k$ on the
digit interval $[i,i+H]$ of the isolated factor. The two ratios of
shifted to unshifted $M$ there are consequently the same as at $k$,
so $S_i$ gives zero.

For tuples without an isolated occurrence, connect indices at distance
at most $H$, including equal indices. The resulting components number at
most $\lfloor n/2\rfloor$. For a given partition into $c$ components
choose the smallest index in each in at most $m$ ways and all remaining
indices in at most $nH+1$ ways each. The number of partitions depends
only on $s$, and each product is bounded by $C_s M(k)$ by the shift
ratios. Thus
\[
 \left|\left(\left(m^{-1}\sum_{i<m}S_i\right)^n M\right)(k)\right|
 \le C_s (H/m)^{n/2}M(k).
\]
Expand $B^{2s}$ about $aI$. The error after dividing by $M(k)$ is at
most $C_s\sum_{n=1}^{2s}|a|^{2s-n}(H/m)^{n/2}$, bounded by
$|a|^{2s}/2+C'_s(H/m)^s$ by splitting at $|a|/\sqrt{H/m}$ equal to
a large constant. Since $a=1/2$ at $k=0$, this proves \eqnlink{3.3:CL2}.

\paragraph{Comparing the restricted correlations.}
Take any two positive submeasures $\nu_1,\nu_2\le\nu$, and write
$\rho_i=\phi*\nu_i$ and $F_i=\mathbf1_A(\mu_L*\rho_i)$.
For independent uniform $t,t'\in\mathcal C_L$, their difference has law
$p(k)=2^{-L}M(k)\mathbf1_{\{|k|\le K\}}$. Each nonzero digit forces a
unique ordered pair of bits and a zero digit allows two equally likely
equal pairs. Write $P_k$ for the conditional pair law given $t-t'=k$.
For an integer shift $u$ define
\[
 J_k(u)=p(k+u)\int \rho_1(x)\rho_2(x+k)\,
 \mathbb E_{P_{k+u}}\!\left[\mathbf1_A(x+t)\mathbf1_A(x+t-u)\right]dx,
\]
taking zero when $p(k+u)=0$. Expansion gives
$\sum_k J_k(u)=\int F_1(z)F_2(z-u)\,dz$, by $z=x+t$.
In particular $\sum_k J_k(0)\le 2U\nu_1(\mathbb R)$.

Fix any $u$ that is a sum of at most $2s$ signed powers $3^i$, $i<m$.
Fix one such representation independently of $k$.
The contribution of indices $k$ which are not good to $\sum_k J_k(u)$
is at most $C_s U L^{-s}\nu_1(\mathbb R)$. In fact if $b(k)\ge r$,
reversing the shifts shows $b(k+u)+1\ge r/4^{2s}$. If $|k|>K$ and
$|k+u|\le K$, then $k+u$ lies within $2s3^m$ of an endpoint of $[-K,K]$.
In this case at least the top $\lfloor L/4\rfloor$ digits are identical
nonzero digits, because decreasing any digit of $K$ from one decreases
the value by at least the corresponding power of three, and similarly
at $-K$. In both cases the difference $t-t'=k+u$ forces $t$ to have
a specified constant bit on a run of length
$b_*=\lfloor r/4^{2s}\rfloor-1$, for some starting position and sign.
For each such specification, drop the first indicator and sum over
$t'$ in the expansion, bounding $F_2(z-u)$ by $2U$. The integral of
the remaining first factor is $2^{-b_*}\nu_1(\mathbb R)$ by independence
of the bits. Summing over at most $2L$ specifications gives the claim.

For good $k$, couple $P_k$ and $P_{k+u}$ by preserving unchanged digit
pairs and sampling changed pairs according to the new digit law,
independently. More precisely, perform this coupling one elementary
shift at a time. Write $(t,t')$ for the initial pair and $(v,v')$ for
the final pair. For fixed $u$, the differences $v-t,v'-t'$ each belong
to a set of at most $C_s(H+1)^{2s}$ integers independent of $k$.
Indeed, at each step the length of the carry run determines every flipped
digit pair, and the terminal bit in either word can change by at most one.
There are at most $3(H+1)$ choices of the change for each word at
each step. These successive couplings have the required initial and
final marginals.

We obtain
\[
 \sum_{k\ {\rm good}}\left|J_k(u)-\frac{M(k+u)}{M(k)}J_k(0)\right|
 \le C_s(H+1)^{2s}UD . \tag{CL3}\label{eq:3.3:CL3}
\]
Indeed the two integrands have the same scalar weights after coupling,
including the factor $p(k+u)$, which is at most $2^{2s}p(k)$.
If the old indicator product is one and the new one is zero, the old
common point $z=x+t=x+k+t'$ belongs to $A$, while either
$z+v-t$ or $z+v'-t'$ belongs to $A^c$. Dropping the new restrictions
except for the union over possible shifts $w$, then summing the old
pairs, costs at most
$2^{2s}\sum_w\int F_1(z)F_2(z)\mathbf1_{A^c}(z+w)\,dz$.
In the reverse case put $z=x+v$, so $z,z-u\in A$ and $z+t-v\notin A$.
Summing the new pairs costs at most
$\sum_w\int F_1(z)F_2(z-u)\mathbf1_{A^c}(z+w)\,dz$.
Each integral is bounded by $4U^2|A^c|\lesssim UD$. This proves \eqnlink{3.3:CL3}.

\paragraph{Conclusion.}
Expand $B^{2s}$ into translations $f(z)\mapsto f(z-u)$, whose absolute
coefficients sum to at most $2^{2s}$. Applying \eqnlink{3.3:CL3} and the exceptional
run bound, the correlation $\langle F_1,B^{2s}F_2\rangle$ differs from
\[
 \sum_{k\ {\rm good}}\frac{(B^{2s}M)(k)}{M(k)}J_k(0)
\]
by at most $C_s U(L^{-s}\nu_1(\mathbb R)+(H+1)^{2s}D)$.
Here the equality of the coefficients at $u$ and $-u$ allows either
sign of translation. By \eqnlink{3.3:CL2}, $\sum_k J_k(0)\le2U\nu_1(\mathbb R)$
and $(H/m)^s\lesssim_s L^{-s/2}$, we obtain
\[
 \langle F_1,B^{2s}F_2\rangle\ge c_sJ_0(0)
 - C_s U\big(L^{-s/2}\nu_1(\mathbb R)+\log^{C_s}(2L)D\big).
 \tag{CL4}\label{eq:3.3:CL4}
\]

Take $\nu_1=\nu'$, and denote the error term of \eqnlink{3.3:CL4} by $E$.
First use $\nu_2=\nu-\nu'$, so $F_2=F-F_1$ and $J_0(0)\ge0$.
Then
\[
 \|B^s F_1\|_2^2\le \langle B^s F_1,B^s F\rangle+E
 \le\tfrac12\|B^s F_1\|_2^2+\tfrac12\|B^s F\|_2^2+E .
\]
Hence $\|B^s F_1\|_2^2\le\|B^s F\|_2^2+2E$.
Now use $\nu_2=\nu'$ in \eqnlink{3.3:CL4}. This bounds $J_0(0)$ for these two
equal measures by $C_s(\|B^s F\|_2^2+E)$.
Here $J_0(0)=2^{-L}\int\rho_1(x)^2\mathbb E_t\mathbf1_A(x+t)\,dx$.
Without the indicator the expression dominates a fixed multiple
of the left side of \eqnlink{3.3:CL}. Indeed $\int\phi(x-b)\phi(x-b')\,dx$ is
bounded below for $|b-b'|\le1$, as $[b-1,b+1]$ and
$[b'-1,b'+1]$ then overlap in length at least one.
The cost of removing the indicator is at most
$2^{-L}\|\rho_1\|_\infty\int_{A^c}f_0\lesssim UD$ because the fixed
support of $\phi$ and the hypothesis on $\nu$ give
$\|\rho_1\|_\infty\lesssim 2^LU$. This and \eqnlink{3.3:CL1} prove \eqnlink{3.3:CL}.
\hfill$\square$

\par\Needspace{93pt}\pdfbookmark[2]{Frequency localization and sampling}{localization33}
\subsection*{Frequency localization and sampling}
Use $\widehat f(\xi)=\int f(x)e^{-2\pi i x\cdot\xi}\,dx$ and integer $j\ge0$.
Fix a measurable $t:\mathbb R^d\to E$. For boundedly supported
$g\in L^2$ let $\lambda_g$ be defined on test functions by
\[
 \int f\,d\lambda_g=\int g(x) A_{t(x)}f(x)\,dx .
\]
For a bounded measurable $X$ write $\lambda_X=\lambda_{\mathbf1_X}$.
Let $\chi$ be a smooth real radial function,
one on the unit ball and zero outside the ball of radius two.
Use the Fourier multipliers $P_0$ with symbol $\chi$ and $P_j$ with
symbols $\chi(\delta_j\xi)-\chi(3\delta_j\xi)$ for $j\ge1$.
We first prove the adjoint estimate corresponding to the
single-scale $L^2$ argument in \cite[\hyperlink{cite.RSsurvey}{(3.8)}]{RSsurvey}, here with
triadic scales and a measurable choice of radius. We claim
\[
 \|P_j\lambda_g\|_2^2\le C_d\delta_j^{d-1-\beta}\|g\|_2^2. \tag{L}\label{eq:3.3:L}
\]
For completeness, the spherical Fourier transform in a radial
variable $u$ is a constant times
$\int_{-1}^1 e^{-2\pi iuz}(1-z^2)^{(d-3)/2}\,dz$.
This transform and its first derivative are bounded by $C_d(1+|u|)^{-(d-1)/2}$.
For $|u|\ge2$ split off distances at most $2/|u|$ from the endpoints
by smooth cutoffs, using absolute values there. On a dyadic strip of
endpoint distance $a\ge1/|u|$, the $N$th derivative of the amplitude
times a rescaled smooth cutoff is bounded by $C_{N,d}a^{(d-3)/2-N}$,
also after inserting a factor $z$. Integrating by parts $N>(d-1)/2$
times gives $C_{N,d}a^{(d-1)/2}(|u|a)^{-N}$, summable with the asserted
bound. The central portion uses the same estimate with $a$ comparable
to one. The bounded $u$ case follows by absolute values.

Cover $E$ by its $2^j$ stage-$j$ intervals $I$ of length $\delta_j$.
For $g\in C^1(I)$, averaging the fundamental theorem of
calculus from the initial point over $I$ and using Cauchy--Schwarz gives
$\sup_I |g|^2\le 2\delta_j^{-1}\int_I |g|^2+2\delta_j\int_I|g'|^2$.
Apply this to $A_t P_j f(x)$, integrate in $x$ and sum over $I$.
The Fourier bounds and Plancherel bound the two terms for each $I$
by $C_d\delta_j^{d-1}\|f\|_2^2$ each, since differentiation costs at
most $C_d\delta_j^{-1}$ in the multiplier bound. This proves \eqnlink{3.3:L} by
duality, including $j=0$.

The kernels satisfy for any $N$ and $1\le t\le2$
\[
 |P_j\sigma_t(z)|\le C_{N,d}\delta_j^{-1}
 (1+\big|\,|z|-t\,\big|/\delta_j)^{-N}.
\]
Indeed the convolution kernel of $P_j$ is bounded by
$C_{N,d}\delta_j^{-d}(1+|z|/\delta_j)^{-N-d-1}$
by smoothness and rescaling. In annuli of distances at most
$2^a\delta_j$ from $z$, the spherical mass is at most
$C_d(2^a\delta_j)^{d-1}$ by spherical coordinates. Summing from the
first annulus reaching the sphere gives the estimate.
For $D\ge1$ and $A>0$ the contribution in absolute values to $P_j\lambda_X(y)$
from $\big|\,|x-y|-t(x)\,\big|>D\delta_j$ is bounded by
$C_{d,A}D^{-A}\delta_j^{-\beta}$. In fact the region with discrepancy
at most $u$ has measure at most $C_d u^\alpha$ for $u\le1$ and
$C_d u^d$ otherwise. Both are bounded by
$C_d\delta_j^\alpha(u/\delta_j)^d$ for $u\ge\delta_j$.
Dyadic summation with $N>d+A$ proves the assertion. Including the
innermost region yields $|P_j\lambda_X|\le C_d\delta_j^{-\beta}$.

\paragraph{Sampling.}
For points $y_Q$, one in each of a collection of distinct half-open
triadic cubes of side $\delta_j$, and any $h\in L^2$ with Fourier
support in the ball of radius $2/\delta_j$, we have
\[
 \delta_j^d\sum_Q|h(y_Q)|^2\le C_d\|h\|_2^2 .
\]
Use the continuous representative. Reproduce $h$ by convolution with
a Schwartz function with multiplier one on that ball, obtained by
rescaling a fixed kernel to spatial scale $\delta_j$. Apply
Cauchy--Schwarz with the absolute kernel. Its integral is uniformly
bounded and the sum of its translates to the $y_Q$ is bounded by
$C_d\delta_j^{-d}$, since each ball of radius
$2^n\delta_j$ meets at most $C_d2^{nd}$ cubes for $n\ge0$.
This proves the estimate. With \eqnlink{3.3:L} it implies
\[
 \delta_j^\alpha\#\{Q:|P_j\lambda_g(y_Q)|\ge a\delta_j^{-\beta}\}
 \le C_d a^{-2}\|g\|_2^2 .
\]
Here $d-1-\beta+2\beta-d=-\alpha$. For fixed $t(x)=t_0$ the
bound in \eqnlink{3.3:L} improves to $C_d\delta_j^{d-1}\|g\|_2^2$ directly
by Plancherel.

\par\Needspace{93pt}\pdfbookmark[2]{Reduction to nearby centres}{geo33}
\subsection*{Reduction to nearby centres}

We prove that for $0<\varepsilon<1/10$, $0<a\le1$, and one point
$y_Q$ per marked triadic cube $Q$ of side $\delta_j$ with
$|P_j\lambda_X(y_Q)|\ge a\delta_j^{-\beta}$, one has
\[
 \sum_Q\delta_{j(Q)}^\alpha\le C_{d,\varepsilon}a^{-2-\varepsilon}|X|.
 \tag{G}\label{eq:3.3:G}
\]
Here $j(Q)$ is the depth of $Q$. We work with an arbitrary finite
subfamily of the marked cubes. Constants below can depend on
$d,\varepsilon$. Put $\eta=\varepsilon/100$ and fix an integer
$s=\lceil100/\eta\rceil$. Take $L_*$ large enough in terms of $s$ that the
Cantor estimate \eqnlink{3.3:CL} applies at every integer $L\ge L_*$. Set
\[
 L=\lceil L_* a^{-\eta}\rceil,\qquad
 K=10L+\lceil C_{d,\varepsilon}\log(2/a)\rceil,\qquad
 k_0=10(L+K),\qquad N_0=3k_0 .
\]
All subsequent choices of constants are independent of $a,X$.
The coefficient of $\log(2/a)$ in $K$ is chosen last, after
fixing the coefficient in $T$ below and then $L_*$.
By the sampling bound following \eqnlink{3.3:L}, depths $j<N_0$ contribute at most
$C N_0 a^{-2}|X|$, which suffices since $N_0\lesssim a^{-\eta}$.
Henceforth keep only marked cubes at depths $j\ge N_0$. Write
$\mathcal Q_j$ for their family at depth $j$, $\delta_Q=\delta_{j(Q)}$,
and set
\[
 W=\sum_{j\ge N_0}\delta_j^\alpha\#\mathcal Q_j,\qquad
 V_Q=\{x\in X:\big|\,|x-y_Q|-t(x)\,\big|\le T\delta_Q\},
 \qquad T=C'_{d,\varepsilon}a^{-\eta}.
\]
Take $C'_{d,\varepsilon}$ sufficiently large and $K$ large enough that
$T\delta_{N_0}\le 1/100$. Put $H_{j,t}=P_j\sigma_t$. The kernel estimate
and the shell-volume bound used after \eqnlink{3.3:L} give
\[
 \int_{X\setminus V_Q}\delta_Q |H_{j(Q),t(x)}(x-y_Q)|\,dx
 \le C_{d,A}T^{-A}\delta_Q^\alpha\le (a/100)\delta_Q^\alpha.
 \tag{G1}\label{eq:3.3:G1}
\]
Indeed use decay of order $A+d+1$ on successive shells with
discrepancy comparable to $2^i T\delta_Q$, then take $A>1/\eta$.
In particular the coarse counting bound
\[
 \#\{Q\in\mathcal Q_j:y_Q\in B(z,6)\}
 \lesssim a^{-2}\delta_j^{-\alpha}
 \tag{G2}\label{eq:3.3:G2}
\]
holds for every $z$, since restricting $X$ to $B(z,9)$ preserves
at least half the height of all these marked values and one can
apply \eqnlink{3.3:L} and the sampling inequality on this bounded set.

Choose signs $b_Q\in\{-1,1\}$ so that
$b_Q P_{j(Q)}\lambda_X(y_Q)$ is positive. For
$\mathcal A\subset\mathcal Q_j$ define
\[
 S_{j,\mathcal A}(x,t)=\delta_j\sum_{Q\in\mathcal A}
 b_Q H_{j,t}(x-y_Q),\qquad S_j=S_{j,\mathcal Q_j}.
\]
In particular $\sum_j\int_X S_j(x,t(x))\,dx\ge aW$.
By duality from the $L^2$ version of \eqnlink{3.3:L} and the sampling estimate,
\[
 \left\| S_{j,\mathcal A}(\cdot,t(\cdot))\right\|_2^2
 \lesssim \delta_j^\alpha\#\mathcal A.
 \tag{G3}\label{eq:3.3:G3}
\]
In fact for bounded compactly supported $g$, the corresponding pairing
is $\delta_j\sum_{Q\in\mathcal A} b_Q P_j\lambda_g(y_Q)$, with
$\lambda_g$ formed using $g(x)\,dx$ in place of $\mathbf1_X(x)\,dx$.
By Cauchy--Schwarz and sampling it has absolute value at most
$C_d\delta_j(\#\mathcal A)^{1/2}\delta_j^{-d/2}
\delta_j^{(d-1-\beta)/2}\|g\|_2$. Now use density.

For every point of $\bigcup_Q V_Q$, assign a label $P$ of largest
depth $n_P=j(P)$ with $x\in V_P$, using a fixed tie-breaking order.
Let $X_P$ denote the assigned sets. They are disjoint. Use the half-open
triadic cubes $v$ of side $\delta_{k_0}$ as charts for the assigned
centres $y_P$, and write $y_v$ for the centre of $v$. Let $v^*$ be the
union of $v$ and its neighbors, including all cubes whose closures
meet $\overline v$. Put
\[
 S_{j,v}=S_{j,\{Q\in\mathcal Q_j:y_Q\in v^*\}},\qquad
 X_{j,v}=\bigcup_{P:y_P\in v,\ n_P\ge j+K} X_P .
\]
The estimate to be proved below is
\[
 \sum_{j\ge N_0,v}\int_{X_{j,v}}|S_{j,v}(x,t(x))|\,dx
 \le C a^{-\varepsilon/4}\sqrt{|X|W}+(a/10)W+C|X|.
 \tag{G4}\label{eq:3.3:G4}
\]

\paragraph{Contributions near the assigned depth.}
Except at the cost $(a/100)W$ from \eqnlink{3.3:G1}, each integral of $S_j$
may be restricted to the union of sets $X_P$ with $n_P\ge j$,
since no omitted point belongs to any $V_Q$ with $Q\in\mathcal Q_j$.
The contribution where $j\le n_P<j+K$ is bounded by
$C\sqrt{K|X|W}$ by Cauchy--Schwarz in $(x,j)$, using \eqnlink{3.3:G3}
and the fact that any assigned point occurs for at most $K$ such $j$.

\paragraph{Centres in distant charts.}
It remains to justify replacing $S_j$ by $S_{j,v}$ on $X_{j,v}$.
The portion of each omitted term off $V_Q$ again costs at most
$(a/100)W$ in total by disjointness and \eqnlink{3.3:G1}. On $V_Q$ the individual
terms are bounded by a dimensional constant. For an omitted pair
with $x\in X_P\cap V_Q$ and $j\le n_P-K$, put $\rho=|y_Q-y_P|$.
Then $\delta_{k_0}\le\rho\le5$. Write $x=y_P+u\omega$
with $u\in[1/2,3]$ and $\omega\in S^{d-1}$. The allowed $u$ lie
in the $T\delta_P$-neighborhood of $E$, of length $O((T\delta_P)^\alpha)$.
Since $\big|\,|x-y_Q|-u\,\big|\le 2T\delta_j$, squaring gives
\[
 \left|\omega\cdot\frac{y_Q-y_P}{\rho}-\frac{\rho}{2u}\right|
 \le C T\delta_j/\rho .
\]
The density of one coordinate of a uniform direction is a dimensional
constant times $(1-z^2)^{(d-3)/2}$ by spherical coordinates. For
$\rho\le1/4$ the displayed interval is bounded away from $\pm1$ by
the choice of $K$, so its probability is $O_d(T\delta_j/\rho)$.
For $\rho>1/4$ its probability is $O_d((T\delta_j)^{1/2})$
by integrating $(1-|z|)^{-1/2}$ near the endpoints. Consequently
the total omitted incidence volume for a fixed $P$ is at most
\[
 C a^{-2}(T\delta_P)^\alpha\sum_{j\ge N_0}
 \delta_j^{-\alpha}\left(T3^{k_0}\delta_j+(T\delta_j)^{1/2}\right)
 \le C a^{-2}T^{1+\alpha}\delta_P^\alpha
 \left(3^{k_0-\beta N_0}+3^{-(1/2-\alpha)N_0}\right)
\]
by \eqnlink{3.3:G2}. Both exponents are negative multiples of $k_0$,
since $\beta>1/2$ and $N_0=3k_0$. Taking the constant in $K$ large
enough, the sum over $P$, including the kernel constants, costs at most
$(a/100)W$.

We have thus reduced \eqnlink{3.3:G} to \eqnlink{3.3:G4}. Indeed absorption gives
$aW\lesssim a^{-\varepsilon/4}\sqrt{|X|W}+|X|$, since
$K\lesssim a^{-\eta}$. Squaring if the first term dominates, or
dividing by $a$ otherwise, proves \eqnlink{3.3:G} with room in the exponent.

\par\Needspace{93pt}\pdfbookmark[2]{A one-dimensional test on each chart}{chart33}
\subsection*{A one-dimensional test on each chart}

For $j\ge N_0$ take a translated triadic grid in $x$ of side
$w=3^{L+K}\delta_j$. The translation may be arbitrary. Write $D$
for its cubes, $c_D$ for their centres. For fixed $j,v$ call $D$
active when some $Q\in\mathcal Q_j$ with $y_Q\in v^*$ satisfies
\[
 \operatorname{dist}(|c_D-y_Q|,E)\le10(d+1)w .
\]
For a fixed $Q$ all such cubes, even after a fixed enlargement and
union over all translations of the grid, lie in an $O_d(w)$
neighborhood of the shells around $y_Q$ of radii in $E$.
Their union has volume $O_d(w^\alpha)$ by the Cantor covering count.
Each $Q$ occurs for at most $3^d$ charts. On an active cube
$1/2\le |c_D-y_v|\le3$ by the choice of $K$.

Let $l$ be the left endpoint determined by the first $j-L$ Cantor
bits of $t(x)$, including its initial $1$. Thus
$0\le t(x)-l\le3^L\delta_j$. Put
\[
 z=\frac{|x-y_v|}{2\delta_j},\qquad
 b^*=\frac{|x-y_v|-t(x)+l}{2\delta_j}.
\]
We construct nonnegative numbers $S^\#_{jvD}(n)$, zero on inactive
cubes, $n\in\mathbb Z$, so that
\[
 |S_{j,v}(x,t(x))|\le S^\#_{jvD}(\lfloor b^*\rfloor)+e_{j,v}(x)
 \quad (x\in D\cap X_{j,v}),\qquad
 \sum_{j,v}\int_{X_{j,v}}e_{j,v}\le (a/100)W ,
 \tag{G5}\label{eq:3.3:G5}
\]
\[
 \sum_{j,v,D,n}2^L\delta_j w^{d-1}
 |S^\#_{jvD}(n)|^2\lesssim W .
 \tag{G6}\label{eq:3.3:G6}
\]
Wherever no $Q\in\mathcal Q_j$ with $y_Q\in v^*$ has $x\in V_Q$,
one can simply take $e_{j,v}(x)=|S_{j,v}(x,t(x))|$ and drop the
$S^\#$ term in \eqnlink{3.3:G5}. These points include those in inactive cubes.
By increasing the constant in $T$, \eqnlink{3.3:G1} and the bounded number of
charts per $Q$ show that this costs at most $(a/200)W$.

\paragraph{Definition on active cubes.}
Write $s_D=|c_D-y_v|$ and $u=(c_D-y_v)/s_D$.
For $\xi\perp u$ with $|\xi|\le w$, define
\[
 x'(s,\xi)=y_v+\sqrt{s^2-|\xi|^2}\,u+\xi .
\]
Use only integers $n$ for which the interval
$I_n=2\delta_j[n,n+1]$ meets
$[s_D-(d+2)w,s_D+(d+2)w]$. Set the other entries to zero.
In particular the interval for $\lfloor b^*\rfloor$ is used.
Every point $x'(s,\xi)$ for $s\in I_n$ lies within $C_dw$ of $c_D$.
Denote normalized integration over $|\xi|\le w$ in $u^\perp$ by
$\operatorname{av}_\xi$. For the used entries set
\[
 S^\#_{jvD}(n)=
 \max_l\left(\operatorname{av}_\xi\sup_{s\in I_n}
 |S_{j,v}(x'(s,\xi),l)|^2\right)^{1/2},
\]
where $l$ ranges over the $2^{j-L}$ possible endpoints.

To prove \eqnlink{3.3:G5}, choose the actual $l$ and take $s=2\delta_j b^*$.
For each $y_Q\in v^*$ the radius $r'=|x'(s,\xi)-y_Q|$ differs from
$r=|x-y_Q|$ by
\[
 r'-r=l-t(x)+O_d(w\delta_{k_0}).
\]
Indeed this is exact with $y_v$ in both places, and the gradient of
$|x-y_Q|-|x-y_v|$ is $O_d(\delta_{k_0})$ throughout the relevant ball
around $c_D$, since the distances are bounded away from zero.
For the radial kernel, written as $H_{j,t}(r)$, and
$1/4\le r\le4$, $1\le t\le2$, we use
\[
 \delta_j\left(|(\partial_t+\partial_r)H_{j,t}(r)|
             +\delta_j|\partial_r H_{j,t}(r)|\right)
 \le C_{d,A}(1+|r-t|/\delta_j)^{-A}.
\]
To verify this write the kernel as the average of the convolution
kernel of $P_j$ at $re_1-t\omega$. Its first derivatives cost
$\delta_j^{-1}$ in the Schwartz estimates. The simultaneous derivative
has the extra vector factor $e_1-\omega$, bounded in norm by
$C|re_1-t\omega|$ since $|re_1-t\omega|^2=(r-t)^2+rt|e_1-\omega|^2$.
The same cap integration as in the kernel estimate following \eqnlink{3.3:L} now
proves the displayed bound.

Moving both variables by $l-t(x)$, then correcting the radius by
$O_d(w\delta_{k_0})=o(\delta_j)$ as $K$ increases, gives an error
in each summand of $S_{j,v}$ bounded by
\[
 C_{d,A}\left(3^L\delta_j+3^{L+K}\delta_{k_0}\right)
 (1+|r-t(x)|/\delta_j)^{-A}.
\]
For $A>d+1$ the integral of the last factor is $O_d(\delta_j^\alpha)$
by the shell-volume estimate. Summing over all terms and their boundedly
many charts costs at most $(a/200)W$ by the choice of $K$. Taking the
root mean square over $\xi$ gives \eqnlink{3.3:G5}.

\paragraph{Proof of \eqnlink{3.3:G6}.}
Replace the squared maximum by a sum over $l$. For each fixed $\xi$
the squared supremum on $I_n$ is at most $C\delta_j^{-1}$ times
the integral over that interval of
$|S_{j,v}(x',l)|^2+\delta_j^2|\nabla S_{j,v}(x',l)|^2$,
by the fundamental theorem of calculus and
$|\partial_s x'|\le 2$.
The map $(s,\xi)\mapsto x'$ has Jacobian $s/\sqrt{s^2-|\xi|^2}$
between one and two. The intervals have disjoint interiors, and
the enlarged cubes have bounded overlap for fixed $j,v$. Thus
\[
 \delta_j w^{d-1}\sum_{D,n}|S^\#_{jvD}(n)|^2
 \lesssim\sum_l\left(\|S_{j,v}(\cdot,l)\|_2^2
 +\delta_j^2\|\nabla S_{j,v}(\cdot,l)\|_2^2\right).
\]
For fixed $l$ the right-hand summand is at most
$C_d\delta_j\#\{Q\in\mathcal Q_j:y_Q\in v^*\}$.
In fact the $L^2$ norm squared of $P_j$ applied to the sum of signed
unit point masses at these centres is at most $C_d\delta_j^{-d}$
times their number by duality from sampling. On this annulus the
multiplier of $A_l$ is $O_d(\delta_j^{(d-1)/2})$, the normalized
derivatives are bounded multipliers, and $S_{j,v}$ includes a factor
$\delta_j$. Multiplication by $2^L$, summation over $2^{j-L}$ prefixes,
and $2^j\delta_j=\delta_j^\alpha$ give \eqnlink{3.3:G6} after summing in $v,j$.

\par\Needspace{93pt}\pdfbookmark[2]{Application of the Cantor estimate}{apply33}
\subsection*{Application of the Cantor estimate}

We prove \eqnlink{3.3:G4}. Take $W,|X|>0$, since otherwise there is nothing to
prove. Use a common random translation uniform on $[0,1]^d$ for all
the grids of cubes $D$ in the preceding subsection. These grids are
nested. The cubes $Q,v$ in the space of centres stay fixed.
In sums indexed by $j,v,D$ below, take $j\ge N_0$ with $\mathcal Q_j$
nonempty, and only active $D$. The volume observation preceding \eqnlink{3.3:G5}
gives
\[
 \sum_{j,v,D}|D|\lesssim 3^{\alpha(L+K)} W . \tag{G7}\label{eq:3.3:G7}
\]
More precisely, for fixed $j,v$, all the active cubes and their
concentric triples for every translation lie in a fixed union of
shells of thickness $C_dw$ about the radii $E$ centred at the
$y_Q\in v^*$, $Q\in\mathcal Q_j$. The sum in $j,v$ of the volumes of
these fixed unions satisfies the same bound.

\paragraph{Two choices of cube.}
Let $X'_{j,v}$ consist of $x\in X_{j,v}$ lying in some $V_Q$ with
$Q\in\mathcal Q_j$, $y_Q\in v^*$. Then
\[
 \sum_{j,v}|X'_{j,v}|\lesssim T^\alpha W \tag{G8}\label{eq:3.3:G8}
\]
by the volume of each shell and disjointness in $v$ at each $j$.
Write $t_i$ for the truncation of $t(x)$ to its first $i$ Cantor
digits, including the initial $1$. The digits are uniquely determined
by $t(x)=1+\sum_{h\ge1}2\epsilon_h3^{-h}$, $\epsilon_h\in\{0,1\}$,
as the first differing term dominates the tail.

For $x\in X_{j,v}$ with label $P$, put
\[
 u=|x-y_P|,\qquad \omega=(x-y_P)/u,\qquad l=t_{j-L},\qquad
 x_0=y_P+l\omega .
\]
The cube containing $x_0$ depends only on $P,\omega$ and the prefix
through $j-L$. Also $1/2\le u\le3$ and
\[
 |x-x_0|\le T\delta_P+3^L\delta_j\le2\cdot 3^L\delta_j .
\]
For a point $y$ write $D(y)$ for its cube of side $w$. Since $1/w$
is an integer, the chance that a grid boundary separates the two
points in any coordinate is at most their coordinate separation
divided by $w$. Thus
\[
 \mathbb P\{D(x)\ne D(x_0)\}\le C_d3^{-K}\le1/2 . \tag{G9}\label{eq:3.3:G9}
\]

\paragraph{The measures on the line.}
For fixed $j,v,D$ let
\[
 Y=\{x\in X_{j,v}:D(x_0)=D\},\qquad
 Y'=Y\cap D\cap X'_{j,v},\qquad U=C_d\delta_j w^{d-1}.
\]
Choose the dimensional constant in $U$ sufficiently large.
The set $Y$ is contained in the concentric triple of $D$.
For $x\in Y$, use $z,b^*$ from \eqnlink{3.3:G5} and put
\[
 b=\frac{l+|c_D-y_v|-|c_D-y_P|+t_{j+K}-t_j}{2\delta_j},
 \qquad h=\frac{t_j-l}{2\delta_j}\in\mathcal C_L .
\]
Only the bits at positions $j-L+1,\ldots,j$ determine $h$.
With $P,\omega$ and the prefix fixed, $b$ depends only on the
bits at positions $j+1,\ldots,j+K$. We have
\[
 |z-b-h|\le e,\quad |b^*-b|\le\tfrac12+e<1,\quad e=C_d(1+T)3^{-K}<\tfrac12. \tag{G10}\label{eq:3.3:G10}
\]
Indeed replacing $|x-y_v|-|x-y_P|$ by its value at $c_D$ costs at
most $C_dw\delta_{k_0}$ by the gradient estimate used in \eqnlink{3.3:G5}.
Also $|u-t(x)|\le T3^{-K}\delta_j$ and
$|t(x)-t_{j+K}|\le 3^{-K}\delta_j$.
After division by $2\delta_j$, the first error is
$O_d(3^{L+K-k_0})$, giving the first bound. For the second use
$b^*-b=z-b-h-(t(x)-t_j)/(2\delta_j)$ and $0\le t(x)-t_j\le\delta_j$.

Let $\nu,\nu'$ be the images under $b$ of Lebesgue measure on $Y,Y'$
respectively. For a fixed smooth $\phi$ as in \eqnlink{3.3:CL}, set
\[
 G(r)=\int_Y\phi(r-z(x))\,dx,\qquad
 \mathcal H=\int_{\mathbb R}
 \left(\sqrt{\phi*\mu_L*\nu}-\sqrt{G}\right)^2 .
\]
On the triple of $D$, a fixed coordinate derivative of $z$ has
constant sign and magnitude at least $c_d/\delta_j$. Indeed one
component of the unit direction at $c_D$ has magnitude at least
$1/\sqrt d$, and the direction varies by $O_d(w)$ there.
Changing that coordinate to $z$ and integrating the others shows
that the image of volume on this triple has density at most $U$.
In particular $G\le U$. For $b$ in an interval of length two, \eqnlink{3.3:G10}
puts $z$ in $2^L$ intervals of length at most four, so
$\nu([r-1,r+1])\le 4\cdot2^LU$. This verifies all size conditions
in \eqnlink{3.3:CL} with constants independent of $L,K$.

\paragraph{Reduction to two sums.}
Write $I$ for the left side of \eqnlink{3.3:G4}. On $X'_{j,v}$ the cube $D(x)$
is active. Apply \eqnlink{3.3:G9} to the integral of $|S_{j,v}|$ there, then
\eqnlink{3.3:G5} on the event of agreement. On the complement of $X'_{j,v}$
within $X_{j,v}$ only the error in \eqnlink{3.3:G5} is needed. Consequently
\[
 I\le (a/50) W+
 2\mathbb E\sum_{j,v,D}\int_{Y'}S^\#_{jvD}(\lfloor b^*\rfloor)\,dx .
\]
For $b\in[n,n+1)$ the index in this integral is one of
$n-1,n,n+1$. Cauchy--Schwarz with \eqnlink{3.3:G6}, followed by Cauchy--Schwarz
in the translation, gives
\[
 I\le(a/50) W+
 C\sqrt W\left(\mathbb E\sum_{j,v,D}\frac{2^{-L}}{U}
 \sum_{n\in\mathbb Z}\nu'([n,n+1))^2\right)^{1/2}.
\]
The sum of squares counts only pairs at distance at most one.
Apply \eqnlink{3.3:CL} with $D$ there equal to $\mathcal H$, and use \eqnlink{3.3:G8} for
$\sum\nu'(\mathbb R)$. We obtain
\[
 I\le(a/50) W+
 C_s\sqrt W\left[
 L^{-s/2}T^\alpha W+
 \mathbb E\sum_{j,v,D}\left(\frac{\|B^sG\|_2^2}{U}
        +\log^{C_s}(2L)\mathcal H\right)\right]^{1/2}. \tag{G11}\label{eq:3.3:G11}
\]
The use of $\nu'$ in the first term is crucial. The sum of the
volumes of the larger cubes in \eqnlink{3.3:G7} would be too expensive there.

\par\Needspace{93pt}\pdfbookmark[2]{Entropy of the selected radii}{entropy33}
\subsection*{Entropy of the selected radii}

For each fixed grid translation we show
\[
 \sum_{j,v,D}\mathcal H
 \lesssim (L+K)|X|\left[1+\log\left(2+\frac{TW}{|X|}\right)\right]
     +e\,3^{\alpha(L+K)}W . \tag{G12}\label{eq:3.3:G12}
\]

\paragraph{Cost of replacing bits.}
For probabilities $p_i$ on a finite list with strictly positive
reference probabilities $q_i$, use the relative entropy of Kullback
and Leibler~\cite{KL}, $\sum_i p_i\log(p_i/q_i)$, omitting zero terms.
It dominates $\sum_i(\sqrt{p_i}-\sqrt{q_i})^2$ by
$(\sqrt r-1)^2\le r\log r-r+1$ for $r\ge0$.
Indeed their difference is $2\sqrt r(\sqrt r\log\sqrt r-\sqrt r+1)$.
The integral of a squared difference of square roots cannot increase
under mixing with the same weights on both sides. Pointwise this
follows by expanding the squares and applying Cauchy--Schwarz to
the integral of the product of the square roots. In particular
replacing index $i$ by a probability density $\psi_i$ bounds
\[
 \int\left(\sqrt{\textstyle\sum_i p_i\psi_i}
             -\sqrt{\textstyle\sum_i q_i\psi_i}\right)^2
 \le\sum_i(\sqrt{p_i}-\sqrt{q_i})^2 ,
\]
and one may integrate the bound over any additional common parameter
with its finite measure. If $q_i=0$ for some indices with $p_i=0$,
discard those indices.

First replace $z$ in the definition of $G$ by $b+h$, obtaining a
density $\widetilde G$. By \eqnlink{3.3:G10} and the fundamental theorem of calculus,
$\|G-\widetilde G\|_1\le e\|\phi'\|_1|Y|$. This also bounds the
integrated squared difference of their square roots. Summing costs
$O(e3^{\alpha(L+K)} W)$ by \eqnlink{3.3:G7}, since $|Y|\le 3^d|D|$.
It remains to compare $\widetilde G$ with $\phi*\mu_L*\nu$.
We can add the two costs with a factor two by the triangle inequality
in $L^2$ followed by squaring.

In polar coordinates around $y_P$, for almost every direction $\omega$ put
\[
 w_P(\omega)=\int_0^\infty
 \mathbf1_{X_P}(y_P+u\omega)u^{d-1}\,du .
\]
Use ordinary surface area $d\omega$ here, so
$\int w_P\,d\omega=|X_P|$. Where $w_P>0$, divide the integrand by
$w_P$ to get the probability law in $u$, hence a law on the bits of
$t(x)$ through position $n_P$. All conditioning below at a fixed
direction involves only finite words, using their ordinary conditional
probabilities on prefixes of positive probability.

Fix $P,\omega$ and the prefix through $j-L$, with $n_P\ge j+K$.
Membership in $Y$ is now fixed, including the choice of $D$.
Let $p(h,\tau)$ be the conditional law of the next $L$ bits, represented
by $h$, and the following $K$ bits, represented by $\tau$. Write
$p_\tau=\sum_h p(h,\tau)$. In this part of $\widetilde G$ the density
at $(h,\tau)$ is $\phi(\,\cdot-b(\tau)-h)$. Replacing $p(h,\tau)$ by
$2^{-L}p_\tau$ gives precisely the corresponding part of
$\phi*\mu_L*\nu$, since it preserves the marginal determining $b$.
The cost is bounded by
\[
 \sum_{h,\tau}p(h,\tau)\log\frac{p(h,\tau)}{2^{-L}p_\tau}
 \le \sum_{h,\tau}p(h,\tau)\log\frac{p(h,\tau)}{2^{-(L+K)}} .
\]
The difference of right and left is the nonnegative relative entropy
of $p_\tau$ against the uniform law on $K$ bits.
Integrate this bound against the actual prefix probabilities and
$w_P(\omega)d\omega$, and sum over $P$. For each $j$, every such
prefix determines only one $v,D$. Dropping the activity requirement
can only increase the resulting bound.

\paragraph{Summation in the position of the block.}
For fixed $P,\omega$, let $d_i$ be the mean, over prefixes through
$i-1$, of the relative entropy of the next bit against a fair bit.
The last displayed right side, averaged over prefixes through $j-L$,
equals $\sum_{i=j-L+1}^{j+K}d_i$. This follows by factoring each
positive conditional word probability as a product of its successive
conditional probabilities, taking logarithms and averaging.
The same calculation gives $\sum_{i=1}^{n_P}d_i$ as the relative
entropy of the whole word against the uniform law. Since $d_i\ge0$
and each $i$ occurs in at most $L+K$ blocks, the sum in $j$ costs at
most $L+K$ times this full entropy.

A word of length $n_P$ forces $u$ into an interval of length at most
$(1+2T)\delta_P$, because $x\in V_P$. Since $u\le3$, its probability
is at most $C_d T\delta_P/w_P(\omega)$. The entropy is thus at most
$\log(C_dT\delta_P^\alpha/w_P(\omega))$, using
$2^{n_P}\delta_P=\delta_P^\alpha$. Integrating this against
$w_P\,d\omega$ gives at most
$|X_P|\log(C'_dT\delta_P^\alpha/|X_P|)$ by concavity of
$r\mapsto r\log(A/r)$, with the sphere area absorbed into $C'_d$.
Omit null sets $X_P$. Put $M=\sum_P|X_P|\le |X|$. Jensen's inequality
for $\log$ with weights $|X_P|/M$ gives the total bound
\[
 M\log(C'_dTW/M)
 \lesssim |X|\left[1+\log\left(2+\frac{TW}{|X|}\right)\right],
\]
where $\sum_P\delta_P^\alpha\le W$ and
$M\log(|X|/M)\le |X|$.
For $M=0$ the cost is zero. This proves \eqnlink{3.3:G12}.

\par\Needspace{93pt}\pdfbookmark[2]{Oscillations of the radial densities}{osc33}
\subsection*{Oscillations of the radial densities}

We prove
\[
 \mathbb E\sum_{j,v,D} U^{-1}\|B^sG\|_2^2
 \lesssim_s (L+2K)|X|+3^{-K}3^{\alpha(L+K)}W . \tag{G13}\label{eq:3.3:G13}
\]
For this subsection put $f_j^v=\mathbf1_{X_{j,v}}$ at every
$j\ge N_0$, including levels with no test cubes. These functions
decrease pointwise in $j$. Write
\[
 R_D f(r)=\int_D\phi(r-z(x))f(x)\,dx
\]
at the current $j,v$. By Cauchy--Schwarz with weight $\phi$ and the
density bound preceding \eqnlink{3.3:G11},
$\|R_D f\|_2^2\le U\int_D |f|^2$. For $0\le f\le1$ we also have
$0\le R_D f\le U$. Each $B_i$ and $B$ has operator norm at most two
on $L^1,L^2,L^\infty$.

\paragraph{Changing to the actual cube.}
Replace $G$ by $R_D f_j^v$. The squared $L^2$ error after applying
$B^s$, divided by $U$, is at most $C_s\|G-R_D f_j^v\|_1$, since
both densities are bounded by $U$. For fixed $j,v$ the sum of these
$L^1$ differences over active cubes is bounded by twice the volume
of the points of $X_{j,v}$ for which $D(x)\ne D(x_0)$ and at least
one of these cubes is active. Indeed each point gives the same
probability density in both constructions, assigned to possibly
different cubes. Such points lie in the fixed union from \eqnlink{3.3:G7}.
Integrating \eqnlink{3.3:G9} on those fixed unions and summing gives at most
$C_s3^{-K}3^{\alpha(L+K)}W$ in expectation.

\paragraph{Changing spatial resolutions.}
For this translation let $E_n$ denote averaging on grid cubes of side
$3^{-n}$. Put $n=j+K$ and $b_0=j-L-K$, so $D$ is a cube at level
$b_0$. First replace $f=f_j^v$ by $E_n f$ inside $R_D$.
Each level-$n$ cube in $D$ has diameter at most
$\sqrt d\,3^{-K}\delta_j$. On that cube $f-E_n f$ has integral zero.
Subtracting the kernel evaluated at the cube centre and using
$\|\phi(\cdot-r)-\phi(\cdot-r')\|_1\le\|\phi'\|_1|r-r'|$ gives
\[
 \|R_D(f-E_n f)\|_1\lesssim 3^{-K}|D|.
\]
Thus after applying $B^s$, squaring in $L^2$ and dividing by $U$,
the total cost is again $O_s(3^{-K}3^{\alpha(L+K)}W)$ by \eqnlink{3.3:G7}.

For the difference between $E_n f$ and $E_{b_0} f$, use the $L^2$
bound for $R_D$ and sum over disjoint $D$. The resulting cost for
this $j,v$ is at most
\[
 C_s\|(E_{j+K}-E_{j-L-K}) f_j^v\|_2^2
 =C_s\left(\|E_{j+K} f_j^v\|_2^2-\|E_{j-L-K} f_j^v\|_2^2\right),
\]
by orthogonality of the nested projections. Sum over all $j$ in one
residue class modulo $L+2K$. The upper projection at one step is the
lower projection at the next. For consecutive functions $f\ge g$ in
this class and any projection $E_i$,
\[
 0\le\|E_i f\|_2^2-\|E_i g\|_2^2
 =\int E_i(f+g)E_i(f-g)\le 2\int(f-g).
\]
Telescoping, with zeros appended after the last nonempty level, bounds
the sum of the differences of squares by $2|X_{N_0,v}|$.
The initial sets are disjoint in $v$, so the total is at most
$C_s(L+2K)|X|$.

\paragraph{Constant input on a cube.}
It remains to treat $R_D\mathbf1$ multiplied by a constant in $[0,1]$.
The image under $z$ of volume on $D$ has a density of total variation
at most $C_d\delta_j w^{d-1}$. To see this, fix the transverse
coordinates and use the coordinate $x_i$ with
$|\partial_i z|\ge c_d/\delta_j$ chosen above. Its interval maps
monotonically to an interval and the density there is
$1/|\partial_i z|$. Its two boundary jumps are $O_d(\delta_j)$.
The derivative of this reciprocal in $x_i$ is $O_d(\delta_j)$
because $|\partial_i^2 z|\le C_d/\delta_j$. Integrating the absolute
derivative along the interval and then integrating in the transverse
coordinates proves the claim. Convolution with $\phi$ preserves this
upper bound. In particular $\|(R_D\mathbf1)'\|_1\lesssim U$,
as also follows by integration by parts on each such interval.

The translations in $B$ are at most $3^{L/2}$, and each $B_i$ has
coefficients of sum zero. By the fundamental theorem of calculus,
\[
 \|B^s R_D\mathbf1\|_1\le 2^{s-1}\|B R_D\mathbf1\|_1
 \lesssim_s 3^{L/2}U\lesssim_s 3^{-K}|D|.
\]
The supremum is bounded by $2^sU$, giving the required squared norm
bound after division by $U$ and summation using \eqnlink{3.3:G7}.
The squared norm of the sum of the four pieces is at most four times
the sum of their squared norms. This proves \eqnlink{3.3:G13}.

\paragraph{Choice of constants and conclusion of \eqnlink{3.3:G}.}
In \eqnlink{3.3:G11} insert \eqnlink{3.3:G12} and \eqnlink{3.3:G13}, recalling $s=\lceil100/\eta\rceil$.
Choose the constant in $T$ first to handle the tails. Then take $L_*$
in $L$ large enough for \eqnlink{3.3:CL} and to make the contribution of
$L^{-s/2}T^\alpha W$ to the right side of \eqnlink{3.3:G11} at most $(a/100)W$.
This is possible since $\eta(s/2-\alpha)>2$ and the constants in \eqnlink{3.3:CL}
are independent of $L$. For the other errors proportional to $W$
inside the square brackets it suffices to make
\[
 C_s(1+T)\log^{C_s}(2L)\,3^{-K+\alpha(L+K)}
\]
a sufficiently small multiple of $a^2$. This follows by taking the
constant multiplying $\log(2/a)$ in $K$ sufficiently large, since
$K\ge10L$ and $-K+\alpha(L+K)\le-K/3$. These errors then contribute
at most another $(a/100)W$.

With these constants fixed,
$(L+2K)\log^{C_s}(2L)\lesssim_{d,\varepsilon}a^{-2\eta}$.
The remaining contribution to \eqnlink{3.3:G11} is bounded by
\[
 C_{d,\varepsilon} a^{-\eta}
 \sqrt{W|X|\left(1+\log(2+TW/|X|)\right)}.
\]
For any fixed $0<c<1$, $r\ge0$, one has
$\log(2+Tr)\le\log(2+T/(c a^4))+c a^4 r$ by multiplying out
$(2+T/(c a^4))(1+c a^4r)$. Choose $c$ small so the last term with
$r=W/|X|$ contributes at most $(a/100)W$ after taking the square
root, using $2-\eta>1$. The first logarithm is $O_{d,\varepsilon}
(1+\log(1/a))$. Since $\eta=\varepsilon/100$, this proves \eqnlink{3.3:G4},
hence \eqnlink{3.3:G}, with constants independent of the finite list of marks.
\hfill$\square$

\par\Needspace{93pt}\pdfbookmark[2]{Local strong type}{sub5}
\subsection*{Part (i). Local strong type}

Fix $\varepsilon=1/20$ and now write $D=2+\varepsilon<q$.
The count \eqnlink{3.3:G} applies with a changed constant to $\lambda_g$ for
$0\le g\le 2\mathbf1_X$. Indeed for $0\le g\le\mathbf1_X$, choose
$b_Q$ using $\lambda_g$ and replace the starting lower bound by
$\sum_j\int_X g(x)S_j(x,t(x))\,dx\ge aW$. All tail and sampling
estimates still hold, also for the restriction to $B(z,9)$ in \eqnlink{3.3:G2}.
After the splitting by largest depth, take absolute values of the
sums as in \eqnlink{3.3:G3}, \eqnlink{3.3:G4} and of the distant terms separately, and drop
the factor $g\le1$ in those bounds. The sets $V_Q,X_P$ and all
subsequent estimates are unchanged. For $g\le2\mathbf1_X$ apply
this to $g/2$ at height $a/2$.

\paragraph{Counting within a cube.}
For $0<a\le1$, set $r=c_d a^2$ with $0<c_d<1/2$ sufficiently small,
and $R=1/r$. At each level $j$ mark the half-open triadic cubes
containing a point $y_Q$ with $|P_j\lambda_g(y_Q)|\ge a\delta_j^{-\beta}$.
For $R\delta_j\le1/100$ and any triadic cube $Y$ of depth $0\le k\le j$,
\[
 \#\{Q\subset Y:j(Q)=j,\ Q\text{ marked}\}
 \le C_d r^{-4}3^{(j-k)\alpha}. \tag{P}\label{eq:3.3:P}
\]
Indeed restrict $g$ to the union $Z$ of the sets in $X$ where
$\big|\,|x-y_Q|-t(x)\,\big|\le R\delta_j$ for these points.
The tail estimate after \eqnlink{3.3:L} with $A=2$ ensures that each point
still has at least half the required value. The union lies in the
$(R+\sqrt d)\delta_k$ neighborhood of the shells of radii $E$ about
the centre of $Y$, and also in a ball of bounded dimensional radius.
Thus $|Z|\le C_d r^{-1}\delta_k^\alpha$, using the ball bound when
the width exceeds one. Sampling gives at most
$C_da^{-2}\delta_j^{-\alpha}|Z|$ points, proving \eqnlink{3.3:P}.

\paragraph{Decomposition of a test function.}
Let $g$ now be bounded, nonnegative and of bounded support. Put
$X_i=\{2^i\le g<2^{i+1}\}$ and $g_i=2^{-i}g\mathbf1_{X_i}$, so
$g=\sum_i 2^i g_i$. Start with finitely many levels.
Use $U_{j,a,i}$ for the union of the marked cubes for $g_i$
at scale $j$ and height $a$. For each $a=1,1/2,\ldots$, by \eqnlink{3.3:G}
and $d-\beta q=\alpha$,
\[
 \sum_{i,j}(2^i3^{j\beta})^q |U_{j,a,i}|
 \le C_d a^{-D}\sum_i 2^{iq}|X_i|
 \le C_d a^{-D}\|g\|_q^q .
\]

\paragraph{Summation at comparable heights.}
Group pairs $(i,j)$ by $2^\ell\le2^i3^{j\beta}<2^{\ell+1}$.
For fixed $j,\ell$ there is exactly one possible integer $i$.
Let $N_\ell$ be the sum of the corresponding marked indicators.
For every $u\ge1$ we claim
\[
 \int N_\ell^u\le C_{d,u}(1+\log(1/a))^u\int N_\ell .
 \tag{A}\label{eq:3.3:A}
\]
To see this first omit levels with $R\delta_j>1/100$.
In any triadic cube $Y$ of depth $s$, the marked cubes at depth $s+h$
in this group occupy at most
\[
 |Y|\min\{1,C_d r^{-4}3^{-h(d-\alpha)}\}
\]
by \eqnlink{3.3:P}, whether or not $Y$ itself is marked.
If at least $n$ marks occur at one point, take its coarsest marked cube
and a marked descendant of depth at least $n-1$ beyond it. Summing
over $h\ge n-1$ by the geometric series and then over the former cubes gives a level set bound of
$C_d\min\{1,r^{-4}3^{-(n-1)(d-\alpha)}\}\int N_\ell$.
Here the bound without decay uses the first moment directly.
Summing against $n^u-(n-1)^u$ gives \eqnlink{3.3:A}, by splitting at a sufficiently
large dimensional constant times $1+\log(1/r)$. The omitted levels have
pointwise count at most $C_d(1+\log(1/r))$, proving \eqnlink{3.3:A} for them as well.
Use $(x+y)^u\le2^{u-1}(x^u+y^u)$ to combine.

For nonnegative integers $N_\ell$ with finite support one has
\[
 \left(\sum_\ell 2^\ell N_\ell\right)^q
 \le C_q\sum_\ell 2^{q\ell}N_\ell^{q+1}.
\]
Indeed if $\ell_0$ is the largest occupied level, apply H\"older to
$2^{\ell/(q+1)}$ and $2^{q\ell/(q+1)}N_\ell$ with exponents $(q+1)/q,q+1$ for $\ell\le\ell_0$,
then use $2^{q\ell_0}\le\sum_\ell 2^{q\ell}N_\ell^{q+1}$.
Apply this pointwise and use \eqnlink{3.3:A} with $u=q+1$. Taking $q$th roots gives
\[
 \left\|\sum_{i,j}2^i3^{j\beta}\mathbf1_{U_{j,a,i}}\right\|_q
 \le C_d(1+\log(1/a))^{1+1/q}a^{-D/q}\|g\|_q.
\]
Here and in \eqnlink{3.3:A} one may first take finite subcollections and then
pass to increasing limits. By the uniform pointwise bound following
\eqnlink{3.3:L}, for every $i,j$,
\[
 |P_j\lambda_{g_i}|\le C_d3^{j\beta}
     \sum_{a=1,1/2,\ldots}a\mathbf1_{U_{j,a,i}} .
\]
Indeed a nonzero value divided by $3^{j\beta}$ either exceeds one
or lies between two consecutive heights. Summing in $a$ is now
possible since $1-D/q>0$, even with the logarithmic factor. Thus
\[
 \left\|\sum_{i,j}2^i|P_j\lambda_{g_i}|\right\|_q\le C_d\|g\|_q .
\]
The multipliers of $\sum_{j=0}^n P_j$ telescope to
$\chi(\delta_n\xi)$, so the signed sums tend to $\lambda_g$ in
distributions for finitely many $i$. It follows by testing against
smooth functions and using $L^p$ duality that
$\|\lambda_g\|_q\le C_d\|g\|_q$. Increasing the finite lists of $i$
gives the same bound by monotone convergence in the pairing with
nonnegative test functions.

For continuous compactly supported $f\ge0$ and a finite list of radii
choose the first maximizing $t(x)$ measurably. Integrating the maximum
against $g$ gives $\int f\,d\lambda_g\le C_d\|f\|_p\|g\|_q$.
Duality proves the desired $L^p$ bound. Increase the finite lists
to a countable dense subset of $E$ and use continuity in $t$ and
monotone convergence. Positivity controls signed or complex data by
$|f|$. The passage to arbitrary representatives is given below for
both parts.

\par\Needspace{93pt}\pdfbookmark[2]{Frequency summation}{sub6}
\subsection*{A frequency summation lemma for the global estimate}
\paragraph{The maximal inequality used below.}
We record the Euclidean ball version of the Hardy--Littlewood
maximal inequality~\cite{HardyLittlewood} and give the covering argument.
Write $\mathcal M_{\rm HL}h(x)$ for the supremum of the averages of
$|h|$ over Euclidean balls centred at $x$. Then
$\|\mathcal M_{\rm HL}h\|_u\le C_{d,u}\|h\|_u$ for $1<u<\infty$.
Indeed for integrable $h$, cover a compact subset of
$\{\mathcal M_{\rm HL}h>\lambda\}$ by finitely many balls of average
above $\lambda$. Select disjoint balls by choosing the largest
remaining ball and deleting all that meet it. Every deleted ball lies
in the triple of a selected ball, so the compact set has volume at
most $3^d\|h\|_1/\lambda$. Pass to the full open set by regularity.
For $h\in L^u$, retaining only $|h|>\lambda/2$ leaves an integrable
function and costs at most $\lambda/2$ in the maximal function.
Integrating the resulting distribution bound gives
\[
 \|\mathcal M_{\rm HL}h\|_u^u\le
 2u3^d\int |h(x)|\int_0^{2|h(x)|}\lambda^{u-2}\,d\lambda\,dx
 \lesssim_{d,u}\|h\|_u^u .
\]

\paragraph{Synthesis of annular pieces.}
For fixed $j\ge1$ let $\widetilde P_{j,m}$ have a smooth multiplier
$\varphi(2^m3^{-j}\xi)$, with $\varphi$ real, even, equal to one on the support
of $\chi(\xi)-\chi(3\xi)$ and compactly supported away from zero.
For finite lists and even integers $s\ge2$,
\[
 \left\|\sum_m \widetilde P_{j,m} h_m\right\|_s
 \le C_{d,s}\left\|\left(\sum_m |h_m|^2\right)^{1/2}\right\|_s .
 \tag{SYN}\label{eq:3.3:SYN}
\]
For every $1<s<\infty$ we also have
$\|\sum_m|\widetilde P_{j,m} h_m|\|_s\le C_{d,s}\|\sum_m|h_m|\|_s$.

\paragraph{Proof.}
Scaling a Schwartz kernel gives an absolute convolution majorized by
a constant times the Hardy--Littlewood maximal operator, by summing
dyadic annuli. Indeed for kernel scale $\rho$, the bound
$C\rho^{-d}(1+|x|/\rho)^{-d-1}$ costs $C\mathcal M_{\rm HL}h$
on $|x|\le\rho$ and $C2^{-k}\mathcal M_{\rm HL}h$ for
$2^k\rho<|x|\le2^{k+1}\rho$, $k\ge0$. Pair the absolute sum with a nonnegative test $w$ in
$L^{s'}$, move the absolute kernels onto $w$ and use the maximal
theorem. This gives the second claim. The same argument for $s/2>1$
and Cauchy--Schwarz with the absolute kernels give
\[
 \left\|\sum_m |\widetilde P_{j,m} h_m|^2\right\|_{s/2}
 \le C_{d,s}\left\|\sum_m |h_m|^2\right\|_{s/2}.
\]
At $s=2$ this last bound follows by integration.

It remains to estimate the sum by the square function of the projected
pieces. Take real even cutoffs and work first on real Schwartz inputs,
put $u_l=\widetilde P_{j,-l} h_{-l}$ and $u=\sum_l u_l$.
Their frequencies lie between $c3^j2^l$ and $C3^j2^l$. In the expansion
of $\int u^s$ a term with largest two indices $l,k$, $l\ge k$, vanishes
if $l-k>A_s$, where $2^{A_s}>(s-1)C/c$, since the frequencies cannot
sum to zero. Group the contributing terms by the largest two indices.
When $l>k$, select the unique factor at $l$ and the number $b\ge1$
at $k$. All remaining factors sum to $(\sum_{n<k}u_n)^{s-1-b}$.
For $l=k$, take the number $b\ge2$ at $l$ and the analogous power
$s-b$. The multinomial constants depend only on $s$.

To estimate each partial sum $\sum_{n<k}u_n$, apply a smooth
low frequency cutoff at $3^j2^k$ to $u$. Its kernel is controlled by
the maximal operator. Only a fixed number of neighboring bands need
correction. For these the cutoff applied to $u_n$ is bounded by
$C\mathcal M_{\rm HL}u_n$. Thus every partial sum is bounded by a constant times
\[
 W=\mathcal M_{\rm HL}u+
 \left(\sum_n|u_n|^2\right)^{1/2}
 +\sup_n\mathcal M_{\rm HL}u_n .
\]
The $L^s$ norm of the last summand is bounded by
$C_{d,s}\|(\sum |u_n|^2)^{1/2}\|_s$ by positivity, since
$|u_n|\le(\sum |u_n|^2)^{1/2}$.

Keep the two largest factors and bound the rest by $C W$.
Using $2|u_lu_k|\le|u_l|^2+|u_k|^2$ and the bounded index gap gives
\[
 \|u\|_s^s\le C_{d,s}\int\left(\sum_l |u_l|^2\right)W^{s-2}.
\]
H\"older and the maximal theorem give the desired estimate by dividing
through if $\|u\|_s$ exceeds the square function norm. Approximation
and separation into real and imaginary parts prove \eqnlink{3.3:SYN}.

\par\Needspace{93pt}\pdfbookmark[2]{Global weak type}{sub7}
\subsection*{Part (ii). Global weak type}

Keep $D=2+1/20<q$. We use the local packing estimate and
the synthesis bounds \eqnlink{3.3:SYN}. Let $X$ be bounded and measurable.
First take a measurable linearization
$t(x)$ using finitely many shells $2^m E$ and split $X$ into disjoint
sets $X_m$ according to the chosen shell, breaking ties by the smaller
index. Write $u_{j,m}=P_{j,m}\lambda_{X_m}$, where $P_{j,m}$ has the
symbol of $P_j$ evaluated at $2^m\xi$. Thus the kernel estimates and
all the local counting estimates apply to $u_{j,m}$ upon dilating
space by $2^{-m}$. In fact $u_{j,m}(2^m y)$ equals $P_j$
applied to the adjoint measure for the set $2^{-m}X_m$ and radii
$2^{-m}t(2^m x)$ on this set. The Jacobian $2^{md}$ in the adjoint
integral cancels the kernel factor $2^{-md}$. In particular
\[
 |u_{j,m}|\le C_d\delta_j^{-\beta},\qquad
 \|u_{j,m}\|_2^2\le C_d\delta_j^{d-1-\beta}|X_m|.
\]
For every $1<s<\infty$ the absolute kernel bound gives
\[
 \left\|\sum_m |u_{j,m}|\right\|_s
 \le C_{d,s}\delta_j^{-1}|X|^{1/s}.
\]
Indeed, since $t(x)\in[2^m,2^{m+1}]$, the translated kernel is bounded
at $y$ by
$C_d\delta_j^{-1}2^{-md}(1+2^{-m}|y-x|)^{-d-1}$.
Pair against a nonnegative test function and sum dyadic annuli
around $x$ to bound the inner integral by $C_d\delta_j^{-1}$
times its Hardy--Littlewood maximal function at $x$. Now use
disjointness of the $X_m$, H\"older's inequality and the maximal
theorem. This handles $j=0$ directly.

For $j\ge1$ partition the nonzero values of $u_{j,m}$ according to
$a=1,1/2,1/4,\ldots$, taking
$a\delta_j^{-\beta}\le |u_{j,m}|<2a\delta_j^{-\beta}$
and including all higher values in the class $a=1$.
Set $r=c_d a^2$ as before. Call a class at level $j$ small if
$\delta_j/r>1/100$ and large otherwise. Write $h_{j,m}$ for the
restriction to the small classes. We reapply a smooth enlarged
annular projection $\widetilde P_{j,m}$ to the two parts separately,
with multiplier one on the support of the symbol of $P_{j,m}$.
Their sum is exactly $u_{j,m}$.

\paragraph{Small classes.}
Here $a\le C_d\delta_j^{1/2}$, so
$|h_{j,m}|\le C_d\delta_j^{1/2-\beta}$. For fixed $j$, let
$F_j=\sum_m\widetilde P_{j,m}h_{j,m}$. At exponent two \eqnlink{3.3:SYN}
and the localized bound above give
\[
 \|F_j\|_2\le C_d\delta_j^{(d-1-\beta)/2}|X|^{1/2}.
\]
Choose an even integer $100q\le s\le102q$. The square function
bound in \eqnlink{3.3:SYN}, followed by
$\sum_m |h_{j,m}|^2\le C_d\delta_j^{1/2-\beta}\sum_m |u_{j,m}|$,
gives
\[
 \|F_j\|_s\le C_d\delta_j^{-(\beta+1/2)/2}|X|^{1/s}.
\]
Interpolate by H\"older with $1/q=\theta/2+(1-\theta)/s$.
Since $d-1-\beta=\beta(q-2)$, the exact exponent of $\delta_j$ is
\[
 \frac{\theta(d-1-\beta)}2-\frac{(1-\theta)(\beta+1/2)}2
 =\frac{q-2}{2q(1-2/s)}
 \left[\beta(1-2q/s)-\frac12\right]>0 .
\]
Here $s\ge100q$ and $\beta>3/5$. In particular the exponent is positive
already in the plane.
Thus $\sum_{j\ge1}\|F_j\|_q\le C_d|X|^{1/q}$.

\paragraph{Large classes.}
Fix $a$. For each $j$ for which the class is large, use the marked
cubes from the local packing argument for each $m$ in physical
coordinates, of side $2^m\delta_j$. Denote their family over all
$m$ by $\mathcal D_j$ and put $N_j=\sum_{Q\in\mathcal D_j}{\bf1}_Q$.
For other $j$ put $\mathcal D_j=\varnothing$, $N_j=0$.
Summing the scaled packing estimates over $m$ yields
\[
 \sum_j 3^{j\beta q}\sum_{Q\in\mathcal D_j}|Q|
 \le C_d a^{-D}|X| .
\]
For fixed $j$ the cubes lie in the dyadic grid scaled by $\delta_j$.
Writing $\ell(U)$ for side length, we claim for each cube $U$ of this grid
\[
 \sum_{Q\in\mathcal D_j:\,Q\subset U}|Q|
 \le C_d(1+\log(1/a))|U| .
\]

First take the shells with $2^m\le\ell(U)$. For marked centers in $U$
the points of $X_m$ where
$\big|\,|x-y_Q|-t(x)\,\big|\le 2^m R\delta_j$ all lie in $X_m\cap U^*$, where $U^*$
is a fixed concentric dilate. For every such center the omitted set
$X_m\setminus U^*$ lies outside its strip. Thus the tail bound preserves
at least half the threshold at every center. After rescaling, apply the
sampling argument using \eqnlink{3.3:L} once to the common input $\mathbf1_{X_m\cap U^*}$. The total volume of the marked cubes from this shell
in $U$ is at most
$C_d a^{-2}\delta_j^{d-\alpha}|X_m\cap U^*|$.
Since $\delta_j\le c_d a^2/100$ and $d-\alpha>1$, summation costs
at most $C_d |U|$.
A shell with $2^m\delta_j>\ell(U)$ contributes no cube contained
in $U$. For $2^m\delta_j\le\ell(U)<2^m$ write $\ell(U)=2^h2^m\delta_j$, $h\ge0$.
In the coordinates scaled by $2^{-m}$, $U$ has side between
$\delta_j$ and one. Cover it by at most $2^d$ triadic cubes of
the nearest larger grid side. Condition \eqnlink{3.3:P} then bounds the
relative marked volume at this $h$ by
$C_d r^{-4}2^{-h(d-\alpha)}$. It is also at most one by disjointness.
Summing the minimum proves the claim, since only $O_d(1+\log(1/a))$
initial terms can exceed one before taking the minimum.

Put $K=C_d(1+\log(1/a))\ge1$ for the resulting constant. The
following elementary estimate holds for $l\ge1$.
\[
 |\{N_j\ge l\}|\le 2\exp(-c l/K)
 \sum_{Q\in\mathcal D_j}|Q|,\qquad l\ge1 .
\]
It suffices to prove it for finite subfamilies. Maximal cubes are
disjoint. Inside each, the integral of the count of marked subcubes,
including itself, is at most $K$ times its volume. The descendants
at which a chain has first accumulated $\lceil 2K\rceil+1$ cubes
therefore occupy at most half the volume, by Markov's inequality.
Start again on these disjoint descendants. Each additional block of
$\lceil 2K\rceil$ strict descendants costs another factor $1/2$.
This gives the estimate, with an absolute $c>0$ small enough, and
increasing limits remove the finiteness restriction.

Write $N_j=\sum_{l\ge1}{\bf1}_{\{N_j\ge l\}}$. For fixed $l$ the sum of $3^{j\beta}$
over indices with $N_j\ge l$ is bounded pointwise by twice its
largest term, first with finite truncations. Its $q$th power is
therefore at most $2^q\sum_j3^{j\beta q}\mathbf1_{\{N_j\ge l\}}$.
By Minkowski in $l$ and the last distribution estimate,
\[
 \left\|\sum_j3^{j\beta}N_j\right\|_q
 \le C_d\sum_{l\ge1}e^{-cl/(qK)}
 \left(\sum_j 3^{j\beta q}\sum_{Q\in\mathcal D_j}|Q|\right)^{1/q}
 \le C_d K a^{-D/q}|X|^{1/q}.
\]
The sum of the absolute values of the large pieces in class $a$
is bounded by $C_d a\sum_j3^{j\beta}N_j$. The same norm estimate
up to a dimensional factor holds after reapplying the projections,
since their absolute kernels are bounded by rescaled integrable
radial decreasing functions. Pairing with a test function and using
the maximal theorem proves this for all pairs $(j,m)$ at once, as
in \eqnlink{3.3:SYN}. Finally
$\sum_{a=1,1/2,\ldots}(1+\log(1/a))a^{1-D/q}<\infty$.
Together with the small classes and level zero this proves the
$L^q$ bound by $C_d|X|^{1/q}$, uniformly in frequency truncations
and the number of shells. For each of finitely many shells the partial sums converge in
distributions by telescoping. Hence
$\|\lambda_X\|_q\le C_d |X|^{1/q}$ for the adjoint of the global
selection on these shells.

For $f\ge0$ continuous and compactly supported take a finite subset
of $\mathcal E$ and choose a measurable maximizing radius. Let $X$
be the set where the maximum exceeds $\lambda>0$, intersected with a
ball of arbitrary radius. Then
\[
 \lambda |X|\le\int f\,d\lambda_X
 \le C_d\|f\|_p |X|^{1/q}.
\]
This gives $|X|\le (C_d\|f\|_p/\lambda)^p$. Increase the balls to
$\mathbb R^d$ and the finite lists to a countable dense subset of
$\mathcal E$. As before, continuity in $t$ gives the full supremum.

\paragraph{Passage to $L^p$ functions in both parts.}
For any nonnegative Borel $f\in L^p$ the function
$\sum_{i\in\mathbb Z}2^i\mathbf1_{\{f>2^i\}}$ lies between $f$ and
$2f$. Enlarge each level set to an open set so that the total of the
$L^p$ norms of the individual errors, including the coefficients,
is at most $\epsilon$. This is possible by outer regularity, allocating
a positive summable sequence of tolerances. The resulting majorant
has norm at most $2\|f\|_p+\epsilon$ and is an increasing limit of
nonnegative compactly supported continuous functions, by taking finite
sums, continuous expanding cutoffs and increasing continuous
approximations of the open indicators by truncated multiples of
distance to the complement. For a full open set use the constant one.
Suprema commute with increasing limits. This proves the two estimates
for $f$ in outer measure up to a fixed factor by letting $\epsilon$
decrease to zero.

For a Borel representative of any complex $f$ choose continuous
compactly supported $f_n$ with $\|f-f_n\|_p\le2^{-2n}$. By the weak
estimate for the global supremum of $A_t|f-f_n|$, the exceptional sets
at height $2^{-n}$ have summable outer measures. Off a null set the
averages therefore converge uniformly in $t\in\mathcal E$, giving
measurability of both suprema in the completion. For any other
representative apply the outer estimate to the indicator of a Borel
null set supporting the difference. Almost every $x$ then gives
spherical measure zero to that set for every radius in $\mathcal E$.
Thus averages in the completed spherical measures have the same
values. This proves both claims of the theorem. \hfill$\square$

\problem{3.4}{The logarithmic entropy condition}
\paragraph{Background.}
At $p=d/(d-1)$ the radial criteria of Seeger, Wainger and Wright
for $d\ge3$ acquire a logarithmic factor
\cite[Theorems~1.3 and~1.4]{SWWrad}. In the plane Seeger, Tao and
Wright \cite[Proposition~1.5]{STWend} showed that divergence of
the logarithmic covering expression can rule out even restricted
weak type $(2,2)$. Problem~3.4 asks whether finiteness suffices for
local strong and global weak type. In the planar example below
we choose the binary digit positions so that the covering numbers
have exactly the permitted growth.

\begin{originalproblem}
Let $d\ge2$, $p=d/(d-1)$ and $\mathcal E_R=R^{-1}(\mathcal E\cap[R,2R])$.
With $N$ and $M_E$ as in \hyperref[sec:3.2]{Problem 3.2}, are the
following comparisons valid with constants depending only on $d$?

\textup{(i)} For every $E\subset[1,2]$,
\[
 \|M_E\|_{L^p\to L^p}\asymp
 \sup_{0<\delta<1/2}
 (\delta N(E,\delta))^{1/p}(\log(1/\delta))^{1/d}.
\]
\textup{(ii)} For every $\mathcal E\subset(0,\infty)$,
\[
 \|M_{\mathcal E}\|_{L^p\to L^{p,\infty}}\asymp
 \sup_{R>0}\sup_{0<\delta<1/2}
 (\delta N(\mathcal E_R,\delta))^{1/p}(\log(1/\delta))^{1/d}.
\]
\end{originalproblem}

\begin{theorem}
Both comparisons fail when $d=p=2$. There is a compact $E\subset[1,2]$
with $N(E,\delta)\asymp(\delta\log(1/\delta))^{-1}$ for
$0<\delta<1/2$ such that $M_E$ is unbounded from $L^2$ to $L^{2,\infty}$.
For $\mathcal E=\bigcup_{k\in\mathbb Z}2^k E$ the right side of
\textup{(ii)} is finite and the left side is infinite.
\end{theorem}

\paragraph{Proof.} Set $d=p=2$. Keep the digit construction and the geometric estimate
of Problem 3.2, but use
\[
 D=\{2^k:k=0,1,2,\ldots\},\qquad m_j=1+\lfloor\log_2 j\rfloor\quad(j\ge1).
\]
Thus $j\le 2^{m_j}\le2j$, and the count by truncated sums gives
\[
 N(E,2^{-j})\asymp\frac{2^j}{j},\qquad
 \sup_{0<\delta<1/2}\delta\log(1/\delta)N(E,\delta)<\infty .
\]
For $2^{-j-1}<\delta\le2^{-j}$, monotonicity bounds the count between
the counts at $j$ and $j+1$, giving the two-sided estimate. The supremum is
the square of the proposed local norm expression.

\par\Needspace{295pt}
\paragraph{Part (i).}
Use $a_j=1/j$ in the smooth test of Problem 3.2. The required growth
condition holds because $2j/(j+1)\ge4/3$ for $j\ge2$. With $W=(1+m_n)^{1/2}$ and
$J=\max(2,\lceil\log_2 W^2\rceil)$ this gives
\[
 \|f_n\|_2^2\lesssim W^{-1}\sum_{j=J}^n \frac{2^{m_j}}{j^2}\lesssim(\log n)^{1/2}.
\]
Because $J=O(\log\log n)$ as $n\to\infty$, the sum of $1/j$ from $J$ to $n$ is comparable to $\log n$. The angular range in the geometric estimate depends on $m_n$, which
now grows like $\log n$. In particular the set where one radius works
for every $j$ has area at least $c(\log n)^{-1/2}$. We obtain
\[
 \|M_E f_n\|_{2,\infty}^2
 \gtrsim (1+m_n)^{-1/2}\left(\sum_{j=J}^n\frac1j\right)^2
 \gtrsim(\log n)^{3/2}.
\]
The ratio of the squared norms tends to infinity at least as fast as
$\log n$. This disproves even the corresponding local weak bound.

\paragraph{Part (ii).}
For $\mathcal E=\bigcup_{k\in\mathbb Z}2^k E$, the counting argument of
Problem 3.2 gives $N(\mathcal E_R,\delta)\le3N(E,\delta/2)$ for every
$R$. Since $\delta\log(1/\delta)\le 2(\delta/2)\log(2/\delta)$,
the global expression is finite. The same weak bound fails because
$M_{\mathcal E} f_n\ge M_E f_n$.

The proof concerns general, nonradial test functions. It gives no
conclusion about sufficiency of the logarithmic condition for $d\ge3$.
\hfill$\square$

\problem{4.1}{Which weights give boundedness?}
\proofspacing{.965}\paragraph{Background.}
Duoandikoetxea and Vega~\cite{DVweights} determined the power weights
$|x|^\alpha$ for dyadic radii and obtained the range for all positive radii
apart from the endpoint $\alpha=1-d$. Lee~\cite{LeeWeights} and Fraccaroli, Lee, Lei,
Roos and Seeger~\cite[Theorem~1.1]{FLLRS} settled that endpoint.
For general radii, the work of Duoandikoetxea and Seijo~\cite{DSweights}
led to a description of the power-weight range up to endpoints in
\cite[Theorem~1.1]{FRSweights}. Sparse bounds also give sufficient
conditions for broader classes of weights~\cite{BFP,LaceySparse}.
Problem~4.1 asks for a characterization for arbitrary $w$.
The test below recovers the optimal norm from weighted cap integrals
on finite partitions. The number of tests grows with the resolution.

\begin{originalproblem}
Given $E\subset(0,\infty)$ and $1\le p\le\infty$, characterize the
locally integrable weights $w\ge0$ for which $M_E f=\sup_{t\in E}|A_tf|$
is bounded on $L^p(\mathbb R^d,w\,dx)$.
\end{originalproblem}

For $1\le p<\infty$ first test on continuous compactly supported
functions. Choose a countable dense subset
$E_0\subset E$. For every integer $n\ge1$ partition $[-2^n,2^n)^d$
into half-open cubes of side $2^{-n}$. Label each output cube $I$ by
one radius $t_I\in E_0$. Independently use $J$ to index the input cubes
in the same partition. The data are
\[
 W_J=\int_J w,\qquad
 H_{IJ}=\int_I \sigma\{\omega:x-t_I\omega\in J\}\,w(x)\,dx .
\]
Omit rows of zero weight. Require that a column with $W_J=0$ be zero,
and then omit it. In the remaining array put
\[
 B_{IJ}=\frac{H_{IJ}}{W_I^{1/p'}W_J^{1/p}},\qquad 1/p'=1-1/p .
\]
Choose any rational probability table $\pi$ on the entries with $B_{IJ}>0$,
with row and column sums $\pi_I,\pi^J$. Only positive entries of $\pi$
are used in the product.

\begin{theorem}
For $1\le p<\infty$ the operator $M_E$ is bounded on $L^p(w)$ if and
only if the zero-column condition above holds and
\[
 \boxed{\quad
 \sup_{n,\,(t_I),\,\pi}
 \prod_{\pi_{IJ}>0}
 \left(\frac{B_{IJ}\,\pi_I^{1/p'}(\pi^J)^{1/p}}{\pi_{IJ}}\right)^{\pi_{IJ}}
 <\infty .\quad} \tag{2}\label{eq:4.1:2}
\]
The supremum is the optimal norm. A failed zero-column condition gives
infinite norm, and an empty collection has value zero. If $p=1$ the
test reduces to $\sum_I H_{IJ}\le C W_J$ for every $J$ and labeling.
For $p=2$ one may instead test the largest eigenvalue of $B^\top B$
against $C^2$.

For $p=\infty$, $E\ne\varnothing$ and $w$ not identically zero,
boundedness on continuous tests is equivalent to full support of $w\,dx$.
Boundedness for all measurable representatives is equivalent to $w>0$
almost everywhere. In either case the norm when finite is one.
\end{theorem}

There is a useful extension. For $1\le p,q<\infty$, input weight $w$,
output weight $v$ and $V\subset\mathbb R^d\times(0,\infty)$, label
by $(u_I,t_I)$ from a countable dense subset of $V$. Put $V_I=\int_I v$.
Use $x+u_I-t_I\omega$ in the membership test and $v(x)$ in the integral.
Omit zero $V_I$ rows. Replace $W_I^{1/p'}$ by $V_I^{1/q'}$ and
$\pi_I^{1/p'}$ by $\pi_I^{1/q'}$. This gives the exact
$L^p(w)\to L^q(v)$ norm for the operator of Problem 7.1. We prove both
statements at once.

\subsection*{Proof of the characterization}
First consider a finite nonnegative matrix $B$. For nonnegative vectors
$z,y$ of norms $\|z\|_{\ell^p}=\|y\|_{\ell^{q'}}=1$ the sum
$\sum B_{IJ}y_Iz_J$ is the supremum of
\[
 \prod_{\pi_{IJ}>0}
 \left(\frac{B_{IJ}y_Iz_J}{\pi_{IJ}}\right)^{\pi_{IJ}} .
\]
The upper bound follows by the weighted arithmetic-geometric mean
inequality, and equality, for a positive sum, uses $\pi$ proportional to
the summands. Real tables can be approximated within their support by
rational ones. For fixed $\pi$ the largest $\prod_J z_J^{\pi^J}$ equals
$\prod_J(\pi^J)^{\pi^J/p}$, by applying the same inequality to
$z_J^p/\pi^J$ with weights $\pi^J$ and then taking $z_J^p=\pi^J$.
The row calculation is identical with $q'$ or, when $q'=\infty$, one may
take every $y_I=1$. Interchanging the suprema and using duality proves
the product formula for the matrix norm. Positivity allows absolute values
on both vectors. The column-sum and eigenvalue descriptions follow from
the elementary formulas for the $\ell^1$ and $\ell^2$ operator norms.

For necessity take a nonnegative function constant with value $c_J$ on
each input cube and zero outside the box. Such a step function may be
approximated by uniformly bounded continuous functions supported in a
fixed larger box and converging off the finitely many faces. This gives
convergence in $L^p(w)$. For any fixed sphere and centre, the preimage
of each face has surface measure zero since $d\ge2$ and the radius is
positive. Hence the selected averages converge pointwise by dominated
convergence. Fatou's lemma transfers the inequality to this selection.
A column of input mass zero must therefore have zero output integral.
Jensen's inequality for $v\,dx/V_I$ on $I$ gives
\[
 \sum_I V_I\left(\frac{\sum_J H_{IJ}c_J}{V_I}\right)^q
 \le C^q \left(\sum_J W_J c_J^p\right)^{q/p}.
\]
Putting $z_J=W_J^{1/p}c_J$ gives precisely the matrix bound.

Conversely, fix a finite list of parameters from the dense subset.
For any nonnegative $f\in C_c$, approximate $f$ uniformly by taking its
value at each cube centre, extending by zero outside the box, for $n$
large enough that the support is inside. This gives $L^p(w)$ convergence
as well. For each output cube choose a label from the list maximizing
the $v$-average there of its spherical average of the step function. The
matrix bound controls the $L^q(v)$ norm of the resulting piecewise
constant function by $C$ times the input norm. On the positive-mass
cubes the error from the desired finite maximum is bounded by the uniform
approximation error plus the modulus of continuity of $f$ at
$\sqrt d\,2^{-n}$, since translation and averaging preserve this modulus.
Zero-mass cubes at all levels together are $v$-null. Fatou gives the
finite-maximum inequality. Increase the list and use continuity in the
parameters to get the full supremum, then dominate a signed input by its
absolute value. This proves equality of the constants.

\par\Needspace{350pt}
\paragraph{Representatives and the remaining exponents.}
We first use Borel representatives. A Lebesgue measurable input differs
from one only on a Borel null set. Applying the following argument to its
indicator shows that for $v\,dx$-almost every center, that set has surface
measure zero for every allowed parameter. If $f\ge0$ has finite weighted norm and $b>1$, the function
$\sum_{j\in\mathbb Z}(b-1)b^j\mathbf1_{\{f>b^j\}}$ lies between $f$ and
$bf$. Enlarge each level set to an open set with the sum of the weighted
$L^p$ errors after multiplication by these coefficients less than a given
$\varepsilon>0$, using outer regularity and a summable allocation.
The resulting lower semicontinuous majorant is an increasing limit of
continuous compactly supported functions. For example approximate open
indicators by the minimum of one and $n$ times distance to the complement,
use a continuous expanding spatial cutoff and take increasing finite sums.
Monotone convergence and commutation of suprema give the outer norm bound
$C(b\|f\|_{L^p(w)}+\varepsilon)$. Let $b\downarrow1$ and
$\varepsilon\downarrow0$. Approximating an arbitrary input by continuous
ones with summable norm errors now shows that the averages converge
uniformly over the parameters almost everywhere for $v\,dx$, proving
measurability in the completion and independence of the representative.

For $p=\infty$ suppose $E\ne\varnothing$ and $w$ is nonzero.
For continuous tests boundedness holds exactly when $w\,dx$ has full
support. Then the norm is one by a large cutoff. Conversely every
sphere of a fixed allowed radius about a support point must lie in the
support, since a bump off it would have positive average nearby.
Two such steps reach the closed ball of twice that radius and iteration
reaches all points.

For all representatives one needs $w>0$ almost everywhere. Indeed,
applying a fixed average to $\mathbf1_{\{w=0\}}$ and using Fubini
forces $\{w>0\}$ to be invariant modulo null sets under almost every
translation on that sphere, using antipodal symmetry for both inclusions.
Translation continuity in $L^1_{\rm loc}$ gives the whole sphere,
hence all translations. Fubini makes the set conull. Conversely
the spherical maximal theorem of Stein for $d\ge3$ and Bourgain for $d=2$
\cite{Stein76,Bourgain86} gives
$\|\sup_{t>0} A_t|f|\|_r\lesssim_{d,r}\|f\|_r$ for $d/(d-1)<r<\infty$.
The preceding majorant argument on $L^r$
therefore makes Lebesgue null changes invisible for almost every centre
uniformly over the radii, giving the assertion.
\problem{4.3}{Sparse domination on the open edges}
\paragraph{Background.}
Lacey~\cite{LaceySparse} obtained the interiors of the sparse regions
for the full and lacunary maximal operators. The general correspondence
with local improving bounds in~\cite{BRSsparse} also concerns interiors.
For lacunary radii Oberlin~\cite[Theorem~3 of the preprint]{OberlinSparse}
obtained bounds with logarithmic losses on the averages.
The two parts of the present problem concern the unmodified averages.
For the usual choice of adjacent lattices, part~(i) was solved in
\href{https://hexagonmath.org/2612.04093v3}{Hexagon 2612.04093v3}
(solved by AI on 19 December 2026) and part~(ii) in
\href{https://arxiv.org/abs/2611.25511}{arXiv:2611.25511}
(submitted 19 November 2026).
We use one stopping argument for both parts. A random choice of signs
reduces the extra lacunary estimate to Christ's Hardy space theorem.

Write $M f=\sup_{t>0}|A_t f|$ and $M_{\rm lac}f=\sup_{k\in\mathbb Z}|A_{2^k}f|$.
For a cube $Q$ put $\langle f\rangle_{Q,r}=(|Q|^{-1}\int_Q|f|^r)^{1/r}$.
A collection $\mathcal S$ is sparse if there are disjoint measurable
$E_Q\subset Q$ with $|E_Q|>|Q|/2$. For simple functions the proposed bound is
\[
 \left|\int Tf\,g\right|\le C\sup_{\mathcal S}
 \sum_{Q\in\mathcal S}|Q|\langle f\rangle_{Q,r}\langle g\rangle_{Q,s}.
 \tag{Sp1}\label{eq:4.3:Sp1}
\]
In $\operatorname{Sp}_{\mathcal D}(r,s)$ the cubes must all belong to a
single dyadic lattice $\mathcal D$ fixed before the inputs are given,
as in the definition preceding \cite[\hyperlink{cite.RSsurvey}{(4.1)}]{RSsurvey}.
In $\operatorname{Sp}_{\rm adj}(r,s)$ the supremum also allows a choice
of one of a fixed finite family of adjacent lattices, specified below.

\begin{originalproblem}
For $d\ge2$ write $P_1=(0,1)$, $P_3=((d-1)/d,(d-1)/d)$,
\[
 P_4=\left(\frac{d(d-1)}{d^2+1},\frac{d^2-d+2}{d^2+1}\right),
 \qquad V=\left(\frac d{d+1},\frac d{d+1}\right).
\]
\textup{(i)} Does $M$ satisfy \eqnlink{4.3:Sp1} when $(1/r,1/s)$ lies on
either of the open segments $P_1P_4$ and $P_4P_3$?

\textup{(ii)} Does $M_{\rm lac}$ satisfy \eqnlink{4.3:Sp1} on the open
segments from $(0,1)$ and $(1,0)$ to $V$?
\end{originalproblem}

\begin{theorem}
On each of the four indicated open segments the corresponding operator belongs
to $\operatorname{Sp}_{\rm adj}(r,s)$, with constant depending only on
$d,r,s$. For a single fixed dyadic lattice $\mathcal D$, neither
operator belongs to $\operatorname{Sp}_{\mathcal D}(r,s)$ for any
$1/r+1/s>1$. In particular the answers to both parts depend on the
order in which the lattice and the inputs are chosen.
\end{theorem}

\paragraph{Proof for a fixed lattice.}
Take a lattice cube of side $L>4$ and centre $z$. Let $f,g$ be the
indicators of balls of radius $1/8$ about $z-e_1/2,z+e_1/2$ respectively.
The radius one average of $f$ is bounded below by a dimensional
constant on the concentric half of the second ball, by integrating
over $|\omega-e_1|<1/16$. The pairing is bounded below independently
of $L$. The two balls lie on opposite sides of the plane bisecting
the cube in its first coordinate. A contributing cube must therefore
be the given cube or an ancestor. Even summing over all of these
gives at most $C\sum_{j\ge0}(2^jL)^{d(1-1/r-1/s)}$, which tends to
zero. This proves the negative assertion.

\subsection*{One stopping argument for the two operators}
We give the grid construction explicitly, in the spirit of
\cite{LernerNazarov}. At side $2^j$ use the cubes
$2^j([0,1)^d+n+(-1)^j\omega/3)$ with $n\in\mathbb Z^d$, for each fixed
$\omega\in\{-1,1\}^d$. Consecutive generations nest since twice the
coarser shift minus the finer one is integral. Each lattice contains
every compact set in a sufficiently large cube, since zero is at distance
at least $2^j/3$ from each coordinate grid. The two sets of endpoints
in each coordinate are separated by at least $2^j/3$. Thus a ball
of radius $2^{k+1}$ lies inside a cube of side $2^{k+4}$ in at least
one lattice, by choosing the shifts coordinate by coordinate.

First take bounded nonnegative inputs of compact support and a finite
list of allowed radii. For every $x$ in the support of $g$ choose
a maximizing radius $t(x)$, an integer $k$ with $2^k\le t(x)<2^{k+1}$
and a cube $Q$ as above containing the closed ball about $x$ of radius
$2^{k+1}$. Resolve ties by fixed order. The sets of points assigned
to the cubes are disjoint. Only finitely many cubes occur. Work in
one lattice at a time, beginning at the maximal assigned cubes.

Inside a top cube $R$ normalize $f\mathbf1_R$ and $g\mathbf1_R$ by
$\langle f\rangle_{R,r}$ and $\langle g\rangle_{R,s}$ respectively,
and call the normalized functions $f,g$ for the moment. Zero averages
give zero contribution by Fubini, since the list is finite. Let $H$
denote the uncentred maximal operator over cubes. Stop at maximal
dyadic subcubes of $R$ contained in
\[
 \{H(f^r)>C_d\}\ \cup\ \{H(g^s)>C_d\}.
\]
Their total measure is less than $|R|/2$. Indeed for a level $\lambda$
the cubes witnessing $Hh>\lambda$ cover each compact subset of that
set by finitely many interiors, enlarging slightly if needed. Greedily
retaining disjoint cubes in decreasing order of side, their triples
cover that subset and their volumes sum to at most $\|h\|_1/\lambda$.
Take $C_d>4\cdot3^d$. Retain only stops containing an assigned cube.
Recurse there with fresh normalizations.

For the assignments left at $R$, write $U$ for the set of assigned
points. It suffices to show
\[
 \int_U A_{t(x)} f(x)\,g(x)\,dx\lesssim |R|. \tag{Sp2}\label{eq:4.3:Sp2}
\]
Indeed each sphere used here lies inside its assigned cube. Undoing
the normalizations and summing gives a sparse form, with witnesses
the parts of the tops outside their stops. The recursion ends since
the assigned cubes have a minimum size. Summing the $2^d$ estimates
costs at most $2^d$ times the largest form.

The part $f\le1$ contributes at most $\int_R g\le|R|$. For $i,j\ge0$
let $F_i=\{2^i<f\le2^{i+1}\}$ and
$G_j=U\cap\{2^j<g\le2^{j+1}\}$, including all $0<g\le2$ for $j=0$.
Put $X_i=2^{ri}|F_i|$ and $Y_j=2^{sj}|G_j|$.
Then $\sum_i X_i\le|R|$ and $\sum_jY_j\le2|R|$.
For $x\in U$ with scale $k$, its assigned cube $Q$ contains a point
outside the exceptional set. Any ball $B(x,u)$ with $u\ge2^k$ and
that point fit in a cube of side $O_d(u)$. Consequently
\[
 |F_i\cap B(x,u)|\lesssim 2^{-ri}u^d,\qquad
 |G_j\cap Q|\lesssim 2^{-sj}|Q|. \tag{Sp3}\label{eq:4.3:Sp3}
\]

\subsection*{A local estimate for pairs of level sets}
Fix $i,j$, write $F=F_i$, $G=G_j$ and let $G_k^*$ consist of the
points of $G$ assigned to scale $k$. We prove that for $N\ge1$
\[
 \int_G A_{t(x)}\mathbf1_F(x)\,dx
 \lesssim N2^{-ri}|G|
   +N^{-\gamma}2^{-sj(1/a-1/b)} |F|^{1/a}|G|^{1-1/a}.
 \tag{Sp4}\label{eq:4.3:Sp4}
\]
For $M$ use any of the following triples $(a,b,\gamma)$.
When $d\ge3$ they are
\[
 (2,2,(d-2)/2),\qquad
 \left(2,\frac{2(d+1)}{d-1},\frac{d^2-2d-1}{2(d+1)}\right).
\]
When $d=2$ take $0<\theta\le1$ and
\[
   1/a=(4-\theta)/8,\qquad 1/b=(12-7\theta)/24,\qquad
   \gamma=\theta/24.
\]
For $M_{\rm lac}$ we use instead
\[
 1<a\le2,\qquad b=a,\qquad \gamma=(d-1)(1-1/a).
\]

Use a smooth radial low pass $\Phi$ equal to one near zero with compact
support, and put $\psi(\xi)=\Phi(\xi)-\Phi(2\xi)$. Let $P_l$ have symbol
$\psi(2^{-l}\xi)$ for $l\in\mathbb Z$. We take the partition used for
estimate \eqnlink{5.10:4} in the proof of \hyperref[sec:5.10]{Theorem 5.10}.
Choose $m_0\ge0$ with $2^{m_0}\le N<2^{m_0+1}$. On $G_k^*$ split the
input into the low pass with symbol $\Phi(2^{k-m_0}\xi)$ and the pieces
$P_{m-k}$, $m>m_0$. This identity holds in $L^2$, hence also after
averaging at a finite list of radii and integrating over $G$ by
Cauchy--Schwarz.

\paragraph{The low frequencies.}
After rescaling by $2^k$, the convolution kernel of the low pass
followed by a spherical average of radius $t\in[1,2]$ is bounded by
$C N(1+|z|)^{-2d}$. Indeed its absolute value is at most
\[
 C N^d\int_{S^{d-1}}(1+N|z-t\omega|)^{-3d}\,d\sigma(\omega).
\]
For $|z|>4$ use $|z-t\omega|\ge |z|/2$. Otherwise, the set
$|z-t\omega|\le h$ has measure $O(h^{d-1})$, since any two of its
points are within $2h$ of each other. Split at $h=1/N$ and double
$h$ successively to obtain the bound. On returning to scale $2^k$,
sum over balls of radii $2^{k+n}$, $n\ge0$, using \eqnlink{4.3:Sp3}.
The result is at most $CN2^{-ri}$ at each assigned point, proving
the first term of \eqnlink{4.3:Sp4}.

\paragraph{High frequencies for all radii.}
Fix $m>m_0$. Write $v_k=\widetilde P_{m-k}\mathbf1_F$, where the
smooth annular multiplier $\widetilde P_l$ equals one on the support
of $P_l$ and is obtained by scaling a fixed cutoff. Thus
$P_{m-k}v_k=P_{m-k}\mathbf1_F$. For the full-operator triples,
estimate~\eqnlink{5.10:4} proved below from \cite{Lee03} gives
\[
 \left\|\sup_{2^k\le t\le2^{k+1}}|A_tP_{m-k}h|\right\|_b
 \lesssim 2^{-m\gamma}2^{-kd(1/a-1/b)}\|h\|_a .
\]
This follows from its unit-scale form by dilation. We need the
following localized consequence. Put $D=1/a-1/b$ and $L=2^{k+4}$.
For an assigned cube $Q$ of side $L$ one has
\[
 \left\|\sup_{2^k\le t\le2^{k+1}}|A_t P_{m-k}v_k|\right\|_{L^b(Q)}
 \lesssim 2^{-m\gamma}|Q|^{-D}
 \sum_{n\in\mathbb Z^d}(1+|n|)^{-d-1}
 \|v_k\|_{L^a(Q+Ln)} . \tag{Sp5}\label{eq:4.3:Sp5}
\]
In fact, split $v_k$ over the translates $Q+Ln$. For $|n|_\infty\le2$
use the preceding estimate. Otherwise, when $x\in Q$, $y\in Q+Ln$,
one has $|x-t\omega-y|\gtrsim_d L|n|$. The kernel of $P_{m-k}$
there is at most $C_A L^{-d}2^{md}(1+2^m|n|)^{-A}$ for each $A$.
Take $A>2d+1+\gamma$ and use H\"older on the input cube and the
output cube. This proves \eqnlink{4.3:Sp5}, first for finite sums and
then by $L^a$ convergence.

By H\"older the integral over $G_k^*\cap Q$ is at most the norm on
the left of \eqnlink{4.3:Sp5} times $|G_k^*\cap Q|^{1-1/b}$.
By \eqnlink{4.3:Sp3},
\[
 |Q|^{-D}|G_k^*\cap Q|^{1-1/b}
 \lesssim 2^{-sjD}|G_k^*\cap Q|^{1-1/a}.
\]
For each $n$ apply H\"older over $(k,Q)$. At fixed $k$ the translated
cubes have disjoint interiors, and over all $(k,Q)$ the assigned sets
are disjoint. Summing the weights in $n$ gives an upper bound
\[
 C2^{-m\gamma}2^{-sjD}
 \left(\sum_k\|v_k\|_a^a\right)^{1/a}|G|^{1-1/a}.
\]
Here $a\ge2$ and $\|v_k\|_\infty\lesssim1$ by the scaled kernel's
$L^1$ bound. Thus $\sum_k\|v_k\|_a^a\lesssim\sum_k\|v_k\|_2^2
\lesssim |F|$ by Plancherel and the bounded overlap of the annuli.
Summation in $m$ proves \eqnlink{4.3:Sp4} for $M$.

\subsection*{The additional estimate for dyadic radii}
For $m\ge1$ put
\[
 T_m h=\sup_{k\in\mathbb Z}|A_{2^k}P_{m-k}h|.
\]
We show for $1<a\le2$ that
\[
 \|T_m\mathbf1_F\|_a\lesssim_a
 2^{-m(d-1)(1-1/a)}|F|^{1/a}. \tag{Sp6}\label{eq:4.3:Sp6}
\]
H\"older on $G$ followed by geometric summation over $m>m_0$ then
gives exactly the second term of \eqnlink{4.3:Sp4} with $b=a$.

First, $\|T_mh\|_2\lesssim 2^{-m(d-1)/2}\|h\|_2$. Bound the supremum
by the square sum, use Plancherel and bounded overlap, and apply
$|\widehat\sigma(\xi)|\lesssim(1+|\xi|)^{-(d-1)/2}$ on the rescaled
annulus $|\xi|\asymp2^m$. The Fourier decay is proved in the
\hyperref[sec:5.1]{proof of Theorem 5.1}.

We also have $\|T_m h\|_{1,\infty}\lesssim\|h\|_{H^1}$ uniformly in
$m$. The precise input is Christ's theorem~\cite{Christ88}, which
gives $\|M_{\rm lac}u\|_{1,\infty}\le C_d\|u\|_{H^1}$ on Euclidean
real Hardy space. We use its atomic description~\cite{CW77} with
atoms supported on cubes $B$, of mean zero and $L^2$ norm at most
$|B|^{-1/2}$, and norm equivalent to the infimum of sums of absolute
coefficients. Cube atoms in place of ball atoms give equivalent norms
by enclosing either shape in the other with comparable volume.

To see the uniform bound, restrict $k$ to a finite set $I$ and put
$U_\varepsilon=\sum_{k\in I}\varepsilon_k P_{m-k}$ for independent
uniform signs. These operators are uniformly bounded on $H^1$.
Indeed they are $L^2$ bounded by overlap. Their kernels $K$ obey
$|\nabla K(x)|\lesssim |x|^{-d-1}$ for $x\ne0$, by summing
$C2^{l(d+1)}(1+2^l|x|)^{-d-2}$ separately above and below $2^l|x|=1$.
For an atom $h$ on $B$, the image $v=U_\varepsilon h$ has integral
zero and satisfies
\[
 |v(x)|\lesssim\ell(B)|x-c_B|^{-d-1}\qquad(x\notin 2B),
\]
where $c_B$ is the centre. This follows by subtracting $K(x-c_B)$
and using $\|h\|_1\le1$. For $B_j=2^{j+1}B$, cut $v$ into $v_0$ on
$B_0$ and $v_j$ on $B_j\setminus B_{j-1}$ for $j\ge1$.
The $L^2$ bound and the decay imply $\|v_j\|_2\lesssim
2^{-j}|B_j|^{-1/2}$. Put $c_j=\int v_j$ and $b_j=\mathbf1_{B_j}/|B_j|$.
Each $v_j-c_jb_j$ is a multiple of an atom with coefficient $O(2^{-j})$.
The remainder equals
\[
 \sum_{j\ge0}c_j b_j=\sum_{j\ge0}\left(\sum_{h=0}^j c_h\right)(b_j-b_{j+1}).
\]
The inner sum is $O(2^{-j})$ since $\sum c_j=0$, and each difference
is a bounded multiple of an atom on $B_{j+1}$. This gives the asserted
bound by summing atomic decompositions.

At a point where the finite supremum exceeds $\lambda$, fix a witnessing
$k$. Conditional on the other signs, one choice of $\varepsilon_k$
makes $|A_{2^k}U_\varepsilon h|>\lambda$, since the two possible
values before taking absolute values differ by $2A_{2^k}P_{m-k}h$.
Hence the measure of that level set is at most twice the expectation
of $|\{M_{\rm lac}U_\varepsilon h>\lambda\}|$. Christ's estimate
and the uniform atomic bound prove the claim upon increasing $I$.

\paragraph{Summing the atomic pieces.}
For clarity we derive the needed interpolation just for indicators.
For $l\ge0$ replace $\mathbf1_F$ by its mean on each maximal dyadic
cube of density greater than $2^{-l}$, calling the result $u_l$.
Thus $u_0=\mathbf1_F$. Maximal cubes exist since $|F|<\infty$.
By differentiation and the parent bound,
$\|u_l\|_\infty\le2^d2^{-l}$ and $\|u_l\|_1=|F|$.
The difference $h_l=u_l-u_{l+1}$ is supported on the union of the
maximal cubes at level $l+1$ and has mean zero on each, by nesting.
The sum of their volumes is at most $2^{l+1}|F|$. The bound
$|h_l|\lesssim 2^{-l}$ therefore gives
\[
 \|h_l\|_{H^1}\lesssim |F|,\qquad
 \|h_l\|_2^2\lesssim 2^{-l}|F|.
\]
Indeed on a cube $B$ its atomic coefficient is at most $C2^{-l}|B|$.
For $1<a<2$, integrate $a\lambda^{a-1}$ times the distribution bound
\[
 |\{T_mh_l>\lambda\}|
 \lesssim |F|\min\{\lambda^{-1},\,2^{-m(d-1)-l}\lambda^{-2}\}.
\]
Splitting at $\lambda=2^{-m(d-1)-l}$ gives
$\|T_mh_l\|_a^a\lesssim_a |F|2^{-(a-1)(m(d-1)+l)}$.
The norms sum geometrically over $l$. Since $u_l\to0$ in $L^2$ and
$|T_m\mathbf1_F-T_m(\mathbf1_F-u_l)|\le T_m u_l$, the $L^2$
estimate gives convergence of the images of the partial sums in $L^2$.
Fatou's lemma along a subsequence proves \eqnlink{4.3:Sp6}. The case $a=2$ was proved directly.

\subsection*{Why the two level sums converge}
For any admissible triple in \eqnlink{4.3:Sp4}, set
\[
 w=\frac{\gamma+1/a}{1+\gamma},\qquad
 z=1-\frac{1/b}{1+\gamma},\qquad
 N=2^{[ri(1-1/a)+sj/b]/(1+\gamma)}.
\]
This choice is at least one. Substitute $|F|=2^{-ri}X_i$ and
$|G|=2^{-sj}Y_j$ in \eqnlink{4.3:Sp4} and multiply by $2^{i+j}$.
The two terms have the same exponential factor because
$N^{1+\gamma}=2^{ri(1-1/a)+sj/b}$. Using
$X_i^{1/a}Y_j^{1-1/a}\le X_i+Y_j$ gives
\[
 2^{i+j}\int_{G_j} A_{t(x)}\mathbf1_{F_i}(x)\,dx
 \lesssim 2^{(1-rw)i+(1-sz)j}(X_i+Y_j). \tag{Sp7}\label{eq:4.3:Sp7}
\]
The same bound for $(w,z)=(0,1)$ follows from
$A_t\mathbf1_{F_i}\le1$.

For each of our open segments and each point $(1/r,1/s)$ on it, we
now have \eqnlink{4.3:Sp7} at two points of the same line, one on either
side. Indeed for $d\ge3$ the full triples give $P_3$ and $P_4$.
In the plane they give
\[
 w=\frac{12-2\theta}{24+\theta},\qquad z=2-3w,
\]
which starts at $P_4$ for $\theta=1$ and approaches $P_3$ as
$\theta\downarrow0$. For lacunary radii, writing $h=1-1/a$ gives
\[
 w=1-\frac{h}{1+(d-1)h},\qquad z=d(1-w).
\]
As $h$ runs from $1/2$ down to zero these points run from $V$ towards
$(1,0)$. The trivial point $(0,1)$ supplies the other end for the
remaining two segments.

Write the line in question as $z=c-b_0 w$ with $b_0>0$. Then
$(1-rw)i+(1-sz)j=(1/r-w)(ri-b_0sj)$. Taking the smaller of the two
bounds in \eqnlink{4.3:Sp7} gives $C2^{-\varepsilon|ri-b_0sj|}(X_i+Y_j)$
for some $\varepsilon>0$. For fixed $i$, the sum of the exponential
over $j$ is at most $2/(1-2^{-\varepsilon b_0s})$, by splitting at
$ri/(b_0s)$. The sum over $i$ for fixed $j$ is bounded in the same way
with step $r$. Summing first against $X_i$ and then against $Y_j$
proves \eqnlink{4.3:Sp2}, since the level-set expansion costs a factor of
at most four.

\paragraph{Removing the finite restrictions.}
For nonnegative compactly supported continuous inputs take an increasing
sequence of finite radius lists with dense union. Continuity in $t$
and monotone convergence give \eqnlink{4.3:Sp1}. For bounded measurable
compactly supported inputs, the representative argument at the end of
\hyperref[sec:4.1]{Theorem 4.1}, with an unweighted exponent
$p>d/(d-1)$, shows that $t\mapsto A_tf(x)$ is continuous for almost
every $x$, as the uniform limit of continuous averages. Hence the same
argument applies directly to the finite-list estimate for these inputs.
For nonnegative simple functions truncate to increasing balls. The
right side for the truncations is bounded by the original supremum,
and monotone convergence applies on the left. For signed or complex
inputs use absolute values. \hfill$\square$

\problem{5.1}{The type set for a prescribed set of radii}

\paragraph{Background.}
For $E=[1,2]$, the description of the closure of the improving region
goes back to Schlag~\cite{Schlag97} and his joint work with
Sogge~\cite{SchlagSogge97}. Lee obtained boundary estimates~\cite{Lee03},
and Lee and Zhao settled the last strong endpoint for that
interval~\cite{LZ26}. For restricted radii, Anderson, Hughes, Roos
and Seeger showed why both Minkowski and Assouad dimensions
matter~\cite{AHRS21}. Roos and Seeger classified the possible closures
and determined them for finite unions of quasi-Assouad regular
sets~\cite[Theorems~1.2 and~1.4]{RS23}. For radial inputs in the
plane, Beltran, Roos and Seeger~\cite[Theorem~1.2]{BRSrad} described
the region using the Legendre--Assouad function $\nu_E^\sharp$.
Zhao obtained related radial results~\cite{ZhaoRad}. Beltran, Roos,
Rutar and Seeger~\cite[Theorem~1.2]{BRRS25} identified this function
as the Legendre transform of $\theta\mapsto-(1-\theta)\dim_{\mathrm A,\theta}E$,
where $\dim_{\mathrm A,\theta}$ is the Assouad spectrum of Fraser
and Yu~\cite{FY18}. We prove the criterion proposed for general inputs
in \cite[Problem~5.4, equation~\hyperlink{cite.RSsurvey}{(5.10)}]{RSsurvey}.

\begin{originalproblem}
Fix $d\ge2$ and $E\subset[1,2]$. Determine the closure in $[0,1]^2$ of the set $\mathcal T_E$ of pairs $(u,v)=(1/p,1/q)$ for which
\[
 \left\|\sup_{t\in E}|A_tf|\right\|_{L^q(\mathbb R^d)}
 \le C_{E,p,q}\|f\|_{L^p(\mathbb R^d)}
\]
holds for all test functions $f$, where $A_t$ averages over the sphere of radius $t$.
\end{originalproblem}

For $E\ne\varnothing$, let $N(E,\delta)$ be the least number of intervals
of length $\delta$ covering $E$. Define
\[
 L_\delta(E,\alpha)=\sup_{\delta\le |I|\le1}|I|^{-\alpha}N(E\cap I,\delta),
 \qquad
 \nu_E^\sharp(\alpha)=\limsup_{\delta\downarrow0}
 \frac{\log L_\delta(E,\alpha)}{\log(1/\delta)} .
\]
Put $\beta=\nu_E^\sharp(0)=\overline{\dim}_{\rm M}E$ and $m=(d-1)/2$.
The quadrilateral $\mathcal Q(\beta,\beta)$ in \cite[\hyperlink{cite.RSsurvey}{(5.1)}]{RSsurvey}
consists of the points $(u,v)\in[0,1]^2$ satisfying
\[
 v\le u\le dv,\qquad du-(1-\beta)v\le d-1,\qquad
 (m+1)(u-v)+\beta v\le m .
 \tag{Q}\label{eq:5.1:Q}
\]

\begin{theorem}
Let $d\ge2$ and let $\varnothing\ne E\subset[1,2]$. Then
$\overline{\mathcal T_E}\subseteq\mathcal Q(\beta,\beta)$.
For $(1/p,1/q)\in\mathcal Q(\beta,\beta)$ one has
$(1/p,1/q)\in\overline{\mathcal T_E}$ if and only if
\[
 \frac1q\nu_E^\sharp\!\left(\frac{q(d-1)}2
       \left(1-\frac1p-\frac1q\right)\right)
 \le\frac{d-1}{2}-\frac{d+1}{2}\left(\frac1p-\frac1q\right).
 \tag{LA}\label{eq:5.1:LA}
\]
At $(0,0)$ the left side is interpreted by continuity as $(d-1)/2$.
For $E=\varnothing$ the type set is the whole unit square.
\end{theorem}

\paragraph{Proof.} The empty set gives the zero operator, so assume
$E\ne\varnothing$. We prove the spherical case of
\href{https://hexagonmath.org/2612.04588v1}{\mbox{Hexagon 2612.04588v1}}
(solved by AI on 20 December 2026). In the plane we combine a local
$L^2$ estimate with an incidence bound. Three points on a circle suffice
to verify the geometric hypothesis. By working on unit squares we then
obtain strong bounds at nearby exponents.

\paragraph{The quadrilateral and the covering function.}
To check \eqnlink{5.1:Q}, write $u=kv$ with $1\le k\le d$ for $v>0$.
The two upper bounds on $v$ are
\[
 \frac{d-1}{dk-1+\beta}\quad\text{and}\quad
 \frac{m}{(m+1)(k-1)+\beta},
\]
with a zero denominator interpreted as $+\infty$. Cross multiplication
shows that the first is smaller exactly when $k<d-\beta$.
Evaluating the minimum at $k=1,d-\beta,d$ and adjoining the origin
gives the following vertices
\[
 (0,0),\qquad \frac{(d-1,d-1)}{d-1+\beta},\qquad
 \frac{(d-\beta,1)}{d-\beta+1},\qquad
 \frac{(d-1)(d,1)}{d^2+2\beta-1}.
\]

Ordinary and multiplicative lengths are comparable on $[1,2]$.
We may take $I\subset[1,2]$ in $L_\delta$ by translating any interval
that meets $[1,2]$ into it while retaining the intersection.
Taking $I=[1,2]$ gives $\nu_E^\sharp(\alpha)\ge\beta$, with equality
for $\alpha\le0$. An interval of length $\delta$ meeting $E$ gives
$\nu_E^\sharp(\alpha)\ge\alpha$, with equality for $\alpha\ge1$ by
$N(E\cap I,\delta)\le2|I|/\delta$. The normalized logarithm in the
definition of $\nu_E^\sharp$ is a supremum of affine functions with
slopes in $[0,1]$. Its limsup is therefore convex, nondecreasing and
$1$-Lipschitz. In particular $\nu_E^\sharp\le1$ on $[0,1]$.

For $v>0$ put $\alpha=m(1-u-v)/v$. The left side of \eqnlink{5.1:LA} is
$v\nu_E^\sharp(\alpha)$. Its lower bounds $\beta v$ and $m(1-u-v)$
show that \eqnlink{5.1:LA} implies both the last inequality in \eqnlink{5.1:Q} and $u\le dv$.
Thus the only other conditions to check are $v\le u$ and
$du-(1-\beta)v\le d-1$. At the origin the operator has $L^\infty$
norm one. As $(u,v)\to(0,0)$ with $v>0$ we have eventually $\alpha\ge1$,
so $v\nu_E^\sharp(\alpha)=m(1-u-v)\to m$.

\paragraph{The necessary tests.} Disjoint translates of a fixed compactly supported nonnegative bump with nonzero average require $n^v\lesssim n^u$ for every number $n$ of translates. For the input ball of radius $4\delta$, the average is $\gtrsim\delta^{d-1}$ on each annulus $\big||x|-t\big|\le\delta/4$ for $t\in E$, by integrating over an angular cap of radius $\delta$. A maximal $\delta$-separated subset has at least $N(E,\delta)/2$ points, by the covering with intervals of length $2\delta$. The annuli for these points are disjoint. Thus
\[
 \delta^{d-1+v}N(E,\delta)^v\lesssim\delta^{du},
\]
which gives $du-(1-\beta)v\le d-1$ on taking the upper logarithmic growth exponent. In these tests the indicators may be majorized by continuous functions on slightly enlarged sets of comparable volume.

The cap test of \cite[\S4]{AHRS21} detects concentration within an
interval. For $\delta\le |I|\le1$ let $a$ be the left endpoint of $I\subset[1,2]$ and $b=(\delta/|I|)^{1/2}$. Take as input the $C\delta$-neighborhood of the cap on $aS^{d-1}$ about $ae_d$ of angular radius $b/2$, of volume $\lesssim\delta b^{d-1}$. For $t\in E\cap I$ and
\[
 |x'|\le c\delta/b,\qquad |x_d+t-a|\le c\delta
\]
the average is $\gtrsim b^{d-1}$. Indeed parametrize the sphere of integration by the first $d-1$ components $z$ of its displacement, $|z|\le cb$. Its height is $x_d+\sqrt{t^2-|z|^2}$. The comparison height is $\sqrt{a^2-|x'+z|^2}$. Subtracting the constant terms $x_d+t$ and $a$, the difference is bounded by $C(|I|b^2+|x'|b+|x'|^2)$, by the mean value theorem in radius and in $z$. This is $O(\delta)$, and $c$ small puts the comparison point in the cap. A $\delta$-separated choice of $t$ gives disjoint boxes, whence
\[
 b^{d-1}\big[N(E\cap I,\delta)\,\delta^d b^{1-d}\big]^v
 \lesssim (\delta b^{d-1})^u.
\]
At $v=0$ take $b=1$ to get $u=0$. Otherwise, substituting $b^2=\delta/|I|$ and taking the supremum gives
\[
 L_\delta(E,\alpha)^v\lesssim\delta^{(m+1)(u-v)-m},
 \qquad \alpha=m(1-u-v)/v .
\]
Taking logarithms, dividing by $\log(1/\delta)$ and taking the limsup
gives \eqnlink{5.1:LA}. The inequalities persist on the closure by continuity and
$u\le dv$.

\subsection*{Frequency estimates for the converse}

Use a smooth radial partition of unity with a low frequency piece and annular multipliers $P_N=\phi(D/N)$, $N=2^j\ge2$. Here $D=-i\nabla$ and $\phi$ vanishes outside a fixed annulus. We give estimates uniform for cutoffs with bounded smooth seminorms on that annulus. Write $U_t=e^{it|D|}$. In the following argument $C_\varepsilon$ can depend on the exponents and $E$. Each occurrence of $N^\varepsilon$ allows every $\varepsilon>0$.

\paragraph{Kernel estimates.} For $r\gtrsim1$,
\[
 \widehat\sigma(re_1)=\sum_{\pm} e^{\pm ir}a_\pm(r),\qquad
 |a_\pm^{(k)}(r)|\le C_k r^{-m-k}.
\]
Indeed the projection of surface measure has density $c_d(1-s^2)^{m-1}$ on $(-1,1)$, by spherical coordinates. Split smoothly between the two endpoints. After removing the endpoint exponential and differentiating $k$ times, each integral has amplitude $w^{m-1+k}$ times a smooth factor supported away from the opposite endpoint, with $w$ the distance to the chosen endpoint. Integrating absolutely up to $1/r$ costs $O(r^{-m-k})$. On smooth dyadic pieces $w\asymp h\ge1/r$, integration by parts $L>m+k$ times costs $O(h^{m+k}(rh)^{-L})$. The sum gives the bound.

For an annular radial cutoff, the kernel of $U_\tau P_N$ satisfies
\[
 \|U_\tau P_N\|_{1\to\infty}\lesssim N^d(1+N|\tau|)^{-m}.
 \tag{K}\label{eq:5.1:K}
\]
For $|x|\ge|\tau|/2$ use polar coordinates and the preceding Fourier decay. For $|x|<|\tau|/2$ integrate first in the radial frequency, where $|\tau+x\cdot\omega|\ge|\tau|/2$, gaining any power of $(1+N|\tau|)^{-1}$.

\paragraph{A discrete estimate.}
We prove a version of the fractal Strichartz estimate
\cite[Theorem~1.5]{BRRS25} that retains the covering number at scale
$1/N$. For any $1/N$-separated $T\subset E$, $2\le q<\infty$, put $\alpha=m(q/2-1)$. Then
\[
 \left(\sum_{t\in T}\|U_t P_N f\|_q^q\right)^{1/q}
 \lesssim (1+\log N)^{1/2} N^{(m+1)(1/2-1/q)}
 L_{1/N}(E,\alpha)^{1/q}\|f\|_2 . \tag{D}\label{eq:5.1:D}
\]
Indeed compose the operator with its adjoint. The entry $(t,s)$ has multiplier $e^{i(t-s)|\xi|}|\phi(\xi/N)|^2$. By \eqnlink{5.1:K}, Plancherel and interpolation its $L^{q'}\to L^q$ norm is at most
\[
 C N^{d(1-2/q)}(1+N|t-s|)^{-m(1-2/q)} .
\]
For $|t-s|\lesssim h$ at a dyadic scale $1/N\le h\le1$, each row and column has at most $C h^\alpha L_{1/N}(E,\alpha)$ indices, by separation and a cover of the window by a bounded number of intervals of length $h$. The corresponding $0,1$ matrix has this bound on $\ell^2\to\ell^2$ by Cauchy--Schwarz and bound $1$ on $\ell^1\to\ell^\infty$. Interpolate, using exponent $2/q$ on the counting bound. For $|t-s|\asymp h$ (including $|t-s|\le1/N$ in the first piece), $2\alpha/q=m(1-2/q)$ cancels the scale. Sum over the scales and take a square root by Hilbert space duality. This proves \eqnlink{5.1:D}.

For $1\le p\le2$, $q\ge p'$ finite, interpolation with the $L^1\to L^\infty_{x,t}$ estimate $CN^{m+1}$ from \eqnlink{5.1:K} gives
\[
 \left(\sum_{t\in T}\|U_tP_N f\|_q^q\right)^{1/q}
 \lesssim (1+\log N)^{1/2} N^{(m+1)(u-v)}
 L_{1/N}(E,\alpha)^v\|f\|_p,\qquad
 \alpha=m(1-u-v)/v . \tag{W}\label{eq:5.1:W}
\]
In fact the weight of \eqnlink{5.1:D} is $2(1-u)$ and its output exponent is $2(1-u)/v$, so its covering parameter is precisely $\alpha$.

\paragraph{Taking a supremum.} Denote $\sup_{t\in E}|A_tP_N f|$ by $M_{E,N}f$. The bound \eqnlink{5.1:W} applies to $M_{E,N}$ with an additional factor $N^{-m}$. To see this, at $1/2\le t\le 5/2$ both $A_tP_N$ and $N^{-1}\partial_t A_tP_N$ have symbols
\[
 N^{-m}\sum_{\pm}e^{\pm it|\xi|}b_{\pm,N}(t,\xi/N)
\]
where the $b_{\pm,N}$ are radial in their second variable and have uniformly bounded derivatives of every order, by the bounds on $a_\pm$. With a smooth time cutoff equal to one on this interval, expand the amplitudes in a Fourier series in $t$ on a larger interval. Integration by parts twice in $t$ gives summable bounds for each needed spatial seminorm. Thus \eqnlink{5.1:W} applies to both families on $T$, and on $T+h$ for $|h|\le1/N$ since translation leaves the counting bounds unchanged. Negative phases give the same estimates. Choose a maximal separated $T$. For $F(t)=A_tP_N f(x)$ use
\[
 \sup_{t\in E}|F(t)|\le
 \left(\sum_{s\in T}|F(s)|^q\right)^{1/q}
 +\int_{-1/N}^{1/N}\left(\sum_{s\in T}|F'(s+h)|^q\right)^{1/q}\,dh .
\]
Minkowski's inequality proves the assertion. Consequently for $u\ge1/2$, $u+v\le1$, \eqnlink{5.1:LA} implies $\|M_{E,N}\|_{p\to q}\lesssim_\varepsilon N^\varepsilon$.

For $u\ge1/2$ and $u+v\ge1$ interpolate the bounds at $(1,1),(1,0),(1/2,1/2)$ with weights $u+v-1,u-v,2(1-u)$. The norms are respectively $\lesssim_\varepsilon N^{\beta+\varepsilon}$, $\lesssim N$ and $\lesssim_\varepsilon N^{-m+\beta/2+\varepsilon}$. The second follows from the kernel bound just proved, the third from \eqnlink{5.1:D}. For the first use the same separated net and fundamental theorem of calculus with $q=1$. The convolution kernels of $A_tP_N$ and $N^{-1}\partial_t A_tP_N$ have bounded $L^1$ norm by translation of the dilated Schwartz kernel and its normalized first derivatives. This gives the exponent $du-(1-\beta)v-(d-1)+\varepsilon$. Interpolations of maximal estimates here can be made on any finite subset by choosing a maximizing radius measurably for each $x$ and applying Riesz--Thorin to the resulting linear operator. Pass to the supremum on a countable dense subset by monotone convergence and continuity.

\paragraph{Why an arbitrarily small loss suffices.} At one exponent pair the annular norm decays by a fixed power. For $d\ge3$ use \eqnlink{5.1:D} at $q=2$ since $-m+\beta/2<0$. For $d=2$ we follow the local smoothing approach to Bourgain's circular
maximal theorem~\cite{Bourgain86} developed by Mockenhaupt, Seeger and
Sogge~\cite{MSS92}. We use the following case of the theorem of Guth,
Wang and Zhang~\cite[Theorem~1.2]{GWZ}. A planar wave solution with data $g,h$ at time zero obeys
\[
 \|w\|_{L^4(\mathbb R^2\times[1,2])}
 \lesssim_\varepsilon\|g\|_{L^4_\varepsilon}+\|h\|_{L^4_{\varepsilon-1}},
 \qquad\varepsilon>0 ,
\]
where $L^p_s$ uses $(1-\Delta)^{s/2}$. Apply it to the two signs with $h=\pm i|D|g$ and annular $g$. Scaled smooth compact multipliers have uniformly integrable kernels by integration by parts, so the bound is $O_\varepsilon(N^\varepsilon)\|f\|_4$ for $g=P_N f$. Apply the preceding amplitude expansion to get $O_\varepsilon(N^{-1/2+\varepsilon})$ for both spherical families in spacetime. The fundamental theorem applied to $|F|^4$, averaging the starting point over $[1,2]$, yields
\[
 \|\sup_{[1,2]}|F|\|_4^4\le \|F\|_{L^4_{x,t}}^4+
 4\|F\|_{L^4_{x,t}}^3\|\partial_t F\|_{L^4_{x,t}} .
\]
Hence the maximal norm is $O_\varepsilon(N^{-1/4+\varepsilon})$ at $p=q=4$.

Interpolate any $O_\varepsilon(N^\varepsilon)$ estimate with an arbitrarily small positive weight on a decaying bound. Choosing $\varepsilon$ sufficiently small makes the resulting power negative. The dyadic series now converges in operator norm by the triangle inequality. The low frequency maximal kernel is bounded by a fixed rapidly decreasing function since all radii are bounded, so Young's inequality applies. On Schwartz functions the partition recovers the averages by absolute Fourier inversion. Letting the interpolation weight decrease to zero proves membership in $\overline{\mathcal T_E}$.

\subsection*{Reduction to the planar boundary}

Suppose $(u,v)$ satisfies \eqnlink{5.1:Q} and \eqnlink{5.1:LA} and $0<u<1/2$. Follow the ray
from the origin through $(u,v)$ to $(1/2,w)$, where $w=v/(2u)$.
For $d\ge3$ we have $1/(2d)\le w\le1/2$ and $d/2\le d-1$.
At this point, if $\alpha\le1$, then
\[
 (m+1)(1/2-w)+w\nu_E^\sharp(\alpha)\le (m+1)/2-mw\le m.
\]
If $\alpha\ge1$, the left side equals $m+1/2-dw\le m$.
Thus \eqnlink{5.1:LA} holds at $(1/2,w)$, and interpolation with the origin
finishes this case.

For $d=2$ the same argument applies when $(1/2,w)$ satisfies \eqnlink{5.1:LA}.
Otherwise take the point of largest first coordinate satisfying \eqnlink{5.1:LA}
on the segment from $(u,v)$ to $(1/2,w)$. It exists by continuity.
Denote its coordinates again by $(u,v)$. Since $2u-(1-\beta)v<1$
and $v\le u$ along this part of the ray, \eqnlink{5.1:LA} must hold with equality.
Here $\alpha>0$ since $u+v<1$, and $\alpha\le1$ since for $\alpha>1$
the criterion reduces to $u\le 2v$ and would persist a little farther
along the ray. Write $\nu=\nu_E^\sharp(\alpha)$. Solving the two linear equations gives
\[
 v=\frac1{3+3\alpha-\nu},\qquad u=(2+\alpha-\nu)v,\qquad
 \alpha\le\nu\le1,\qquad \alpha+\nu>1 .
 \tag{P}\label{eq:5.1:P}
\]
It suffices to prove membership in the closure at \eqnlink{5.1:P} and interpolate towards the origin. Convexity of the closure follows by linearization and interpolation as above.

\paragraph{A local estimate for thick circles.} Define
\[
 B_E^\delta f(x)=\sup_{t\in E}\delta^{-1}
 \int_{\left||y-x|-t\right|<\delta}|f(y)|\,dy,\qquad
 q_1=2(3-2\nu),\qquad b=\alpha+\nu-1>0 .
\]
For every ball $D_r$ of radius $r$, every interval $I_r$ of length $r$, and $0<\delta\le\min(r,1/2)$, $r\le C$ for any fixed $C$, we have
\[
 \|B_{E\cap I_r}^\delta f\|_{L^{q_1}(D_r)}
 \lesssim_\varepsilon \delta^{-\varepsilon} r^{b/q_1}\|f\|_2 .
 \tag{L}\label{eq:5.1:L}
\]
Choose a nonnegative Schwartz kernel $K$ with compact Fourier support and $K\ge1$ on the ball of radius two, for example the squared modulus of a suitably dilated inverse transform of a smooth bump of positive integral, times a constant. For $K_\delta=\delta^{-2}K(\cdot/\delta)$ and $g=|f|*K_\delta$, the thick average is bounded by $CM_{E\cap I_r}g$ because an arc of normalized length $\gtrsim\delta$ lies within $2\delta$ of any point of the annulus. Also $\|g\|_2\lesssim\|f\|_2$ and only frequencies $N\lesssim\delta^{-1}$ occur.

For $N\ge1/r$ and $r\le1$, the covering exponent of \eqnlink{5.1:D} at $q_1$ is $1-\nu$. If $|J|\le r$ use the covering bound at $\alpha$ on $J$, and if $|J|>r$ use it on $I_r$. This gives
\[
 L_{1/N}(E\cap I_r,1-\nu)\le r^b L_{1/N}(E,\alpha)
 \lesssim_\varepsilon r^b N^{\nu+\varepsilon}.
\]
For $r>1$ the last bound holds directly. By the supremum version of \eqnlink{5.1:D} the power of $N$ before the arbitrarily small losses equals $\tfrac32(\tfrac12-1/q_1)-\tfrac12+\nu/q_1=0$. For $N<1/r$, the fixed time $L^2\to L^4$ norm of $A_tP_N$ and its normalized derivative is bounded by Plancherel and the annular $L^2\to L^4$ Bernstein factor $N^{1/2}$, obtained by Young's inequality with an enlarged cutoff. Integration of the derivative over $I_r\cap[1,2]$ costs $O(Nr)$. Restriction to $D_r$ now gains $r^{2/q_1-1/2}$ by H\"older, and $2-q_1/2=2\nu-1\ge b$. The low frequency term gains $r^{2/q_1}$ by its pointwise bound. Summing $O(\log(2/\delta))$ terms, starting with a smaller loss, proves \eqnlink{5.1:L}.

\par\Needspace{93pt}\pdfbookmark[2]{The planar incidence argument}{sub8}
\subsection*{The planar incidence argument}

We will show, at \eqnlink{5.1:P}, for every finite-measure set $F$,
\[
 \lambda\,|\{B_E^\delta {\bf1}_F>\lambda\}|^v
 \lesssim_\varepsilon \delta^{-\varepsilon}|F|^u .
 \tag{T}\label{eq:5.1:T}
\]
We use the following specialization of Zahl's incidence estimate
\cite[Proposition~4.4 and Definitions~2.1--2.2, 4.2--4.3]{Zahl26},
taking $k=2$, $N=4$, $\alpha=1$ and $\tau=\Delta$ in that paper.

\paragraph{Zahl's estimate.} For $e>0$ there is $\eta>0$ such that the following holds for sufficiently small $\Delta>0$. Let $\mathcal P$ consist of at most $\Delta^{-4}$ distinct real polynomials of degree $\le\Delta^{-\eta}$, of $C^2([0,1])$ norm at most one. For each polynomial take a measurable subset $Y_P$ of its vertical $\Delta$-neighborhood in $[0,1]^2$. Suppose for each point $z$, $\Delta\le\rho\le1$, $1\le T\le1/\rho$, and each strip containing $z$ of the form
\[
 \{(s,y):s\in J,\ |y-h(s)|\le\rho\},
 \qquad |J|=(T\rho)^{1/2},\qquad \|h\|_{C^2([0,1])}\le1 ,
\]
the number of $P$ with $z\in Y_P$ whose graph over $J$ lies in the strip is at most $\Delta^{-\eta}T^{-e}\#\{P:z\in Y_P\}$. Then
\[
 \left\|\sum_{P\in\mathcal P}{\bf1}_{Y_P}\right\|_{3/2}
 \lesssim_e \Delta^{1-e}\#\mathcal P .
 \tag{Z}\label{eq:5.1:Z}
\]
Zahl's additional horizontal covering condition holds here by using the entire interval $[0,1]$ as the set of horizontal coordinates. It takes at most $C r/\Delta$ intervals of length $\Delta$ to cover its part in any radius-$r$ ball with $r\ge\Delta$, and $C\le\Delta^{-\eta}$ for small $\Delta$.

\paragraph{Localizing the circles.} Cover the circle by a fixed finite collection of rotated top arcs with horizontal displacement less than $1/8$ in absolute value on the unit circle. It suffices to estimate each corresponding part of the integral since a sum exceeding $\lambda$ has a term exceeding a fixed multiple of $\lambda$. Work in one rotated coordinate system and partition centers into squares of side $1/16$. Translate each square to be centered at zero. For small $\delta$ the annular part of interest lies in the vertical $C\delta$-neighborhood of
\[
 g_{x,t}(s)=x_2+\sqrt{t^2-(s-x_1)^2},\qquad -1/2\le s\le1/2 .
\]
Indeed the projection of the arc is contained in $[-1/3,1/3]$, and the derivative on the larger interval is uniformly bounded. Shift the horizontal interval to $[0,1]$. The parameters $a=(x_1,x_2,t)$ range over a fixed bounded box. The derivative bounds for the square root on this compact range give
$\|g_a-g_{a'}\|_{C^2}\lesssim |a-a'|$ by the mean value theorem.
Here is the reverse estimate on any interval $J$ of length $h>0$
in the horizontal domain, in the original coordinates.
\[
 |a-a'|\lesssim h^{-2}\sup_{s\in J}|g_a(s)-g_{a'}(s)|. \tag{J}\label{eq:5.1:J}
\]
Indeed write $\epsilon$ for the supremum. At the two endpoints
and midpoint take the three points $z=(s,g_a(s))$. They lie on the
first circle and within $\epsilon$ vertically of the second, so
\[
 \big|2(x'-x)\cdot z+|x|^2-|x'|^2-t^2+(t')^2\big|\le C\epsilon
\]
by subtracting the squared circle equations. Subtract the midpoint
relation from the other two. The rows of the resulting system for
$x'-x$ have size $O(h)$ and determinant of magnitude at least $ch^3$.
In fact the two horizontal increments are $\pm h/2$ and the vertical
second difference has magnitude at least $h^2/8$, by
$g_a''(s)=-t^2(t^2-(s-x_1)^2)^{-3/2}\le-1/2$.
Thus $|x'-x|\lesssim\epsilon/h^2$. Substitute back and use
$t+t'\ge2$ to obtain \eqnlink{5.1:J}.

There are polynomials $P_a$ of degree $O(\log(2/\delta))$ with $\|g_a-P_a\|_{C^3}\le\delta^2$. In fact put $w=(s-x_1)/t$ before the horizontal translation and expand $(1-w^2)^{1/2}$ at zero. The binomial coefficients have bounded absolute value and the differentiated tails decrease geometrically since $|w|\le 3/5$.

Write $\Omega$ for the part of the level set in the square for this arc, absorbing its fixed threshold factor into $\lambda$. Choose a maximal $\delta$-separated family $x_i\in\Omega$ with witnessing radii $t_i$. The number $M$ satisfies $M\delta^2\gtrsim|\Omega|$. With $a_i=(x_i,t_i)$ and $S_i$ the full vertical $C\delta$-strip about $g_{a_i}$, we have
\[
 \int_F H\ge M\lambda\delta,\qquad H=\sum_{i=1}^M{\bf1}_{S_i}.
\]
In this formula the horizontal translation is also made on $F$. For the estimate in this square one can restrict $F$ to a fixed radius-four neighborhood of the square in the original plane.

\paragraph{Selecting a parameter scale.} Fix $0<e<1/20$ and $\mu\ge1$. At each $y\in\{\mu\le H<2\mu\}$ let $C(y)=\{a_i:y\in S_i\}$. Among dyadic radii $r$ from $\delta$ to a fixed constant exceeding the diameter (round the end scales outwards), and centers $a\in C(y)$, maximize
\[
 r^{-e}\#(C(y)\cap B(a,r)).
\]
Choose a maximizing pair with a fixed rule for ties. For each $r$ partition parameter space into cubes of side $r$ and enlarge each occupied cube about its center by a factor $5$. For an enlarged cube $B$ let $E_B$ be the points $y$ choosing this scale and a center in the original cube, and let $M_B$ count all $a_i$ in $B$. Everything is measurable since the choices are finite. The sets $E_B$ partition the multiplicity level, and at each scale $\sum_B M_B\lesssim M$. On $E_B$,
\[
 \#(C(y)\cap B)\gtrsim\delta^e\mu,\qquad
 \#(C(y)\cap B\cap B(a',\ell))\lesssim
 (\ell/r)^e\#(C(y)\cap B)\quad(\delta\le\ell\le r).
 \tag{C}\label{eq:5.1:C}
\]
The first bound compares with the largest scale. For the second, recenter the smaller ball at one of its members, enlarge the radius to a dyadic number between $2\ell$ and $4\ell$, and use maximality. For $\ell\gtrsim r$ the estimate is immediate.

\paragraph{First bound on each piece.} We claim
\[
 |E_B|\lesssim_e \delta^{-5e}\delta^{3/2}r^{-1/2}
 M_B^{3/2}\mu^{-3/2} . \tag{I}\label{eq:5.1:I}
\]
For $r\le\delta^{1-4e}$ use $|E_B|\lesssim\delta^{1-e}M_B/\mu$, by integrating the first bound of \eqnlink{5.1:C}. This implies \eqnlink{5.1:I} since $M_B\gtrsim\delta^e\mu$ for a nonempty piece. Otherwise fix any index $i_0$ in $B$ and transform vertical coordinates by
\[
 (s,y_2)\longmapsto
 (s,\,1/2+(y_2-P_{a_{i_0}}(s))/(Ar)).
\]
Here $A$ is a sufficiently large fixed constant. Transform all $P_{a_i}$ in $B$ by this same map and take the images of $E_B\cap S_i$ as $Y_i$. The $C^2$ bound preceding \eqnlink{5.1:J} and the errors $O(\delta^2)$ put the transformed graphs within $O(1/A)$ of the constant $1/2$ in $C^2$. If two approximants were identical, \eqnlink{5.1:J} on the full interval would give $|a_i-a_j|\lesssim\delta^2$, contradicting separation. Thus the transformed polynomials have $C^2$ norm at most one, are distinct and take values in $[1/4,3/4]$. The images lie in their vertical $\Delta$-neighborhoods for $\Delta=(C+1)\delta/(Ar)$. Since $\Delta\lesssim\delta^{4e}$, the degree is $\le\Delta^{-\eta}$ for small enough $\delta$. Parameter separation gives $M_B\lesssim(r/\delta)^3\le\Delta^{-4}$.

To check the strip hypothesis of \eqnlink{5.1:Z}, two transformed polynomials lying in the strip differ by at most $2\rho$ on $J$. Undo the common transformation. The two circular graphs differ by at most
$2Ar\rho+2\delta^2\lesssim r\rho$ there, since $\rho\ge\Delta$.
By \eqnlink{5.1:J} their parameters differ by at most $Cr\rho/|J|^2=Cr/T$.
At a point in the transformed $E_B$, membership in $Y_i$ means exactly $a_i\in B\cap C(y)$. By \eqnlink{5.1:C} at radius $\max(\delta,Cr/T)$, the required proportion is $\lesssim T^{-e}$ since $1/T\ge\Delta\asymp\delta/r$. Its constant is absorbed by $\Delta^{-\eta}$. Now \eqnlink{5.1:Z} and \eqnlink{5.1:C} imply
\[
 \delta^e\mu\,(|E_B|/(Ar))^{2/3}\lesssim_e \Delta^{1-e} M_B .
\]
This gives \eqnlink{5.1:I}, with room in the loss.

\paragraph{Second bound on the same piece.} For $a_i\in B$ take the disjoint disks $D_i=B(x_i,\delta/4)$ in the center plane. For each $x\in D_i$, $S_i$ lies in the $C'\delta$-annulus of center $x$ and radius $t_i$ after undoing the horizontal coordinate change. All those disks lie in a disk of radius $O(r)$ and the radii in an interval of length $O(r)$. Increase the fixed constants to allow $C'\delta$ in \eqnlink{5.1:L}. Integrate \eqnlink{5.1:C} on $E_B$, average in each $D_i$ and apply H\"older and \eqnlink{5.1:L} with loss $e$. This gives
\[
 \delta^e\mu |E_B|
 \lesssim \sum_{a_i\in B}|E_B\cap S_i|
 \lesssim_e \delta^{-1}(M_B\delta^2)^{1-1/q_1}
 \delta^{-e}r^{b/q_1}|E_B|^{1/2}.
\]
Squaring after division yields
\[
 |E_B|\lesssim_e \delta^{-4e}\delta^{2-4/q_1}M_B^{2-2/q_1}
 r^{2b/q_1}\mu^{-2}. \tag{II}\label{eq:5.1:II}
\]
Take \eqnlink{5.1:I} to the power $\theta=4b/(q_1+4b)=2b/(2\alpha+1)$ and \eqnlink{5.1:II} to the power $1-\theta$, and multiply. The $r$ exponent vanishes. Put $p'=1/(1-u)=(3+3\alpha-\nu)/(2\alpha+1)$. The exponent of $\mu$ is $-2+\theta/2=-p'$, that of $\delta$ before losses is $2-\theta/2-4(1-\theta)/q_1=p'(1-2v)$, and that of $M_B$ is $2-\theta/2-2(1-\theta)/q_1=p'(1-v)\ge1$. Thus one can sum over cubes at each scale using $\sum M_B\lesssim M$, then over $O(\log(2/\delta))$ scales. Summing the resulting bounds for multiplicity levels $2^k\mu$ yields
\[
 |\{H\ge\mu\}|\lesssim_e
 \delta^{-6e}\left(\delta^{1-2v} M^{1-v}/\mu\right)^{p'} .
\]
For $0<\mu<1$ this follows from the case $\mu=1$. Integrate the minimum of this bound and $|F|$ over $0<\mu<\infty$, splitting at their point of equality. Since $p'>1$, we obtain
\[
 M\lambda\delta\lesssim_e \delta^{-6e}\delta^{1-2v}M^{1-v}|F|^u .
\]
Divide through and use $M\delta^2\gtrsim|\Omega|$. The fixed radius-four enlargements of the center squares have bounded overlap and $u/v\ge1$, so summing the estimates for $|\Omega|$ gives \eqnlink{5.1:T} upon choosing $6e<\varepsilon$. For $\delta$ bounded below, the thick kernels are bounded by a fixed multiple of the indicator of a fixed ball, and Young's inequality suffices.

\paragraph{Strong estimates on bounded squares.}
At \eqnlink{5.1:P} we have $p<q$ since $u/v=2+\alpha-\nu>1$. Choose
$p<p_0\le q_0<q$. For any unit square $Q$, writing $Q^*$ for its
radius-three enlargement, \eqnlink{5.1:T} implies
\[
 \|B_E^\delta\mathbf1_F\|_{L^{q_0}\eqnlink{5.1:Q}}
 \lesssim_{\varepsilon,q_0}\delta^{-\varepsilon}|F|^{1/p}.
\]
Indeed if $A=C_\varepsilon\delta^{-\varepsilon}|F|^{1/p}$, the distribution
function on $Q$ is at most $\min(1,(A/\lambda)^q)$. Integrate against
$q_0\lambda^{q_0-1}\,d\lambda$ on either side of $A$.
Only the restriction of $f$ to $Q^*$ contributes. Write its absolute
value as the integral of its superlevel indicators and apply Minkowski.
With $U=\|f\|_{L^{p_0}(Q^*)}$ the remaining factor is at most
\[
 \int_0^\infty\min(|Q^*|,U^{p_0}\lambda^{-p_0})^{1/p}\,d\lambda
 \lesssim_{p_0} U ,
\]
by splitting at $U$ since $p_0>p$. Sum over the unit grid using
$\ell^{p_0}\subset\ell^{q_0}$ and bounded overlap of the $Q^*$.
This proves the global $L^{p_0}\to L^{q_0}$ bound with loss
$\delta^{-\varepsilon}$.

\paragraph{Annular operators.} The kernel of $A_tP_N$ is bounded by
\[
 C_L N(1+N\left||x|-t\right|)^{-L}
\]
for each $L$. Indeed bound the Schwartz kernel by
$C_LN^2(1+N|x|)^{-L-3}$, extract the radial-distance factor, and
use that a disk of radius $h$ meets any such circle in an arc of
length $O(h)$. Summing dyadic disks gives the remaining factor
$O(N^{-1})$. Thus
\[
 M_{E,N} f\lesssim_L
 \sum_{0\le k,\ 2^k\le N/2}2^{-k(L-1)}B_E^{2^k/N} f+
 (1+|\cdot|)^{-4}*|f|
\]
for $L\ge5$, by splitting at distances $2^k/N$ and bounding the
tail at distance at least $1/2$. The preceding strong estimate
and Young's inequality yield the loss $N^\varepsilon$ at
$(1/p_0,1/q_0)$. Interpolate with the decaying bound as above,
sum, and take $(p_0,q_0)\to(p,q)$. This proves \eqnlink{5.1:P} and completes the proof of Theorem~5.1.
\hfill$\square$

\problem{5.10}{The global fractional operator}

\paragraph{Background.}
Oberlin studied the factor $t^{d/p-d/q}$ that scaling requires for a
global improving estimate~\cite[\S3]{Oberlin89}. The local estimates
in~\cite{Schlag97,SchlagSogge97} give the
interior range for the global operator, as explained
in~\cite[pp.~2--3]{BCS26}. Basak, Choudhary and Spector obtained
restricted weak type on the open edges with $p<q$.
We sum Lee's frequency estimates over radii by keeping the absolute
frequency fixed in the final summation.

For $d\ge2$ use the coordinates $u=1/p$, $v=1/q$, put $\alpha=d(u-v)$, and write
\[
 M_\alpha f(x)=\sup_{t>0}t^\alpha |A_tf(x)|,\qquad
 O=(0,0),\quad P=((d-1)/d,(d-1)/d),
\]
\[
 Q=((d-1)/d,1/d),\qquad R=(d(d-1)/(d^2+1),(d-1)/(d^2+1)).
\]
\begin{originalproblem}
For which points of the open segments $OR$, $RQ$ and $QP$ can the restricted weak bounds for $M_\alpha$ in \cite[Theorems~1.1 and~1.2]{BCS26} be upgraded to $L^p(\mathbb R^d)\to L^q(\mathbb R^d)$ bounds? In the plane $Q=P$, so $QP$ is empty.
\end{originalproblem}

\begin{theorem}
For the full set of radii one has
\[
 \|M_\alpha f\|_q\lesssim_{d,p,q}\|f\|_p
 \quad\text{on the open segments }OR\text{ and }RQ.
 \tag{3}\label{eq:5.10:3}
\]
On the open segment $QP$ with $d\ge3$ even the bound $L^p\to L^{q,\infty}$ fails.
\end{theorem}

\paragraph{Failure on the vertical edge.}
Use Stein's example~\cite[\hyperlink{cite.RSsurvey}{(3.5)}]{RSsurvey}. Take
$f(y)=|y|^{1-d}/\log(1/|y|)$ for $0<|y|<1/4$ and zero
otherwise. At $p=d/(d-1)$ polar integration reduces the $p$th power
of the norm to a constant times $\int_0^{1/4}dr/(r\log^p(1/r))<\infty$.
For $1<|x|<2$ the choice $t=|x|$ gives a divergent integral near the
direction $x/|x|$, bounded below by a positive multiple of
$\int_0^{1/16}dr/(r\log(1/r))$. Here $r$ is angular distance and
the measure element is comparable to $r^{d-2}dr$ after the other angles
are integrated. The factor $t^\alpha$ is harmless. Truncation away from
zero gives the same obstruction with bounded inputs.

\paragraph{Single-scale estimates.}
Write $S f=\sup_{1\le t\le2}|A_tf|$. Use the smooth radial dyadic
partition in Lee~\cite[pp.~1434--1436]{Lee03},
with low piece $P_0$ and annular pieces $P_m$ of scale $2^m$, $m\ge1$.
We need the following forms of Lee's estimates, stated here with one
letter for each exponent,
\[
 \|SP_m h\|_b\lesssim 2^{-\gamma m}\|h\|_a \quad(m\ge1).
 \tag{4}\label{eq:5.10:4}
\]
For $d\ge3$, the estimates in \cite[\hyperlink{cite.Lee03}{(1.9)}--\hyperlink{cite.Lee03}{(1.10)}]{Lee03} bound the $L^b$ norm of
$\sup_{1\le t\le2}|e^{it|D|}(1+|D|)^{-(d-1)/2}P_m h|$ by
$C2^{-\gamma m}\|h\|_a$ with the respective triples
\[
 (2,2,(d-2)/2),\qquad
 \left(2,\frac{2(d+1)}{d-1},\frac{d^2-2d-1}{2(d+1)}\right).
\]
For the spherical averages divide each amplitude $a_\pm(t|\xi|)$
from Problem 5.1 by $(1+|\xi|)^{-(d-1)/2}$ on the annulus. With a fixed
smooth time cutoff supported in $(1/2,3)$ and equal to one on $[1,2]$,
expand the quotient in a Fourier series of period four in $t$. The
coefficients are bounded by $C(1+|l|)^{-2}$ uniformly in frequency by
two integrations by parts and the derivative estimates there. Apply the
model bounds to the corresponding spatial multipliers of $h$, whose
$L^2$ norms obey this same decay by Plancherel, and sum over $l$.
Conjugation handles the other sign.

In $d=2$, Lee uses a single sign of the spherical expansion.
The other sign satisfies the same estimate by conjugation and symmetry.
Equation~\hyperlink{cite.Lee03}{(1.4)} gives $(2,2,0)$ and the estimate immediately following
the application of Proposition~1.2 in \cite[p.~1435]{Lee03} gives
$\gamma=5/b-1$ for $1/a+3/b=1$, $b>14/3$. Use $b=24/5$, hence
$a=8/3$, $\gamma=1/24$. Interpolating with $(2,2,0)$ gives, for
$0<\theta\le1$,
\[
 1/a=(4-\theta)/8,\qquad 1/b=(12-7\theta)/24,\qquad \gamma=\theta/24 .
\]
Indeed one can select a maximizing radius for each point from a finite
list, apply Riesz--Thorin to the resulting linear map, and then increase
the lists to a dense set. The annular outputs are continuous in radius.

All triples used below have $2\le a\le b<\infty$ and $\gamma>0$.
For each, associate the point
\[
 (w,z)=\left(\frac{\gamma+1/a}{1+\gamma},
                  \frac{1/b}{1+\gamma}\right).
\]
In $d\ge3$ the two points are $Q,R$, respectively, by substitution.
In the plane they are $((12-2\theta)/(24+\theta),(12-7\theta)/(24+\theta))$.
They obey $z=3w-1$, equal $R$ at $\theta=1$, and tend to $Q$ as
$\theta\downarrow0$. Thus for any requested point we have points on its
line strictly on either side in the first coordinate, allowing $O$ as
the left point on $OR$. For $O$ we will simply use $S\mathbf1_F\le1$.

\paragraph{Recording the absolute frequency.}
Let $S_k$ use $2^k\le t\le2^{k+1}$. On scaling \eqnlink{5.10:4}, the frequency
piece is $P_{k,m}$ with symbol $\phi(2^{k-m}\xi)$, $m\ge1$.
Let $\widetilde P_l$ have smooth annular symbol equal to one on the support
of $\phi(2^{-l}\cdot)$, obtained by scaling a single cutoff. Then
\[
 \|S_k P_{k,m}h\|_b
 \lesssim 2^{-kd(1/a-1/b)}2^{-\gamma m}\|\widetilde P_{m-k}h\|_a .
 \tag{5}\label{eq:5.10:5}
\]
For $m=0$ the same bound holds with $\|h\|_a$ instead, by Young's
inequality, since the low frequency kernel averaged over radii in
$[1,2]$ has a common rapidly decreasing majorant. For every $m\ge0$,
\[
 \|S_kP_{k,m}h\|_\infty\lesssim 2^{m-kd}\|h\|_1 .
 \tag{6}\label{eq:5.10:6}
\]
Indeed the unit-scale kernel before averaging is bounded by
$C_N2^{md}(1+2^m|x|)^{-N}$. A ball of radius $r$ intersects a sphere
of radius in $[1,2]$ in normalized measure at most $C_dr^{d-1}$, by
smooth graph charts. Summing this bound on dyadic shells about the
kernel centre gives \eqnlink{5.10:6} after rescaling. Finally
\[
 \sum_{l\in\mathbb Z}\|\widetilde P_l h\|_a^a\lesssim_a\|h\|_a^a .
 \tag{7}\label{eq:5.10:7}
\]
For $a=2$ this follows from Plancherel and bounded overlap, and the map
$h\mapsto(\widetilde P_l h)_l$ is bounded from $L^\infty$ to the product
$L^\infty$ by uniform kernel integrability. Interpolate on finite lists
and pass to the limit. In particular \eqnlink{5.10:7} needs no dyadic theorem at
the target exponent $p$, which can be below two.

\subsection*{Summing the global estimate}
Restrict to a finite set of radii, take nonnegative bounded compactly
supported $f,g$ with $\|f\|_p=\|g\|_{q'}=1$, and select one maximizing
radius pointwise for $M_\alpha f$. Denote by $G_{jk}$ the part of
$\{2^j\le g<2^{j+1}\}$ on which the selected radius is in $[2^k,2^{k+1})$.
Put $F_i=\{2^i\le f<2^{i+1}\}$ and $s=q'$. All three indices are integers.
Write
\[
 X_i=2^{pi}|F_i|,\quad Y_{jk}=2^{sj}|G_{jk}|,\qquad
 X_{il}=2^{pi}\|\widetilde P_l\mathbf1_{F_i}\|_a^a .
\]
Thus $\sum_i X_i\le1$, $\sum_{j,k}Y_{jk}\le1$ and
$\sum_{i,l}X_{il}\lesssim1$ by \eqnlink{5.10:7}. The last array is formed separately
for each triple. By positivity and the choice of sets the pairing is
bounded by a constant times the sum over $i,j,k$ of
\[
 D_{ijk}=2^{i+j+k\alpha}\int_{G_{jk}}S_k\mathbf1_{F_i}.
\]
Here and below the supremum for a selected scale may be restricted to the
finite list. This permits frequency decomposition for indicators, since
partial sums converge in $L^2$ by Plancherel, hence also for the finite
maximum in $L^2$, and the integration set has finite measure.

Set $A=pi+dk$, $B=sj+dk$. Then
$i+j+k\alpha+dk=uA+(1-v)B=:C$.
The lines of $OR$ and $RQ$ have respective slopes
$\lambda=1/d$ and $\lambda=(d+1)/(d-1)$. Write $H=A-\lambda B$.
When $H\ge0$ choose the available point with $w>u$, and when $H<0$
choose one with $w<u$. Since $z-v=\lambda(w-u)$,
\[
 C-wA-(1-z)B=-(w-u)H\le-c|H|
 \tag{8}\label{eq:5.10:8}
\]
for a constant $c>0$ depending on the two chosen points. For $O$,
$D_{ijk}\le 2^{C-B}Y_{jk}$, already of the required form.

For any other chosen point put
\[
 m_*=\frac{(1-1/a)A+B/b}{1+\gamma}=(1-w)A+zB .
\]
For $0\le m\le m_*$ the contribution of the $m$th piece to $D_{ijk}$
is, by \eqnlink{5.10:6}, at most a constant times
\[
 2^{C-A-B+m}X_iY_{jk}\le 2^{-c|H|}2^{m-m_*}Y_{jk}.
\]
For $m>m_*$, $m\ge0$, use \eqnlink{5.10:5} and H\"older. With
$Z_{ikm}=X_{i,m-k}$ for $m\ge1$ and $Z_{ik0}=X_i$ this gives
\[
 2^{C-A/a-(1-1/b)B-\gamma m}Z_{ikm}^{1/a}Y_{jk}^{1-1/b}
 \lesssim 2^{-c|H|}2^{-\gamma(m-m_*)}(Z_{ikm}+Y_{jk}).
\]
The exponents agree at $m=m_*$ by direct substitution. The last inequality
uses $1/a+1-1/b\ge1$ and the uniform boundedness of both arrays, by
bounding each by their maximum. All terms with $Y_{jk}$ sum to a bounded
quantity by first summing the geometric series in $m$ and then observing
that $H$ has nonzero coefficient $p$ in $i$.

\paragraph{The two remaining sums.}
For $m\ge1$ fix $i$ and $l=m-k$. On the integer pairs $(j,k)$ consider
the affine map to $(H,m-m_*)$. Its determinant in absolute value is
\[
 s\,\big|\lambda-d((1-w)\lambda+z)\big| .
\]
Indeed along $H$ constant, $B$ changes at $d/\lambda$ times the change
in $k$ and $m$ changes at the same rate as $k$. On $OR$ one has
$z=\lambda w$, so the absolute value inside is $(d-1)\lambda$.
On $RQ$ one has $z=\lambda w-1$, so it is
$|\lambda-d(\lambda-1)|=1$. Both are nonzero. Hence each unit square
in the image contains boundedly many points, uniformly in $i,l$, since
its inverse image is a translate of a fixed bounded parallelogram.
Summing $2^{-c|H|-\gamma|m-m_*|}$ over these pairs costs a constant.
Now sum $X_{il}$ by \eqnlink{5.10:7}.

For $m=0$ fix $i$ alone. The absolute determinant of $(j,k)\mapsto
(H,-m_*)$ is $sd((1-w)\lambda+z)>0$. The same unit-square count allows
summation against $X_i$. These calculations include $m_*<0$, when there
is no low-frequency sum. They prove a uniform bound for the pairing.

Taking the supremum over $g$ proves \eqnlink{5.10:3} for finite lists. For continuous
compactly supported inputs, increase to a countable dense list and use
continuity in radius. The open-majorant argument of Problem 4.1 applies
unchanged to the positive factors $t^\alpha$, giving \eqnlink{5.10:3} on all of $L^p$.
This completes the strong-type question on the open segments in the
cited theorems. \hfill$\square$
\problem{6.1}{The critical power weight for all radii}
\paragraph{Background.}
For the full spherical maximal operator $M f=\sup_{t>0}|A_t f|$,
Duoandikoetxea and Vega~\cite{DVweights} proved the weighted estimate
for $p>d/(d-1)$ and $1-d<\alpha<(d-1)p-d$ with weight $|x|^\alpha$.
Their necessary conditions left only $\alpha=1-d$ undecided. At that
endpoint Lee~\cite{LeeWeights} proved the bound for $p\ge2$ in
dimensions $d\ge3$ and for $p>2$ in the plane. The remaining range
is covered by the theorem of Fraccaroli, Lee, Lei, Roos and
Seeger~\cite[Theorem~1.1]{FLLRS}.

\begin{originalproblem}
For $d\ge3$ and $d/(d-1)<p<2$, is $M$ bounded on the space
$L^p(\mathbb R^d,|x|^{1-d}\,dx)$?
\end{originalproblem}

\begin{theorem}
For $d\ge3$ and $d/(d-1)<p<\infty$, there is a constant $C_{d,p}$
such that
\[
 \left(\int_{\mathbb R^d}\sup_{t>0}|A_t f(x)|^p |x|^{1-d}\,dx\right)^{1/p}
 \le C_{d,p}
 \left(\int_{\mathbb R^d}|f(x)|^p |x|^{1-d}\,dx\right)^{1/p}.
\]
In particular the answer is affirmative throughout the interval in Problem~6.1.
\end{theorem}

\begin{proof}
This is precisely \cite[Theorem~1.1]{FLLRS}, with $w_{1-d}(x)=|x|^{1-d}$
and the dilation set $(0,\infty)$. Its sole restriction on the finite
exponent is $p>d/(d-1)$, which includes the entire interval in question.
\end{proof}

\paragraph{Sharpness.}
The lower threshold on $p$ is necessary even for inputs supported away
from the origin. Put $p_0=d/(d-1)$ and choose $z$ with $|z|=4$. Let
\[
 f(y)=\frac{|y-z|^{1-d}}{\log(1/|y-z|)}
 \,\mathbf1_{\{0<|y-z|<1/4\}} .
\]
On the support of $f$ the weight is bounded above and below by positive
constants. In polar coordinates about $z$ the integral of $|f|^{p_0}$
is a constant times $\int_0^{1/4}dr/(r\log^{p_0}(1/r))$, which converges.
Thus $f$ lies in every one of these weighted spaces for $1\le p\le p_0$.

For $1<|x-z|<2$ take $t=|x-z|$. At angle $\theta$ from the direction
$(x-z)/t$, one has $|x-t\omega-z|=2t\sin(\theta/2)\asymp\theta$.
After the remaining angles are integrated out, the surface element is
comparable to $\theta^{d-2}\,d\theta$ near zero. Hence the average is
bounded below by a positive constant times
$\int_0^{1/16}d\theta/(\theta\log(1/\theta))=\infty$.
This occurs on a set of positive weighted measure.

\problem{7.1}{Moving centres and radii}

\paragraph{Background.}
Stein and Bourgain determined the $L^p$ range when the centre stays fixed and the radius varies freely \cite{Stein76,Bourgain86}. Chang, Dosidis and Kim obtained bounds for translations from a compact set, both at unit radius and when the translation scales with the radius \cite[Theorems~1.7 and~1.10]{CDKspheres}. Problem~7.1 of \cite{RSsurvey} allows arbitrary joint restrictions on the two parameters. We count balls covering the pairs of centres and radii in each dyadic shell. The resulting estimates also yield sparse domination and weighted bounds.

For $d\ge2$ let $\sigma$ be probability surface measure on $S^{d-1}$.
Given $V\subset\mathbb R^d\times(0,\infty)$, write
\[
 Tf(x)=M_V^*f(x)=\sup_{(u,t)\in V}
 \left|\int_{S^{d-1}}f(x+u-t\omega)\,d\sigma(\omega)\right|.
\]
Let $T_k$ use just $2^k\le t<2^{k+1}$, and write
$V_k=\{2^{-k}(u,t):(u,t)\in V,\ 2^k\le t<2^{k+1}\}$.

For bounded compactly supported $f,g$, the sparse bound asks that
$\int Tf\,|g|$ be at most a fixed constant times the supremum of
\[
 \sum_{Q\in\mathcal S}|Q|(\operatorname{av}_Q|f|^r)^{1/r}
                         (\operatorname{av}_Q|g|^s)^{1/s}.
\]
Here $\operatorname{av}_Q$ denotes the integral divided by $|Q|$.
The cubes of $\mathcal S$ must contain pairwise disjoint measurable
subsets of more than half their respective volumes. We distinguish
$\operatorname{Sp}_{\mathcal D}(r,s)$, with $\mathcal S$ in a single
prescribed lattice $\mathcal D$ as in \cite[\hyperlink{cite.RSsurvey}{(4.1)}]{RSsurvey}, from
$\operatorname{Sp}_{\rm adj}(r,s)$, where one may choose among finitely
many adjacent dyadic lattices. In the latter case one may equivalently
sum the suprema for these lattices, since the sum lies between the
maximum and a fixed multiple of it.

\begin{originalproblem}
For a given $V$, obtain $L^p$ bounds, $L^p$-improving estimates,
sparse domination and weighted $L^p$ inequalities for $M_V^*$.
\end{originalproblem}

\begin{theorem}
For arbitrary $V$ and $1\le p,q<\infty$, the norm of
$T:L^p(w)\to L^q(v)$ for locally integrable weights $w,v\ge0$
equals the supremum of the $\ell^p\to\ell^q$ matrix norms in the
two-weight version of \hyperref[sec:4.1]{Theorem~4.1} with labels $(u_I,t_I)$.
For $1\le r,s<\infty$ with $1/r+1/s>1$ and $V\ne\varnothing$,
$T\notin\operatorname{Sp}_{\mathcal D}(r,s)$ for every single fixed
lattice. Membership in $\operatorname{Sp}_{\rm adj}(r,s)$ is equivalent to the uniform bound
\eqnlink{7.1:S} below. It requires bounded aperture
$\sup_{(u,t)\in V}|u|/t<\infty$.

Suppose that the aperture is bounded and each $V_k$ can be covered
by $C h^{-\beta}$ balls of radius $h$ for $0<h\le1$, with $C$
independent of $k$ and $0\le\beta<d-1$. Then $T$ is bounded on
$L^p$ for $p>1+\beta/(d-1)$. For $\beta\le1$ this threshold is
optimal uniformly over the class, up to the endpoint.

Put $a=(d-1-\beta)/2$. For $\lambda,\mu,\nu\ge0$ summing to one, let
\[
 1/r=\lambda+\mu+\nu/2,\qquad 1/q=\lambda+\nu/2,
 \qquad \beta\lambda+\mu<a\nu,\qquad 1<r<q<\infty .
\]
Then
\[
 \|T_k f\|_q\lesssim 2^{kd(1/q-1/r)}\|f\|_r,
 \qquad T\in\operatorname{Sp}_{\rm adj}(r,q').
\]
Moreover $T$ is bounded on $L^p(|x|^\alpha)$ if
\[
 r<p<q,\qquad -d(1-p/q)<\alpha<d(p/r-1).
\]
\end{theorem}

\paragraph{Proof.}
For the matrix norm identity, use the two-weight version of
\hyperref[sec:4.1]{Theorem~4.1}, with $x+u_I-t_I\omega$ in the cap
integrals.

\paragraph{One prescribed lattice.}
Fix $(u,t)\in V$ and choose $\omega_0$ so that $w=u-t\omega_0\ne0$.
Choose a coordinate $i$ with $w_i\ne0$ and fix
$0<\epsilon<\min(t,|w_i|)/8$. For an arbitrarily large cube $P$ of
$\mathcal D$ with centre $z$ and side $L$, let
\[
 f=\mathbf1_{B(z+w/2,2\epsilon)},\qquad
 g=\mathbf1_{B(z-w/2,\epsilon)} .
\]
For $x$ in the second ball and $|\omega-\omega_0|<\epsilon/t$ we have
$f(x+u-t\omega)=1$. Thus $\int Tf\,g$ has a positive lower bound
independent of $L$. Both balls lie in $P$ for large $L$, on opposite
sides of its $i$th bisecting hyperplane. Every contributing lattice cube
therefore contains $P$. Even summing over the entire ancestor chain
including $P$ gives at most
\[
 \|f\|_r\|g\|_s\sum_{j\ge0}(2^jL)^{d(1-1/r-1/s)}\longrightarrow0 .
\]
For $1/r+1/s\le1$ the supremum is infinite for nonzero bounded
compactly supported tests. Indeed start with a cube containing both
supports and use every second ancestor, removing its predecessor in the
chain to witness sparseness.

\paragraph{The adjacent lattices.}
We now prove the geometric bounds, writing $A$ for a finite upper bound
on the aperture, and then establish the sparse criterion for general $V$.
The operator is first tested on compactly supported continuous functions. One can use finite subsets of $V$ and then a countable dense subset, since these inputs give continuous averages in $(u,t)$. For the positive maximal function the same norm bounds hold for measurable inputs by open majorants and monotone approximation. Indeed a nonnegative function can first be rounded up to powers of $b>1$ and written as a positive sum of indicators of its nested level sets with coefficients $(b-1)b^j$ for levels $b^j$. Enlarge each set to an open set with the sum of the weighted norm errors arbitrarily small, and let $b\downarrow1$. A lower semicontinuous majorant is the increasing limit of continuous functions of compact support. This controls the outer norm and also shows that a sequence of continuous approximations with summable errors gives uniform convergence of the averages almost everywhere. For sparse forms one can work directly with finite parameter sets and bounded measurable inputs, using the $L^r$ extension for each fixed average. The estimates are uniform in the finite set.

\subsection*{Frequency estimates}
Fix $\phi\in C_c^\infty(B(0,1))$ with integral one and put $\phi_h(x)=h^{-d}\phi(x/h)$. At unit scale decompose the identity into convolution with $\phi_1$ and the differences $D_j=\phi_{2^{-j}}-\phi_{2^{1-j}}$ for $j\ge1$. At scale $2^k$ dilate these kernels by $2^k$, preserving their integrals. The low term is dominated by a constant times the Hardy--Littlewood maximal function since its kernel is bounded by $C2^{-kd}$ and supported in a ball of radius $C_A2^k$.

For $h=2^{-j}$ let $T_{k,j}$ be the maximal operator using the difference at this scale. At $k=0$ its $L^1\to L^\infty$ norm is $O(h^{-1})$. Indeed a sphere of radius between one and two meets a ball of radius $2h$ in surface measure $O(h^{d-1})$, by finitely many graph charts. Its $L^1\to L^1$ norm is $O(h^{-\beta})$. In a parameter ball of radius $h$, the kernels are bounded by $C/h$ times the indicator of the $4h$-neighbourhood of one translated sphere. This envelope has bounded integral. Sum over the cover. The same unit estimates apply to the normalized set $V_k$.

We prove the stronger global estimate
\[
 \big\|\sup_k T_{k,j} f\big\|_2\lesssim h^a\|f\|_2 .
\]
For $s\ge1$, the Fourier transform of the sphere in a fixed direction and its first radial derivative are $O(s^{-(d-1)/2})$. Indeed their integrals, up to constants, have phase $-s z$ and amplitudes $z^i(1-z^2)^{(d-3)/2}$ on $[-1,1]$, $i=0,1$. Use smooth dyadic pieces at distances $b$ from the endpoints. Each contributes at most $C_N b^{(d-1)/2}(1+sb)^{-N}$ by rescaling and integrating by parts $N$ times. The interior contributes $O_N(s^{-N})$ by the same integration. Summation gives the assertion.

Cover each $V_k$ by $O(h^{-\beta})$ boxes of side comparable to $h$, with the radius coordinate bounded away from zero. On a rescaled unit box the squared supremum of a smooth function is at most a constant times the sum of integrals of squares of all mixed derivatives using each coordinate at most once. This follows by iterating the one-dimensional bound from the fundamental theorem of calculus and Cauchy--Schwarz. For $s=2^k|\xi|$, each resulting multiplier is bounded by
\[
 C_N(1+s)^{-(d-1)/2}\min(hs,1)(1+hs)^{-N}.
\]
In fact the scaled derivatives cost at most $(1+hs)^{d+1}$, which the rapid decay of the difference multiplier absorbs. Its zero at the origin supplies the factor $hs$ for $hs\le1$.

\paragraph{A low-frequency detail.}
For summation over $k$ in high dimensions, choose $\phi$ above with all moments of positive order below some integer $M>d$ zero. Such a kernel is a linear combination of $M$ distinct dilates by factors in $(0,1]$ of a fixed smooth bump of mass one. Choose the coefficients so their moments of orders $0,\ldots,M-1$ equal $1,0,\ldots,0$ by the invertible Vandermonde system. The preceding minimum can then be replaced by $\min((hs)^M,1)$, by Taylor's formula. Summing its squared multiplier bound over $k$ gives $O(h^{d-1})$ uniformly in $\xi$. Indeed split at $s=1$ and $s=h^{-1}$ and sum three geometric series. The squared supremum is bounded by the sum of squared suprema over boxes and $k$. Plancherel now gives the claimed factor $h^{d-1-\beta}$ in the squared estimate. In particular $T$ is bounded on $L^2$ by summation.

Linearize a finite maximum by choosing a maximizing parameter measurably and multiplying by a sign of modulus at most one. Interpolation of the three unit bounds with coefficients $\lambda,\mu,\nu$ gives
\[
 \|T_{k,j} f\|_q\lesssim 2^{kd(1/q-1/r)}2^{-cj}\|f\|_r,
 \qquad c=a\nu-\beta\lambda-\mu>0.
\]
Here the scale factor follows by changing $x$ to $2^kx$. The low term satisfies the same estimate with $j=0$ by Young's inequality. Summing proves the improving bound.

\subsection*{Sparse domination}
For a general treatment of sparse domination across scales see
Beltran, Roos and Seeger~\cite{BRSsparse}. We adapt the stopping argument for spherical averages in \cite[\S\S2--3]{LaceySparse}. The decay in $j$ above will control the contribution of the small stopping cubes.

Choose finitely many adjacent grids so that every ball of radius $C_A2^k$ about an output point is contained in a cube $Q$ containing that point of side $2^{k+B}$, where $B$ is fixed. At side $2^j$ take the grids with shifts $2^j(-1)^j\theta$, $\theta\in\{-1/3,1/3\}^d$. Nesting follows since $3\theta$ is integral. Each lattice contains every
compact set in a sufficiently large cube, as its coordinate boundaries
at side $2^j$ stay at least $2^j/3$ from the origin. In each coordinate the projected ball, of length less than $2^j/3$ for $j=k+B$, avoids the boundaries of at least one choice. Take $C_A$ large enough to include the supports of all the preceding convolutions.

For a finite maximum and bounded compactly supported $f,g$, assign each output point in the support of $g$ to a maximizing scale and such a cube, breaking ties in a fixed order. The resulting measurable sets $E_Q\subset Q$ are disjoint. It suffices in one grid to bound
\[
 \sum_Q\int_{E_Q} T_{k(Q)}(f\mathbf1_Q)\,|g|,\qquad
 2^{k(Q)+B}=\ell(Q),
\]
where each shell is restricted to the finite parameters. Start at maximal assigned cubes. Within a top $R$ write $F=(\operatorname{av}_R |f|^r)^{1/r}$ and $G=(\operatorname{av}_R |g|^{q'})^{1/q'}$. Zero averages give a zero sum. Stop at maximal strict descendants $P$ where either average root exceeds $D$ times the corresponding top value. Their total measure is at most $(D^{-r}+D^{-q'})|R|<|R|/2$ for large $D$.

Consider assigned cubes $Q\subset R$ not contained in a stop. Replace $f\mathbf1_R$ on each stop by its mean to form $f_0$, and put $b_P=(f-\operatorname{av}_P f)\mathbf1_P$. The parent bound and differentiation give $\|f_0\|_\infty\lesssim F$ and $\sum_P\|b_P\|_r^r\lesssim |R|F^r$. By disjointness the good part costs at most $\|Tf_0\|_{L^q(R)}|R|^{1/q'}G\lesssim |R|FG$. For $q\le2$ use the global $L^2$ estimate and Hölder on $R$. For $q>2$ use the same estimate and $\|Tf_0\|_\infty\lesssim F$.

For $n\ge1$ let $b_{Q,n}$ sum the $b_P$ inside $Q$ with $\ell(P)=2^{-n}\ell(Q)$. These exhaust the bad terms by nesting. For some $c_1>0$ we have
\[
 \|T_{k(Q)} b_{Q,n}\|_{L^q(Q)}
 \lesssim 2^{-c_1 n}|Q|^{1/q-1/r}\|b_{Q,n}\|_r .
\]
Indeed put $J=\lfloor n/(2d+2)\rfloor$. The differences with $j>J$ cost $O(2^{-cJ})$ by the improving bound. The remaining convolution uses $\phi_{2^{k(Q)-J}}$. Its kernel gradient is bounded by $C_B\ell(Q)^{-d-1}2^{(d+1)J}$ since the spherical measure has mass one. Subtract the kernel value at each stop centre and use $\int b_P=0$. The pointwise bound becomes $C_B2^{-n/2}|Q|^{-1}\|b_{Q,n}\|_1$, which implies the claim by Hölder.

Set $H_Q=(|Q|^{-1}\int_{E_Q}|g|^{q'})^{1/q'}\le DG$. For fixed $n$, each $P$ has only one ancestor at the indicated distance. Since $r'>q'$, Hölder first in space and then over cubes bounds this contribution by
\[
 C2^{-c_1 n}\Big(\sum_Q\|b_{Q,n}\|_r^r\Big)^{1/r}
 \Big(\sum_Q|Q|H_Q^{r'}\Big)^{1/r'}\lesssim 2^{-c_1 n}|R|FG .
\]
Indeed the second sum is at most $(DG)^{r'-q'}\int_R|g|^{q'}$. Sum in $n$ and recurse on the stops with assigned descendants. Only finitely many assigned scales occur. Removing the stops from each top supplies the disjoint sparse sets. This proves the claimed finite sum of sparse forms. For nonnegative
continuous $f,g$ increase the finite lists of parameters to exhaust a
countable dense subset. Monotone convergence on the left preserves the
bound by the maximal sparse form. The passage to general tests is justified
below by the comparison with the integral of a supremum.

\subsection*{Weights, sharpness and limitations}
For the general weighted estimate from sparse domination see \cite[Proposition~6.4]{BFP}. Here a direct application of Hölder's inequality suffices for the stated power weights.

For $r<p<q$ choose $r<u<p$ and $q'<v<p'$. A sufficient condition on a positive weight is
\[
 \sup_Q\left(\operatorname{av}_Q w^{-ru/[p(u-r)]}\right)^{1/r-1/u}
 \left(\operatorname{av}_Q w^{q'v/[p(v-q')]}\right)^{1/q'-1/v}<\infty .
\]
Indeed factor $f=(fw^{1/p})w^{-1/p}$ and $g=(gw^{-1/p})w^{1/p}$. Hölder on each cube leaves the $u$ and $v$ average roots of the weighted functions times this constant. On the disjoint sparse subsets these roots are bounded by the respective Hardy--Littlewood maximal functions of powers, raised to $1/u$ and $1/v$. Integrate their product and use Hölder and the maximal theorem at $p/u,p'/v>1$. Duality gives the weighted bound. For $w=|x|^\alpha$, take $u,v$ close enough to $p,p'$ that the two powers of $|x|$ exceed $-d$, precisely possible under the stated strict inequalities. For every $b>-d$ the average of $|x|^b$ is comparable to $(|x_Q|+\ell(Q))^b$ by distance comparison far from the origin and rescaling on the remaining compact set of normalized centres. The powers thus cancel.

For the unweighted diagonal, the coefficient condition on $\mu=0$ is $\nu>2\beta/(d-1+\beta)$. The corresponding $r=q$ range runs from $1+\beta/(d-1)$ to $2$, excluding the lower endpoint. For each interior $p$, first choose $\nu$ giving $r=q=p$, then transfer a small mass from $\nu$ into $\mu$ to get $r<p<q$. For $p\ge2$ use the global $L^2$ and $L^\infty$ estimates.

For $0<\beta<1$ take vertical parameters at radii given by the two end subinterval Cantor construction in $[1,2]$ with contraction $2^{-1/\beta}$. At generation $j$ the $2^j$ intervals of length $h=2^{-j/\beta}$ give the covering bound at all scales by comparison of consecutive generations. Their left endpoints belong to the set and are $h$-separated. For $\beta=1$ use $[1,2]$ and a uniform mesh. Input $\mathbf1_{B(0,h)}$ gives output at least $c h^{d-1}$ on annuli of width $h/4$ at those radii by a cap of angular radius $h/8$. Thus $h^{d-1+(1-\beta)/p}\lesssim h^{d/p}$ is necessary, giving the asserted threshold. For $\beta=0$ take $V=\{(0,2^k):k\in\mathbb Z\}$. Each shell contains one parameter, and even weak type $(1,1)$ fails by \hyperref[sec:2.1]{Theorem~2.1}. Dilating the example by all dyadic factors preserves the hypotheses if accumulation at zero is desired.

Finally, if $|u|>10t$ for $(u,t)\in V$, take indicators of $B(u,3t)$ and $B(0,t)$ as $f,g$. The pairing is at least $c t^d$. Any contributing cube has side $\gtrsim|u|$ and at each dyadic size only boundedly many such cubes meet both balls in one grid. The sparse sum is at most $C t^d(t/|u|)^{d(1/r+1/s-1)}$ by geometric summation. Uniform sparse domination forces bounded $|u|/t$. Even bounded aperture alone is insufficient for finite diagonal bounds. For a fixed radius one and all $|u|\le1$, the indicator of a shell of thickness $h$ about the unit sphere gives output one throughout the unit ball by taking $u=-x$, while its $L^p$ norm tends to zero for finite $p$.

\par\Needspace{93pt}\pdfbookmark[2]{A sparse test for arbitrary approach sets}{sub9}
\subsection*{A sparse test for arbitrary approach sets}
There is also a finite criterion for the sparse part of the question without the aperture or covering assumptions. This gives a test for each pair of exponents, at the price of an optimization on successively larger arrays. Fix $1\le r,s<\infty$ with $1/r+1/s>1$. We use the adjacent lattices. The comparison with the integral below
also proves equivalence with the supremum over arbitrary dyadic lattices.

Use the output and input cells of Problem 4.1, with side $h=2^{-n}$, unit weights, and one label $(u_I,t_I)$ per output cell. Thus $H_{IJ}$ there is the integral over $I$ of the translated spherical average of $\mathbf1_J$. For a probability table $\pi$ supported on $H_{IJ}>0$, let $a_J=\pi^J$ and $b_I=\pi_I$ be its column and row sums. Write $\mathcal H(c)=-\sum c_i\log c_i$ for probability entropy, with zero terms omitted.

Let $D$ range over the grid cells and let $Q$ range over all cubes made of whole cells within the box and containing $D$. Denote their number of cells by $n_Q$. Choose masses $\rho_{DQ}\ge0$ summing to one and two probability vectors $u_{DQ},v_{DQ}$ on the cells of each $Q$, extended by zero to the other cells. Impose
\[
 \sum_{D,Q}\rho_{DQ}u_{DQ}=a,\qquad
 \sum_{D,Q}\rho_{DQ}v_{DQ}=b,\qquad \rho_D=\sum_Q\rho_{DQ}.
\]
These constraints are feasible by using the entire box for $Q$. Define $P(a,b)$ as the maximum of
\[
 \mathcal H((\rho_D)_D)+
 \sum_{D,Q}\rho_{DQ}
 \left(\frac{\mathcal H(u_{DQ})-\log n_Q}{r}
       +\frac{\mathcal H(v_{DQ})-\log n_Q}{s}\right).
\]
The necessary and sufficient condition for $T\in\operatorname{Sp}_{\rm adj}(r,s)$ is
\[
 \sup_{n,\,(u_I,t_I)_I,\,\pi}
 \left(\sum_{I,J:\pi_{IJ}>0}\pi_{IJ}\log\frac{H_{IJ}}{h^d\pi_{IJ}}-P(a,b)\right)<\infty . \tag{S}\label{eq:7.1:S}
\]
All dependence on $V$ is in the cap integrals $H_{IJ}$. The function $P$ is determined solely by the finite cube geometry and $r,s$.

\paragraph{Reduction to cells.}
For bounded compactly supported inputs, the maximal sparse form is comparable to
\[
 \int \sup_{Q\ni x}
 (\operatorname{av}_Q|f|^r)^{1/r}(\operatorname{av}_Q|g|^s)^{1/s}\,dx
\]
with the supremum over axis-parallel cubes. The sparse sum is at most twice this by disjointness. In the converse direction cover cubes by comparable adjacent dyadic cubes as above. In each grid first take finitely many cubes, start at their maximal members and stop whenever either average root grows by a fixed large factor as in the preceding proof. Each selected cube has its product bounded by a constant times that of its stopping ancestor, by maximality of the stops. Thus the integral is controlled by a sparse sum. Increase the finite lists and apply monotone convergence.

For cell values $x_J,y_I\ge0$ extended by zero off the box, the integral is comparable to
\[
 h^d \sum_D\max_{Q\supset D}
 \left(\frac{\sum_{J\subset Q}x_J^r}{n_Q}\right)^{1/r}
 \left(\frac{\sum_{I\subset Q}y_I^s}{n_Q}\right)^{1/s},
\]
using just the cell cubes in the maximum. The lower estimate is immediate. For the upper estimate, project an integration point coordinatewise onto the box. Every cube through that point meeting the box has its intersection contained in a grid cube through the projected point with side at most the original side plus $2h$, capped by the box side. Include the cell at the projected point, using a fixed boundary convention. For sides below $h$ there are only boundedly many cells in this enlargement, so taking the largest cell values also costs a bounded factor.

\paragraph{Integration outside the box.}
For a point outside the box with distance to the box at most its side $L$ in the maximum norm, use reflection into the box across each exceeded face. The reflected point is within twice the side of any contributing cube from the original point. Use the same enclosure with side at most three times the original side plus $2h$. The reflection has multiplicity at most $3^d$. For distances $\asymp2^j L$, $j\ge0$, the integral is at most a constant times the whole-box term $L^d(\operatorname{av}|f|^r)^{1/r}(\operatorname{av}|g|^s)^{1/s}$ times $2^{jd(1-1/r-1/s)}$. The series converges and that whole-box term is included in the cell estimate.

It follows that the sparse bound implies the finite comparison of $\sum_{IJ}H_{IJ}x_J y_I$ with the last cell expression. Step inputs can be approximated as in Problem 4.1. Indeed the integral with a supremum is continuous under bounded compactly supported approximation in $L^p\times L^{p'}$, $r<p<s'$, by the triangle inequality and the Hardy--Littlewood theorem as in the weight proof. Conversely, for continuous nonnegative $f,g$ and any finite list of labels choose one on each output cell maximizing the integral of the step approximation there. The convergence argument of Problem 4.1 gives the desired pairing in the limit. The cell expression is bounded by the integral above and converges in the needed upper-bound sense by the same continuity. Increasing the label lists gives the positive maximal inequality. It extends to bounded compactly supported measurable tests by the diagonal $L^p$ bound implied by that inequality, using the majorants above. For general simple tests, dominate by the corresponding nonnegative tests, truncate both to expanding boxes and use monotone convergence on the left. On the right every truncated sparse form is bounded by the same form on the original tests.

\paragraph{Eliminating the cell values.}
Take positive cell values and write $X_J=\log x_J$, $Y_I=\log y_I$. The identity
\[
 \log\sum_i e^{z_i}=\max_c\left(\sum_i c_i z_i+\mathcal H(c)\right)
\]
over probability vectors follows by weighted arithmetic-geometric mean with equality at $c_i$ proportional to $e^{z_i}$. Apply it to the cell expression divided by $h^d$, first to the outer sum and then to the two power sums. Replacing the intermediate maximum over cubes by a maximum over probability mixtures does not affect a linear objective. The logarithm is therefore
\[
 \max_{a,b}\big(a\cdot X+b\cdot Y+P(a,b)\big).
\]
The maximum defining $P$ exists by compactness, and compactness also gives upper semicontinuity under limits of the marginals. It is concave. Indeed mix the masses of two maximizers and take the corresponding mass-weighted mixtures of the vectors separately on each $(D,Q)$. Concavity of $-t\log t$ gives the inequality term by term.

For prescribed $a,b$ the supremum over $X,Y$ of $a\cdot X+b\cdot Y$ minus this last maximum equals $-P(a,b)$. The upper bound follows by inclusion. To prove the reverse inequality separate $(a,b,P(a,b)+\epsilon)$ strictly from the closed convex hypograph of $P$. The coefficient of the last coordinate is nonnegative by downward closure and cannot vanish since $(a,b,P(a,b))$ belongs to the hypograph. Normalize it to one. The other coefficients then give $X,Y$ with difference at least $-P(a,b)-\epsilon$. Let $\epsilon\downarrow0$. Finally apply the logarithmic identity to the numerator with probabilities $\pi$ on its positive entries, subtract $d\log h$ and interchange the two suprema. This gives precisely the asserted test. Zero cell values follow by continuity, and an identically zero numerator imposes no condition.

\paragraph{Related work and scope.}
For Lipschitz graphs see
\href{https://hexagonmath.org/2612.04617v2}{Hexagon 2612.04617v2}
(solved by AI on 20 December 2026). Arbitrary $V$ need not be a graph. The sufficient covering conditions alone need not give optimal exponents for each individual set. Independent coordinate dilations in the survey's next paragraph are a different family. In dimensions $d\ge3$, the theorem of J.~B.~Lee, S.~Lee and J.~Oh \cite[Theorem~1.1 with $r=2$]{LLOstrong} gives exactly $p>(d+1)/(d-1)$ for the supremum of the sphere averages with each coordinate scaled independently over positive numbers.

\paragraph{The restricted helix suggested in Section 7.2.}
For the curve $c(\theta)=(\cos\theta,\sin\theta,\theta)$, $0\le\theta\le2\pi$, take normalized parameter measure. Restrict its dilates to a set of radii satisfying the same shell covering bound with $0\le\beta<2/3$ and no translations. The proof above gives the diagonal bound for $p>1+3\beta/2$, and the improving, sparse and weighted conclusions with the interpolation condition changed to
\[
 \beta\lambda+2\mu<(1/3-\beta/2)\nu.
\]
Here are the changes. A ball of radius $h$ meets parameter length at most $2h$ by the third coordinate. Thus the difference kernel has height $O(h^{-2})$ and its support in a parameter interval of length $h$ is covered by $O(h^{-1})$ balls of radius $O(h)$, giving bounded mass for the envelope.

For a unit vector $e$ put $P(\theta)=e\cdot c(\theta)$. The Fourier integral and first radial derivative have bounded smooth amplitudes with uniformly bounded first derivatives. Their common oscillatory factor is $e^{-isP}$. At least one of $|P'|,|P''|,|P'''|$ is bounded below by a uniform constant since the three derivative vectors form a basis with determinant of absolute value one. Partition into a bounded number of intervals on each of which one such bound persists, by the uniform upper bounds on derivatives through order four. Subdivide at the zeros of $P''$ when it is not identically zero, so that $P'$ is monotone. Where $|P'|\ge b$ integration by parts costs $O((sb)^{-1})$ since $1/P'$ has variation at most $2/b$ on each component. Where $|P'|<b$ the length is $O(\sqrt b)$ for $0<b<1$. Indeed the first derivative lower bound makes this empty for small $b$, the second gives length $O(b)$ by the mean value theorem, and the third gives $O(\sqrt b)$ by taking a second difference of $P'$ at the endpoints and midpoint. That difference is at least a constant times the squared length by integrating $P'''$ twice, and at most $4b$. Take $b=s^{-2/3}$ to get $O(s^{-1/3})$. This replaces $(d-1)/2$ by $1/3$ in the square sum. All subsequent estimates use only those bounds and compact support. No sharp threshold for each fractal set is inferred.

\problem{7.4}{Horizontal dimension two}

\paragraph{Background.}
Nevo and Thangavelu introduced horizontal spherical means in their work on ergodic averages \cite{NTergodic}. For $\mathbb H^n$ with $n\ge2$,
M\"uller and Seeger~\cite{MS04} and independently Narayanan and
Thangavelu~\cite{NT04} obtained the sharp range $p>2n/(2n-1)$.
On the first Heisenberg group, Beltran, Guo, Hickman and Seeger proved the bound for $p>2$ when the input is radial in its horizontal variable \cite[Theorem~1.1]{BGHSradial}. For unrestricted inputs the key difficulty is that the plane containing the circles varies with the centre. We exploit how these planes intersect.

Use the coordinates of \cite[\hyperlink{cite.RSsurvey}{(7.2)}]{RSsurvey}. On $G=\mathbb R^d\times\mathbb R^m$
let $X=(x,u)$ and $B(x,y)=(x^\top J_i y)_{i=1}^m$ for real
skew-symmetric $d\times d$ matrices $J_1,\ldots,J_m$. The group product is $(x,u)(y,v)=(x+y,u+v+B(x,y))$. Write
\[
 A_t f(x,u)=\int_{S^{d-1}} f(x-t\omega,u-tB(x,\omega))\,d\sigma(\omega),
 \qquad M f=\sup_{t>0}|A_t f|.
\]
Here $\sigma$ is normalized surface measure. Lebesgue measure is Haar
measure since translations have block triangular Jacobian with identity
diagonal blocks.

\begin{originalproblem}
When $d=2$, does the global Nevo--Thangavelu maximal operator $M$
map $L^p(G)$ to itself for every $p>2$?
\end{originalproblem}

\begin{theorem}
For every such $G$ with $d=2$ and every $1\le p\le\infty$,
\[
 \|Mf\|_{L^p(G)}\le C_p\|f\|_{L^p(G)}
 \quad\Longleftrightarrow\quad 2<p\le\infty ,
\]
where the inequality is required for all $f\in L^p(G)$.
For $1\le p\le2$ it fails even for $1\le t\le2$.
\end{theorem}

\paragraph{The normalized problem.}
Write $\mathbb H^1=\mathbb C\times\mathbb R$ with
$B(x,y)=\omega(x,y)=\tfrac12\operatorname{Im}(x\overline y)$. We will prove
\[
 \left\|\sup_{r>0} A_r|f|\right\|_p\lesssim_p\|f\|_p
 \quad (2<p<\infty),\qquad
 A_r f(X)=\int_{|z|=1} f\big(X(rz,0)\big)\,d\sigma(z).
\]
Changing the sign of the circle variable has no effect. We first reduce
the general question to this statement and prove necessity. For
sufficiency the main issue is a \hyperlink{hmoment.2}{local fourth moment}. If it is too large,
many circles must pass through the same input cells with compatible
frequencies. The \hyperlink{hgraph.2}{incidence graph} then yields many paths with
\hyperlink{hthree.2}{three successive changes of circle}, contradicting a volume estimate. To sum over all radii we use
\hyperlink{hdiff.2}{one difference of smooth averages} at each scale. We follow
the incidence strategy of
\href{https://arxiv.org/abs/2612.20391}{arXiv:2612.20391}
(solved by AI on 13 December 2026).

\paragraph{Reduction.}
Every alternating scalar form on $\mathbb R^2$ is determined by its value on the ordered coordinate basis, so $B(x,y)=b\,\tfrac12\operatorname{Im}(x\overline y)$ for a fixed $b\in\mathbb R^m$. If $b\ne0$, choose an invertible linear map $L$ with $Lb=e_1$. In the new coordinates $Lu=(s,z)$ the operator acts by the normalized Heisenberg maximal operator at each fixed $z$. Integrate its $p$th power inequality over $z$ and change variables back. The constant Jacobian cancels. If $b=0$, the required plane estimate follows from the same estimate. Truncate to $|x|\le R$ and $0<t\le R$, and test on $|g(y)|\mathbf1_{[-2R^2,2R^2]}(v)$. For $|s|\le R^2$ every shifted central argument lies in this interval since $|t\operatorname{Im}(x\overline\omega)/2|\le R^2/2$. Integrating in $s$ gives the truncated plane bound with at most a factor $2^{1/p}$. Let $R\to\infty$ and apply it on each central slice. The supremum norm bound follows from total mass one.

For $1\le p\le2$, take the horizontal factor $(|y|\log(1/|y|))^{-1}$ on $0<|y|<1/4$ and zero elsewhere, times the indicator of a central ball of radius $1+4\|B\|$, where $\|B\|$ denotes the bilinear norm. The horizontal square integral is finite by $\int_0^{1/4}dr/(r\log^2(1/r))<\infty$. At $1<|x|<2$, $|u|<1$, choose $t=|x|$. At angular distance $s$ from $x/|x|$ one has $|x-t\omega|=2t\sin(s/2)\asymp s$ near zero. The central cutoff is one and $\int_0^{1/8}ds/(s\log(1/s))=\infty$. This proves necessity even for $1\le t\le2$.

\par\Needspace{93pt}\pdfbookmark[2]{Fourier estimates for the circle proof}{hfourier}
\subsection*{Fourier estimates used for the circle}

Use the phase $-ix\cdot\xi$ in the Fourier transform throughout this
problem, and identify $\mathbb C$ with the oriented Euclidean plane.
In particular $x\cdot iy=2\omega(x,y)$. We first record the two
restriction estimates used in the proof. The first is needed for
sections by a hyperplane, the second for four independent normals.

\paragraph{The ordinary cone in three dimensions.}
We use the square function estimate of Guth, Wang and Zhang
\cite[Theorem~1.1 and footnote~1]{GWZ}. Let $0<\kappa\le1$. On the
$\kappa$-neighbourhood of
$\{(\xi,t)\in\mathbb R^2\times\mathbb R:|\xi|=t,\ 1/2\le t\le1\}$
take the usual cover of bounded multiplicity by boxes $\pi$ of sizes
$1,\sqrt\kappa,\kappa$ along the generating line, the angular tangent
and the normal, respectively. If $\widehat G$ is supported in this
neighbourhood and $G=\sum_\pi G_\pi$ with
$\operatorname{supp}\widehat G_\pi\subset\pi$, then for each $\epsilon>0$
\[
 \int_{\mathbb R^3}|G|^4\le C_\epsilon\kappa^{-\epsilon}
 \int_{\mathbb R^3}\left(\sum_\pi |G_\pi|^2\right)^2 .
\]
This is the fourth-power version, using $\epsilon/4$ in the theorem.
For a fixed annulus about the origin one can split the radial variable
into finitely many comparable ranges and use dilations and reflection
to treat both sheets. We use smooth partitions subordinate to slightly
enlarged boxes. Their multipliers have uniformly integrable kernels.
Indeed one can take bumps equal to one on the covering boxes and
divide by their sum where this is at least one, smoothing the reciprocal
below one. Intersecting enlarged boxes have angular separation
$O(\sqrt\kappa)$, hence in coordinates mapping one box to the unit cube
the others have bounded axes and bounded inverse axes. For the long
axis the normal deviation is $O(\kappa)$ by the cosine formula, and for
the angular axis the extra normal component is
$O(\sqrt\kappa\sqrt\kappa)$. The rescaled cutoffs consequently have
uniform derivatives. Integration by parts gives kernel decay faster
than any inverse power in the dual coordinates. An invertible linear
change of frequency variables preserves this kernel $L^1$ bound by
change of variables.

\paragraph{Four hypersurfaces in four dimensions.}
Write
$\mathcal E_j u(s)=\int e^{is\cdot\Sigma_j(z)}u(z)\,dz$
for smooth parametrizations $\Sigma_j$ on fixed bounded three-dimensional
parameter boxes, $1\le j\le4$. For $D\ge2$ suppose each chart is defined
on the $D^{-1}$-neighborhood of $\operatorname{supp}u_j$. There its first
and second derivatives are bounded by $D$ and the smallest singular value
of $d\Sigma_j$ is at least $D^{-1}$. Suppose also that the four
unit normals, one anywhere on each of the four supports, have absolute
determinant at least $D^{-1}$. On every cube $Q$ of side $R\ge1$,
\[
 \int_Q\prod_{j=1}^4|\mathcal E_j u_j(s)|^{2/3}\,ds
 \le C_\epsilon D^{C_\epsilon}R^\epsilon
        \prod_{j=1}^4\|u_j\|_2^{2/3}. \tag{H2.1}\label{eq:7.4:H2.1}
\]
The exponents in the dependence on $D$ can be taken independently of
all later parameters.

Here is a derivation including the dependence on $D$. We use
the multilinear restriction theorem of Bennett, Carbery and Tao
\cite[Theorem~1.16, conditions \hyperlink{cite.BCTrestriction}{(1)}--\hyperlink{cite.BCTrestriction}{(2)}]{BCTrestriction} in dimension four with
$p=2$, $q=8/3$. For parametrizations on fixed bounded boxes of bounded
$C^2$ norm, with the determinant of their four \emph{unnormalized}
normals (exterior products of their three partial derivatives) bounded
below by a fixed positive number throughout the product of the boxes,
the left side on a ball of radius $R\ge1$ is bounded by
$C_\epsilon R^\epsilon\prod_j\|u_j\|_2^{2/3}$. This follows by raising
the norm estimate there to power $2/3$ and adjusting $\epsilon$.
Translations of the ball only modulate the data. A fixed factor in
the phase is removed by scaling the ball. Reversing a parameter
orientation allows a negative determinant of constant sign as well.

Partition each support using disjoint cubes of side $\rho=cD^{-8}$,
where $c$ is a small absolute constant. In a fixed quadruple of occupied
cubes choose points $z_j$ of their supports. Let $M_0$ have rows the
four unit normals at those points. Then $\|M_0\|\le2$ and
$\|M_0^{-1}\|\lesssim D$ by cofactors. The linear map
$A_j=M_0\,d\Sigma_j(z_j)$ takes $\mathbb R^3$ onto $e_j^\perp$ with
$\|A_j\|\le 2D$ and $\|A_j^{-1}\|\lesssim D^2$, identifying $e_j^\perp$
isometrically with $\mathbb R^3$. With $r=8D\rho$ change parameters by
$z=z_j+rA_j^{-1}\xi$. The new support lies in $[-1,1]^3$. Consider
\[
 \Phi_j(\xi)=r^{-1}M_0
       \big(\Sigma_j(z_j+rA_j^{-1}\xi)-\Sigma_j(z_j)\big).
\]
On $[-2,2]^3$ the original parameter stays within $O(rD^2)$ of $z_j$,
less than $D^{-1}$. The second derivative of $\Phi_j$ is
$O(rD^5)$, while its derivative at zero is the coordinate embedding
onto $e_j^\perp$. Thus the fixed-constant hypotheses hold by decreasing
$c$. The new data have $L^2$ norms multiplied by
$|\det(rA_j^{-1})|^{1/2}\lesssim(rD^2)^{3/2}$. The new spatial variable
is $rM_0^{-t}s$, up to a harmless modulation in the extension formula.
The image of $Q$ lies in a ball of radius $O(R)$, and the inverse
Jacobian is at most $16r^{-4}$. This gives a polynomial loss in $D$.
There are $O(\rho^{-12})$ quadruples, and $|\sum a_k|^{2/3}\le
\sum|a_k|^{2/3}$ permits summation using the full data norms for
each quadruple. This proves \eqnlink{7.4:H2.1}.

\paragraph{An integral estimate without frequency cutoffs.}
We will use
\[
 \int_a^b\int_{\mathbb H^1}|A_r f(X)|^4\,dX\,dr
 \lesssim_{a,b}\|f\|_2^4,\qquad 0<a<b<\infty . \tag{H2.2}\label{eq:7.4:H2.2}
\]
For a nonnegative $B\in L^2(S^1,d\sigma)$, put
$A=\int B^2\,d\sigma$, $m=\int zB(z)^2\,d\sigma(z)$. If $A>0$ then
$|m|<A$, since equality requires concentration at a single point.
For $a_0=|m|/A$, the substitution $t=\tan(\theta/2)$ gives
\[
 \int \frac{d\sigma(z)}{1-z\cdot m/A}
 =\frac1\pi\int_{\mathbb R}\frac{dt}{1-a_0+(1+a_0)t^2}
 =(1-a_0^2)^{-1/2}.
\]
Cauchy--Schwarz with weight $1-z\cdot m/A$ yields
\[
 \left(\int B\,d\sigma\right)^4\le A^2-|m|^2
 =\iint(1-z\cdot z')B(z)^2 B(z')^2\,d\sigma(z)\,d\sigma(z').
\]
Apply this with $B(z)=|f(X(rz,0))|$. Put
$Y_j=X(re^{i\theta_j},0)$ and take
$\eta=\theta_2-\theta_1$ modulo $2\pi$ in $(0,2\pi)$. In the relative
coordinate $Y_1^{-1}Y_2=(d e^{i\alpha},v)$ the product law gives
\[
 d=2r\sin(\eta/2),\quad v=r^2\sin(\eta/2)\cos(\eta/2),\quad
 \alpha=\theta_1+\eta/2+\pi/2.
\]
The ratio $4v/d^2=\cot(\eta/2)$ recovers $\eta$, then $d,\alpha,Y_1$
recover $r,\theta_1,X$. The Jacobian in absolute value equals
$d\,|\partial(d,v)/\partial(r,\eta)|=d r^2\sin(\eta/2)
=r^3(1-\cos\eta)$, since the group translations preserve volume.
Changing variables cancels the angular weight and leaves at most a
constant times $a^{-3}\int |f(Y_1)|^2|f(Y_2)|^2\,dY_1dY_2$.
Truncation and monotone convergence justify this for arbitrary
$|f|\in L^2$.

\par\Needspace{93pt}\pdfbookmark[2]{A local fourth moment with power decay}{hmoment}
\subsection*{A local fourth moment with power decay}

Use $q=r^2/4$, $I=[1/4,1]$ and choose a compact interval
$I'\subset(0,\infty)$ containing $I$ in its interior. With
$\rho\in C^\infty_c((0,\infty))$ equal to one on a neighbourhood
of $[1,2]$, let $F^0(X,q)=\rho(2\sqrt q)A_{2\sqrt q}f(X)$ for
$q>0$ and zero otherwise. Use inhomogeneous smooth dyadic partitions
in the Fourier variables $\lambda,\tau$ dual to $u,q$ respectively.
A piece has multiplier $\chi(\lambda/K)\psi(\tau/H)$, with $K,H$
dyadic and at least one, allowing a low-frequency bump at scale one
in either coordinate. Split every annular factor by sign. Only
finitely many fixed bump profiles are needed. Write $L=\max(H,K)$.

Let $F$ denote the resulting projection of $F^0$. We also use angular
multipliers in the integral defining this projection. For $Z=(x,u,q)$
write
\[
 \theta=\arg(y-x),\qquad \phi=\arg(\tau+i\lambda),\qquad
 \gamma=\theta+2\phi\pmod{2\pi}.
\]
Define $T[a]$ by
\[
 \widehat{T[a]f}_{u,q}(x,\lambda,\tau)
 =\frac{\chi(\lambda/K)\psi(\tau/H)}{4\pi}
 \int_{\mathbb C} e^{i\lambda\omega(x,y)-i\tau |x-y|^2/4}
 \rho(|x-y|)a(\theta,\phi)\widehat f_u(y,\lambda)\,dy . \tag{H3.1}\label{eq:7.4:H3.1}
\]
Here $F=T[1]f$. In fact $v=u+\omega(x,y)$ on the circle, the polar
substitution $y=x+2\sqrt q\,e^{i\theta}$ has $dy=2\,dq\,d\theta$,
and $d\sigma=d\theta/(2\pi)$. This proves \eqnlink{7.4:H3.1} with $a=1$
including the normalizing constant.

\paragraph{The estimate to prove.}
For a fixed bounded box $\Omega$ in $\mathbb H^1$, a measurable set
$E$ of measure at most one anywhere in the group and $|f|\le\mathbf1_E$,
we claim for some $c>0$ that
\[
 \int_{\Omega\times I'} |F|^4\,dZ\lesssim L^{-1-c}|E| . \tag{H3.2}\label{eq:7.4:H3.2}
\]
We will prove this by contradiction. First, for $L\ge2$,
\[
 \|F\|_\infty\lesssim\|f\|_\infty,\quad
 \|F\|_2^2\lesssim HL^{-2}\|f\|_2^2,\quad
 \|F\|_4^4\lesssim\|f\|_2^4. \tag{H3.3}\label{eq:7.4:H3.3}
\]
The norms on the left are on the full four-dimensional space.
The two frequency projections are uniformly bounded on all $L^p$,
$1\le p\le\infty$, by the $L^1$ norms of the rescaled kernels.
This gives the first estimate and, using \eqnlink{7.4:H2.2} with $dq=r\,dr/2$,
the last one. For the middle estimate, at fixed $\lambda,\tau$ the
phase after removing pure phases in $x$ and $y$ becomes
$x\cdot((\tau+i\lambda)y)/2$. The linear map on $y$ has determinant
$(\tau^2+\lambda^2)/4\asymp L^2$. The $L^2$ operator norm is therefore
$O(L^{-1})$ by Plancherel. The factor $\rho(|x-y|)$ costs only the
$L^1$ norm of its two-dimensional Fourier transform, since each
character of $x-y$ gives separate modulations. Squaring, integrating
in $\tau$ over length $O(H)$ and using Plancherel in $\lambda$
gives the desired result. These estimates follow first for smooth data
and then by approximation, with \eqnlink{7.4:H3.1} also defined by direct integration
for the bounded integrable inputs here.

\paragraph{A sequence without power decay.}
If \eqnlink{7.4:H3.2} fails there are choices with $L\to\infty$ such that
\[
 L^{-2}\le |E|\le1,\qquad
 L\int_{\Omega\times I'} |F|^4\,dZ\gtrsim_* |E| . \tag{H3.4}\label{eq:7.4:H3.4}
\]
We write $A\lesssim_*B$ for $A\le L^{o(1)}B$ along this sequence
and use $\gtrsim_*$ for the reverse. To obtain the sequence let $c$
decrease to zero through reciprocals of integers and require a violation
with constant tending to infinity. Bounded $L$ cannot occur indefinitely
by the last estimate in \eqnlink{7.4:H3.3}, which also holds at $L=1$.
That estimate gives $O(|E|^2)$ and so suffices if $|E|<L^{-2}$.
Combining the first two bounds of \eqnlink{7.4:H3.3} now gives
$1\lesssim_* H/L$.

The analysis below will also rule out $K/L\le L^{-\eta_0}$ along
any subsequence with a fixed $\eta_0>0$. We first prepare the estimates
in the other case, namely
\[
 M=\frac{L}{\min(K,H)}\lesssim_*1 . \tag{H3.5}\label{eq:7.4:H3.5}
\]
In this case both frequencies are eventually in signed annuli, so
$\phi$ ranges in one quadrant.

\paragraph{Supremum bound for angular pieces.}
A smooth cutoff of width $b$ has derivatives of order $k$ bounded
by $C_k b^{-k}$. Our windows are cutoffs in $\gamma$ on arcs of
length $O(b)$, $0<b\le1$, allowing the whole circle at $b=1$ and
products with a fixed number of cutoffs on larger scales.
Let $a$ be a window times a function of $\theta$ bounded by one on
an arc $J$ and zero elsewhere. We may also include a cutoff in
$\phi$ at scale at least $b$. Under \eqnlink{7.4:H3.5},
\[
 \|T[a]f\|_\infty\lesssim M^C |J|\|f\|_\infty . \tag{H3.6}\label{eq:7.4:H3.6}
\]
Indeed for fixed $\theta$ the multiplier in $(\tau,\lambda)/L$
lies in a bounded number of sectors of angular width $O(b)$ and
radius comparable to one. In axes parallel and orthogonal to the
central direction write these coordinates as $(t,bv)$ with $t\asymp1$,
$|v|\lesssim1$, using finitely many sectors if needed.
The angle relative to the axis is $\arctan(bv/t)$, whose positive
order derivatives in $t,v$ cost $O_k(b)$. Thus all rescaled symbol
derivatives of any fixed order are bounded by a fixed power of $M$
from differentiating the frequency cutoffs. Four integrations by parts
in the larger dual coordinate give an integrable majorant and kernel
$L^1$ norm $O(M^C)$, unchanged upon undoing the scaling.
Inverting \eqnlink{7.4:H3.1} evaluates this kernel at
$(q-|x-y|^2/4,u+\omega(x,y)-v)$, where $v$ now denotes the central
input coordinate. For fixed $\theta$ first integrate in $v$ and
then in $|x-y|^2/4$, bounding $\rho$ by its supremum.
The remaining integral has length $|J|$.

\paragraph{A sum of squared norms.}
Fix $L^{-0.46}\le d\le1$, using $d$ here for an angular scale.
Consider at most $L^3$ symbols $a_i$, with
$|\partial_\theta^k a_i|\le C_kd^{-k}$ for all $k\ge0$. At each
$\phi$ suppose their supports in $\theta$ have bounded overlap after
enlargement by $C_0d$, with $C_0$ sufficiently large depending on
$\operatorname{supp}\rho$. Then
\[
 \sum_i\|T[a_i]f\|_2^2\lesssim HL^{-2}\|f\|_2^2. \tag{H3.7}\label{eq:7.4:H3.7}
\]
Fix $\lambda,\tau$ and remove the pure phases as before. Let
$B_0y=(\tau+i\lambda)y/2$ and tile the $y$ plane by squares $Q$
of side $d$ centred at $y_Q$. For the input on $Q$ restrict the
output Fourier variable $\zeta$ to
$|\zeta-B_0 y_Q|\le C Ld$. Indeed outside this disc
$|\zeta-B_0y|\ge Ld$ for $y\in Q$ if $C$ is large. Integrations by
parts against $e^{ix\cdot(B_0y-\zeta)}$ give for the discarded kernel,
even after combining the squares since they partition $y$,
\[
 C_N (1+d|\zeta-B_0y|)^{-N}\mathbf1_{\{|\zeta-B_0y|\ge Ld\}}.
\]
We used that on the support of $\rho$ the angular derivatives in the
spatial variables cost $O(d^{-1})$ per differentiation and the
$x$-support has bounded area for fixed $y$. Integration in either
variable gives at most $C_N d^{-2}(1+Ld^2)^{2-N}$ by change of
variables. Thus Cauchy--Schwarz with the absolute kernel gives a
negligible $L^2$ norm, smaller than any prescribed negative power
of $L$ by $Ld^2\ge L^{0.08}$, even after summing in $i$.

On each square extend the amplitude
$\rho(|x-y|)a_i(\theta,\phi)$ by a smooth cutoff to a double square
and expand periodically in $(y-y_Q)/d$ on a triple square.
The coefficients $c_{i,k}(x)$ for $k\in\mathbb Z^2$ obey
\[
 \left(\sum_i|c_{i,k}(x)|^2\right)^{1/2}
 \lesssim_N(1+|k|)^{-N}.
\]
Indeed integration by parts gives this decay individually. For fixed
$x$, all contributing directions of $y-x$ differ by $O_\rho(d)$
since $|x-y|$ is bounded below, so only boundedly many $i$ occur.
At fixed $k$ the integral remaining after extracting $c_{i,k}(x)$
is common to all $i$ and is a rescaled Fourier transform of the
modulated input restricted to $Q$. Plancherel gives operator norm
$O(L^{-1})$. Summing the coefficient bounds over $k$ proves the
vector-valued estimate on this square before the Fourier restriction
to the disc, hence also afterwards by orthogonal projection.
The discs overlap boundedly since their centres form a rotated grid
of spacing comparable to $Ld$. Plancherel therefore allows summing
the squares of the estimates over $Q$. Integration in $\lambda,\tau$
as for \eqnlink{7.4:H3.3} proves \eqnlink{7.4:H3.7}.

\par\Needspace{93pt}\pdfbookmark[2]{Two angular coordinates on a four-dimensional cone}{hcone}
\subsection*{Two angular coordinates on a four-dimensional cone}

Set $h=L^{-9/20}$ and $R=L^{1/100}$. We work inside a window
$|\gamma-\gamma_0|\le Cb$ with $h\le b\le1$ and $Cb<1/10$,
or in the initial full circle with $b=1$. At a point $Z_0=(x_0,u_0,q_0)$
near $\Omega\times I'$ let $r_0=2\sqrt{q_0}\asymp1$. The Fourier
variables dual to $(x,u,q)$ are denoted by $\Xi=(\zeta,\lambda,\tau)$.
First put
\[
 z=\frac{2\zeta-i\lambda x_0}{r_0L},\qquad
 w=\frac{\tau+i\lambda}{L}.
\]
The two real equations $e^{-i\gamma_0}z=\bar w$ describe a plane
on the cone $|z|=|w|$. We magnify the displacement from that plane.
Use
\[
 U=\frac{e^{-i\gamma_0}z+\bar w}{2},\qquad
 V=\frac{e^{-i\gamma_0}z-\bar w}{2b},\qquad
 (z',w')=(U+V,\overline U-\overline V). \tag{H4.1}\label{eq:7.4:H4.1}
\]
For the full circle use simply $(z',w')=(z,w)$. In both cases write
$(z',w')=B\Xi/L$ and set
\[
 s=LB^{-t}(Z-Z_0). \tag{H4.2}\label{eq:7.4:H4.2}
\]
The real linear map $B$ has $\|B\|\lesssim b^{-1}$ and
$\|B^{-1}\|\lesssim1$, as its inverse uses $U\pm bV$.

For model frequencies take $z=e^{i\theta}w$, with
$\theta,\phi,\lambda,\tau$ allowed by the symbol and cutoffs
of \eqnlink{7.4:H3.1}. Write $\theta'=\arg z'-\arg w'$ and
$\gamma'=\arg z'+\arg w'$. Inside a proper window,
\[
 |z'|=|w'|\asymp1,\qquad
 \theta'=\theta-\gamma_0,\qquad
 \gamma'=2\arctan\left(b^{-1}\tan\frac{\gamma-\gamma_0}{2}\right).
 \tag{H4.3}\label{eq:7.4:H4.3}
\]
In fact $e^{-i\gamma_0}z$ and $\bar w$ have equal moduli, with phase
difference $\gamma-\gamma_0$. Their mean $U$ has modulus
$|w||\cos((\gamma-\gamma_0)/2)|$ and argument
$(\theta-\gamma_0)/2$ modulo $\pi$. Their scaled half-difference
is $V=iU b^{-1}\tan((\gamma-\gamma_0)/2)$. Substitution proves the
formula modulo $2\pi$. In particular $d\gamma'/d\gamma\asymp b^{-1}$.
For the full circle the two angles are unchanged.

Use a grid of coarse cubes of side $R/(Lb)$ meeting
$\Omega\times I'$. Take $Z_0$ to be the centre of each such cube
in turn and keep this point fixed throughout that cube. In its $s$
coordinates retain all grid cubes of side $R$ meeting its image.
We may subdivide each again at side $T\le R$, retaining entire cubes
at the boundary. The inverse images of fixed dilations of these
cubes have bounded overlap at each chosen scale. Indeed in one grid
this follows by linearity and bounded overlap in $s$. Across grids
it follows because all these inverse images lie within a fixed
dilate of the coarse cube by $\|B\|\lesssim b^{-1}$.

\paragraph{Fourier localization.}
Let $\mathcal C(a)$ consist of the model frequencies $(z',w')$ just
defined. Let $T\le R$ be a fixed positive power of $L$, and let $W$
be a cutoff equal to one on a retained $T$-cube, supported in a fixed
dilation with derivatives bounded by $C_kT^{-k}$. Assume \eqnlink{7.4:H3.5}.
If $a$ is supported in the window and its angular derivatives of
order $k$ cost at most $C_k L^{0.46k}$, then the Fourier transform
in $s$ of $WT[a]f$ outside the $C T^{-1+1/100}$-neighbourhood of
$\mathcal C(a)$ is negligible in $L^1$ and $L^2$, even with any
fixed polynomial weight. Here negligible means $O_J(L^{-J})$
for every $J$. We give the details to keep the losses uniform
as $b$ decreases to $h$.

Write the phase of the inverse integral \eqnlink{7.4:H3.1} using the input
coordinate $(y,v)$ as
\[
 \Phi=\lambda(u+\omega(x,y)-v)+\tau(q-|x-y|^2/4).
\]
Since $|Z-Z_0|\lesssim R/(Lb)\le L^{-0.54}$ on the cutoff, first
discard the part of the $y$ integral where
$|q_0-|x_0-y|^2/4|>C L^{-1/2}$. There
$|\partial_{\tau/L}\Phi|\gtrsim L^{1/2}$ when $\rho$ is nonzero.
The amplitude costs at most $C_kL^{0.46k}$ under $k$ derivatives
in $\tau/L$, since the angle $\phi$ is smooth at unit distance
from zero and $L/H\lesssim_*1$. By linearity in $\tau$, integrating
by parts gains $O(L^{-0.04})$ per step. A fixed number of derivatives
in $s$ only costs a fixed power of $L$ because $x,y$ are bounded
on the support, with $v$ absent from $\nabla_s\Phi$. Thus the
discarded part and any fixed number of its derivatives have negligible
$L^2(ds)$ norm, using $\|f\|_1\le1$ and polynomial volumes in
$s,\lambda,\tau$. Plancherel and Cauchy--Schwarz with an integrable
inverse polynomial imply the asserted Fourier bounds on this part.

For the retained $y$ the gradient in $Z$ is
\[
 \nabla_Z\Phi=\big((\tau(y-x)+i\lambda y)/2,\lambda,\tau\big).
\]
The first normalized coordinate of this vector before \eqnlink{7.4:H4.1} is
\[
 \frac{|y-x|}{r_0}e^{i\theta}w+\frac{i\lambda(x-x_0)}{r_0L}.
\]
It differs from $e^{i\theta}w$ by $O(L^{-1/2})$. Hence
$\nabla_s\Phi=B\nabla_Z\Phi/L$ is within
$O(L^{-1/2}/b)=O(L^{-0.05})$ of $\mathcal C(a)$.
The Hessian in $s$ is $O((Lb^2)^{-1})=O(L^{-0.1})$ and higher
derivatives vanish. The spatial derivatives of the amplitude in
$s$ cost $O(T^{-1})$ each, since $L^{0.46}/(Lb)\le L^{-0.09}$.
At a Fourier variable $\xi$ at distance
$d_1\ge C T^{-1+1/100}$ from the model set,
$|\nabla_s\Phi-\xi|\ge d_1/2$. Integrate by parts with
$(\nabla_s\Phi-\xi)\cdot\nabla_s/(i|\nabla_s\Phi-\xi|^2)$
on $e^{i(\Phi-s\cdot\xi)}$. Each integration contributes a factor
bounded up to constants by
\[
 (Td_1)^{-1}+L^{-0.1}d_1^{-2}\lesssim T^{-1/100}.
\]
Indeed the derivatives of order $k$ of the vector coefficient are
$O_k(d_1^{-1}(L^{-0.1}/d_1)^k)$ by the Hessian bound. The factor
also has decay $O(T^{-1/100}(1+|\xi|)^{-1})$ since the model set
is bounded. As $T$ is a fixed positive power of $L$, iterating now
beats every polynomial loss and proves the localization. All later
uses involve polynomially many cubes and indices, so these errors
remain negligible even relative to \eqnlink{7.4:H3.4}.

\paragraph{Local energy on an $R$-cube.}
For a product cutoff as in \eqnlink{7.4:H3.6} satisfying the localization hypotheses,
one has
\[
 \int |WT[a]f|^2\,ds\lesssim R^{4-1/4} \qquad(T=R). \tag{H4.4}\label{eq:7.4:H4.4}
\]
Partition $\theta'$ smoothly at width $R^{-1/3}$, which by \eqnlink{7.4:H4.3}
amounts to the same partition in $\theta$ up to a rotation. Each
term is bounded by $L^{o(1)} R^{-1/3}$ by \eqnlink{7.4:H3.6}. On the model
set both $|z'|$ and $|w'|$ stay bounded below, so the frequency
neighbourhoods of these pieces have bounded overlap by
$R^{-1+1/100}\ll R^{-1/3}$. By the localization and Plancherel
the squared norm is bounded by the sum of the individual squared
norms times a constant, up to negligible error. This gives
$L^{o(1)} R^{1/3} R^4 R^{-2/3}\lesssim R^{4-1/4}$.

\paragraph{Sections away from tangency.}
Take $\delta$ a fixed negative power of $L$, $T=\delta^{-10}\le R$,
and $G=WT[a]f$ with $a$ the window cutoff. Let $P$ cut frequencies
to a fixed annulus and a slab $|\ell\cdot(z',w')|\le C\delta$ with
unit normal $\ell=(\ell_z,\ell_w)$. Use a smooth annular multiplier
times a smooth one-dimensional cutoff of scale $\delta$ in the
normal coordinate. Each has bounded convolution norm by rescaling
in the relevant variables. We claim in the $s$ variables that
\[
 \big||\ell_z|-|\ell_w|\big|\ge c\delta^{1/50}
 \ \Longrightarrow\
 \|PG\|_4^4\lesssim_* \delta^{1/4}\|G\|_2^2+O_J(L^{-J})
 \quad\text{for every }J . \tag{H4.5}\label{eq:7.4:H4.5}
\]
First restrict $\widehat G$ to the neighbourhood in the localization
estimate using a smooth multiplier between zero and one supported
in the doubled neighbourhood and one on the original. This changes
the function negligibly in $L^2$ and $L^\infty$, including after
any uniformly bounded Fourier multiplier, directly by the $L^2$
and $L^1$ tail bounds. In particular we need no spatial kernel
bound for this auxiliary multiplier.

Independently rotate $z',w'$ so that the normal components are
$(a_1,0)$ and $(b_1,0)$ with $a_1,b_1\ge0$. Use orthogonal coordinates
$u_1=a_1z'_1+b_1w'_1$ and $v_1=-b_1z'_1+a_1w'_1$.
On the truncated support we have
\[
 |u_1|\lesssim\delta,\qquad
 |(b_1^2-a_1^2)v_1^2+(z'_2)^2-(w'_2)^2|\lesssim\delta .
\]
Indeed $||z'|^2-|w'|^2|\lesssim T^{-1+1/100}$ there and every
omitted term has a factor $u_1$. Put
$v_2=\sqrt{|b_1^2-a_1^2|}\,v_1$. The inverse stretch is
$O(\delta^{-1/100})$ by the hypothesis. Smoothly separate dyadic
ranges $|(v_2,z'_2,w'_2)|\asymp A$. They satisfy
$c'\delta^{1/100}\le A\le C'$ since the original frequency
has length comparable to one and $|u_1|\lesssim\delta$.
After permutation and sign of the quadratic form we have
$||\xi'|^2-\xi_3^2|\lesssim\delta$ in these three coordinates.
Thus division by $A$ puts them within $O(\delta/A^2)$ of the
ordinary cone on a fixed annulus, by factoring the difference
of squares.

Write $G_A$ for this part of $PG$ with the auxiliary restriction.
At each value of the physical coordinate dual to $u_1$, the Fourier
support in the other three coordinates is contained in the projection
of the full support. Use the three-dimensional cone inequality on
these slices at thickness $C\delta/A^2$ and integrate. Returning to
the initial coordinates gives
\[
 \|G_A\|_4^4\lesssim_\epsilon
 \delta^{-\epsilon}\int
 \left(\sum_j |P_{A,j}G_A|^2\right)^2 ds ,
\]
where $P_{A,j}$ are the plate cutoffs in the three coordinates.
The linear Jacobians occur on both sides and cancel.
There are $O(A/\sqrt\delta)\lesssim\delta^{-1/2}$ plates.
They have bounded kernel norms, as do the smooth dyadic cutoffs
in $A$, which are rescaled annular multipliers in three coordinates.

In the original variables each such plate intersected with the slab
is within $O(\delta^{1/2-1/100})$ of a line through the origin.
Indeed before the inverse stretch the transverse size is
$O(\sqrt\delta)$ and $|u_1|\lesssim\delta$. On a fixed annulus,
model points within $O(T^{-1+1/100})$ of this intersection have
directions in two caps of radius $O(\delta^{1/2-1/100})$.
By \eqnlink{7.4:H4.3}, the corresponding $\theta$ values are confined to
boundedly many arcs of this width, since both components have
modulus bounded below. Insert smooth cutoffs to slightly larger
arcs in \eqnlink{7.4:H3.1}, equal to one for all these angles with a margin
of the same order. Their derivatives satisfy the localization
hypotheses because $\delta^{-10}\le L^{1/100}$.
The complementary integral contributes negligibly on the plate
by Fourier localization. We may remove the auxiliary restriction
on the retained integral, again by localization. Applying \eqnlink{7.4:H3.6}
and the kernel bounds to that integral now gives
\[
 \|P_{A,j}G_A\|_\infty\lesssim_* \delta^{1/2-1/100}.
\]
Thus one copy of the sum of squares is bounded by
$L^{o(1)}\delta^{-1/2+1-2/100}$. The integral of the other is
$O(\|G_A\|_2^2)$ by bounded overlap and Plancherel. Taking
$\epsilon=1/8$ leaves an exponent strictly greater than $1/4$.
Since $\|G_A\|_2\lesssim\|G\|_2$ and there are $O(\log(2/\delta))$
values of $A$, the triangle inequality gives \eqnlink{7.4:H4.5}.

\paragraph{Eliminating small central frequencies.}
Suppose $K/L\le L^{-\eta_0}$ along a subsequence for some fixed
$\eta_0>0$. Then $H=L$. Use the full circle with
$\delta=L^{-\min(\eta_0/2,1/2000)}$, so $T=\delta^{-10}\le R$.
The localization argument still works for $a=1$ or pure
$\theta$ cutoffs, since its only frequency differentiations are
in $\tau/L$. For these same cutoffs \eqnlink{7.4:H3.6} holds without the
factor $M^C$, by the separate scalar kernels in $\lambda,\tau$.
These are exactly the estimates needed in the proof of \eqnlink{7.4:H4.5}.
On each $T$-cube the model neighbourhood now satisfies
$|\operatorname{Im}w|\lesssim K/L+T^{-1+1/100}=o(\delta)$.
Choose the slab cutoff with normal along this axis and equal to
one on the neighbourhood, also taking the annulus wide enough.
The normal has $|\ell_z|=0$, $|\ell_w|=1$. The difference
$G-PG$ is negligible. Applying \eqnlink{7.4:H4.5}, restoring the Jacobian on
each cube and summing by bounded overlap gives
\[
 \int_{\Omega\times I'} |F|^4\,dZ
 \lesssim_* \delta^{1/4}\|F\|_2^2+O_J(L^{-J})
 \lesssim_* \delta^{1/4}L^{-1}|E|.
\]
This contradicts \eqnlink{7.4:H3.4}. We may therefore assume \eqnlink{7.4:H3.5} from now on.

\par\Needspace{93pt}\pdfbookmark[2]{Concentration in angular intervals}{hiter}
\subsection*{Concentration in angular intervals}

We continue with the sequence in \eqnlink{7.4:H3.4}--\eqnlink{7.4:H3.5}.
The two ways in which the directions of a cone of signature $(2,2)$
can lie in a tangent hyperplane play different roles here.
A short interval in $\theta$ already gives pointwise smallness by
\eqnlink{7.4:H3.6}. A short interval in $\gamma$ will instead allow us to rescale
again. We show that this second alternative must carry a substantial
fourth moment even at width $h$.

Choose a large fixed integer $N_0$. With $h=L^{-9/20}$ and
$R=L^{1/100}$, use
\[
 g=h^{1/N_0},\qquad \delta=g^{100},\qquad
 T=\delta^{-10},\qquad u_*=\delta^{30}. \tag{H5.1}\label{eq:7.4:H5.1}
\]
Starting from the constant angular function one, successively multiply
by smooth partitions of unity in $\gamma$ at widths $g^j$ for
$1\le j\le N_0$. At each width use equally spaced centres with
spacing comparable to that width. Take nonnegative cutoffs with the
corresponding derivative bounds and keep each nonzero product
separately. Write $F_a=T[a]f$ for the image of $f$ with cutoff $a$.
For the final family we will prove
\[
 \sum_a\int_{\Omega\times I'}|F_a|^4\,dZ\gtrsim_* L^{-1}|E|,
 \qquad
 \sum_a\int_{\mathbb R^4}|F_a|^2\,dZ\lesssim L^{-1}|E| .
 \tag{H5.2}\label{eq:7.4:H5.2}
\]
All constants may depend on the fixed number of generations. In
particular, a given interval of length $g^j$ meets at most $C^{N_0}$
supports at generation $j$, by counting the possible factors at
each of the coarser widths.

\paragraph{Additional partitions for one step.}
Fix a parent at width $b=g^j$, $0\le j<N_0$. We first split it into
its children of width $bg$. To analyse this step, multiply every
child by the same two partitions at spacings $b\delta^8$ in $\gamma$
and $\delta^8$ in $\theta$. Let $F_i$ denote the resulting summands
of $F_{\rm par}$. There are $O(\delta^{-16})$ such summands for a
single parent, since any fine $\gamma$ interval meets only a bounded
number of children.
By increasing $N_0$ we have, for sufficiently large $L$,
\[
 T<R/100,\qquad R^{-1+1/100}=o(\delta^8),\qquad
 b\delta^8\ge L^{-0.46}.
\]
Indeed $\delta^{-1}=L^{45/N_0}$ and $b\ge L^{-9/20}$.
At fixed $\phi$, translation by $2\phi$ takes $\theta$ to $\gamma$,
so the overlap of all the fine cutoffs at this generation, across
all parents, is bounded even after thickening in $\theta$ by a fixed
multiple of $L^{-0.46}$. There are at most
$C_{N_0}h^{-1}\delta^{-16}\le L^3$ of them. Thus \eqnlink{7.4:H3.7} applies to
the entire generation of fine cutoffs, and also to the parent or
child family alone.

Use the coordinates \eqnlink{7.4:H4.1}--\eqnlink{7.4:H4.3} associated with the parent.
For each nonempty fine piece choose one of its model directions
$n_i=(z',w')/|w'|\in S^1\times S^1$. The diameter of the set of
directions in that piece is $O(\delta^8)$.
Indeed the two angular coordinates $\theta',\gamma'$ each vary by
$O(\delta^8)$ by \eqnlink{7.4:H4.3}, and there is no ambiguity between antipodal
lifts. In the original variables $\gamma-\theta=2\phi$ with $\phi$
confined to a single quadrant, and the change to the new angles is
continuous on the window.

\paragraph{An estimate for four pieces.}
In the $s$ coordinates let $B$ be a cube of side $R$, let $W$ equal
one on $3B$ and vanish outside $4B$ with derivatives at scale $R$,
and put $e_i=\int|WF_i|^2\,ds$. Suppose that
$|\det(n_{i_1},n_{i_2},n_{i_3},n_{i_4})|\ge\delta^4$.
For any four displacements of length at most $20T$ we have
\[
 \int_B\prod_{\ell=1}^4 |F_{i_\ell}(s+v_\ell)|^{2/3}\,ds
 \lesssim \delta^{-C}R^{-4/3+1/16}
             \prod_{\ell=1}^4 e_{i_\ell}^{1/3}
             +O_J(L^{-J}) .
 \tag{H5.3}\label{eq:7.4:H5.3}
\]
In this estimate and below an arbitrary $J$ is allowed. To prove
the bound, use $WF_i$ in place of $F_i$, which leaves all translated
values in the integral unchanged. By the localization at scale $R$
we can discard the Fourier data outside distance $CR^{-1+1/100}$
of the model. The induced errors are negligible in supremum norm,
also under translation, and the remaining factors have at most
polynomial size by \eqnlink{7.4:H3.6}.

The cone is a smooth graph near each direction throughout the fixed
radial range. The unit normal is obtained from the direction by
reflecting the second pair of coordinates and dividing by $\sqrt2$.
Use the normal at $n_i$ as vertical axis, denoted by $N_i$, and let
$\Sigma_i(\xi')$ parametrize the graph over its orthogonal complement.
Explicitly, writing $n_i=(z_i,w_i)$, express a frequency as
\[
 t\,n_i/\sqrt2+\alpha(iz_i,0)+\beta(0,iw_i)+v N_i,\qquad
 N_i=(z_i,-w_i)/\sqrt2 .
\]
The two squared lengths agree precisely when
$2tv=\beta^2-\alpha^2$. Here $t$ is comparable to one on the
relevant support. This gives a graph with derivatives uniformly
bounded on a fixed enlargement.
Vertical projection changes the directions of the retained frequencies
by $O(R^{-1+1/100})$. Consequently the determinant of any four graph
normals on the projected supports has magnitude at least $c\delta^4$,
by multilinearity and the bound $O(\delta^8)$ on angular variation.

Translate the origin to the centre of $B$ and incorporate $v_\ell$
in the Fourier phases. These operations preserve the modulus of the
data. For one factor divide the vertical offset into
$O(R^{1/100})$ strips of width $1/R$. Write a frequency in strip $k$
as $\Sigma_i(\xi')+(k/R+t)N_i$, $0\le t<1/R$, and denote its
Fourier data by $D_{i,k}(\xi',t)$, including the inversion constant.
Expansion of the exponential in $t$ gives, up to a modulation, the
sum over $m\ge0$ of
\[
 \frac{(is\cdot N_i/R)^m}{m!}\,\mathcal E_i u_{i,k,m}(s),
 \qquad
 u_{i,k,m}(\xi')=\int_0^{1/R}(Rt)^mD_{i,k}(\xi',t)\,dt .
\]
Cauchy--Schwarz gives $\|u_{i,k,m}\|_2\le R^{-1/2}\|D_{i,k}\|_2$.
Since $|s|\lesssim R$ on the translated cube, the factorials remain
summable after taking the power $2/3$. Subadditivity at that power,
\eqnlink{7.4:H2.1} with $\epsilon=1/100$, $D=C\delta^{-4}$, and the bound
\[
 \sum_k\|D_{i,k}\|_2^{2/3}
 \lesssim R^{2/300}\left(\sum_k\|D_{i,k}\|_2^2\right)^{1/3}
 \lesssim R^{2/300}e_i^{1/3}
\]
now give \eqnlink{7.4:H5.3}. The power of $R$ before rounding up is
$-4/3+1/100+8/300$.

\paragraph{Where four independent directions occur.}
Tile by cubes $Q$ of side $T$, retaining those meeting $B$.
Call a piece active on $Q$ when $\sup_{2Q}|F_i|>u_*$.
Consider first cubes admitting an active quadruple as in \eqnlink{7.4:H5.3}.
We estimate the volume inside $B$ of their union, denoted by $V_B$.
The localized functions $WF_i$ have first derivatives bounded by
$L^{o(1)}$. Indeed up to negligible tails, including differentiated
tails, they have frequency support in a fixed ball. Reproducing by
a smooth multiplier equal to one there, the differentiated kernel
has bounded $L^1$ norm, and \eqnlink{7.4:H3.6} bounds the supremum of the input.
Thus each active piece exceeds $u_*/2$ in modulus on a ball in $3Q$
of radius at least $L^{-o(1)}u_*$. Here $3Q\subset 3B$.

For a fixed quadruple choose the displacements independently,
uniformly on the ball of radius $20T$. For every $s\in Q\cap B$
each of the four small balls is reachable from $s$ within this radius.
The expected integrand in \eqnlink{7.4:H5.3} is therefore at least
$L^{-o(1)}(u_*/T)^{16}u_*^{8/3}$ on that part of $B$.
Integrate first for each quadruple, then sum the upper bounds.
The reciprocal of the displayed factor costs $L^{o(1)}\delta^{-720}$,
and the count of quadruples is $O(\delta^{-64})$. Since each product
of four energies to the power $1/3$ is at most
$(\max_i e_i)^{1/3}\sum_i e_i$, \eqnlink{7.4:H4.4} gives
\[
 V_B\lesssim_* \delta^{-C}R^{-1/48}\sum_i e_i+O_J(L^{-J}),
 \qquad
 -\frac43+\frac1{16}+\frac{4-1/4}{3}=-\frac1{48}.
 \tag{H5.4}\label{eq:7.4:H5.4}
\]
The exponent $C$ only involves the fixed restriction estimate and
the indicated counting and probability losses. In particular it
is independent of $N_0$. Fix $N_0$ large enough that
$\delta^{-C}\le R^{1/96}$ in addition to the earlier requirements.
To return to $Z$ coordinates, multiply each bound by the absolute
Jacobian of the inverse change of coordinates, which is constant on
that chart. The energies then integrate in $Z$. By bounded overlap
of the enlarged cubes for a fixed parent and \eqnlink{7.4:H3.7} summed over
parents, the total exceptional volume with parent multiplicity is
$\lesssim_* R^{-1/96}L^{-1}|E|$. The negligible errors remain so
under these summations because the numbers of terms and Jacobians
are polynomially bounded and $|E|\ge L^{-2}$.

\paragraph{Cubes without such a quadruple.}
The active directions lie within $\delta$ of a linear hyperplane.
Indeed start with the zero space and at each step adjoin an active
direction at distance greater than $\delta$ from the current span,
if one exists. Four steps would give a determinant greater than
$\delta^4$ by orthogonalization. Enlarge the final span to a
hyperplane, and write $\ell=(\ell_z,\ell_w)$ for a unit normal.
If there are no active indices, $|F_{\rm par}|\lesssim\delta^{14}$
on $Q$ by direct summation.

Suppose first that $\big||\ell_z|-|\ell_w|\big|\ge c\delta^{1/50}$.
Use a smooth cutoff $W_Q$ equal to one on $Q$ and supported in $2Q$.
For $P$ as in \eqnlink{7.4:H4.5} choose the constant in its slab large enough that
it is the identity on the localized supports for all active indices.
This is possible since the angular error is $O(\delta^8)$ and the
frequency thickening is $O(T^{-1+1/100})=o(\delta)$. The inactive
terms multiplied by $W_Q$ have sum bounded by
$C\delta^{-16}u_*=C\delta^{14}$. Applying $I-P$ preserves this bound
up to a fixed factor by the uniform kernel estimate. For the active
terms the error is negligible by Fourier localization. Thus, on $Q$
where $|F_{\rm par}|>g$, its modulus is bounded by
$2|P(W_QF_{\rm par})|$ for large $L$. By \eqnlink{7.4:H4.5} the fourth moment
there is $\lesssim_* \delta^{1/4}\|W_Q F_{\rm par}\|_2^2$ up to
negligible errors. After changing variables and summing as for
\eqnlink{7.4:H5.4}, this costs at most $L^{-1+o(1)}\delta^{1/4}|E|$.

In the other case both normal components have lengths bounded below,
differing by $O(g^2)$. Write their arguments as $\alpha_1,\alpha_2$.
Dividing the slab condition by the common radius and the first
component length yields, throughout the active model sets,
\[
 |\cos(\arg z'-\alpha_1)+\cos(\arg w'-\alpha_2)|\lesssim g^2 .
\]
The left side equals twice the absolute product of the cosines of
$(\gamma'-\alpha_1-\alpha_2)/2$ and
$(\theta'-\alpha_1+\alpha_2)/2$. At least one factor has modulus
$O(g)$. Its zeros are simple, so by \eqnlink{7.4:H4.3} the active parameters lie
in the union of a $\theta$ interval of length $O(g)$ and a $\gamma$
interval of length $O(bg)$ within this parent, allowing a bounded
number of arcs at the angular cut.

Select every child meeting the indicated $\gamma$ interval, with a
margin of $O(b\delta^8)$, and retain each selected child in full.
There are boundedly many. For the other children sum all pieces
whose fine $\theta$ intervals meet the short $\theta$ interval, with
margin $O(\delta^8)$. That sum is the parent with a short $\theta$
cutoff minus the selected children with the same cutoff, since the
fine $\gamma$ partitions sum to one. Its modulus is $\lesssim_* g$
by \eqnlink{7.4:H3.6}. Every term still unaccounted for is inactive and together
these cost $O(\delta^{14})$. This proves on $Q$ that
\[
 |F_{\rm par}|\le C\max_{\text{children }a}|F_a|+L^{o(1)}g .
 \tag{H5.5}\label{eq:7.4:H5.5}
\]

\paragraph{Iteration.}
Let $B_j$ be the sum of the fourth moments over $\Omega\times I'$
at generation $j$. For values of modulus at most $\sqrt g$ we can
use the squared norm estimate \eqnlink{7.4:H3.7}, at cost $O(gL^{-1}|E|)$.
For larger values the error in \eqnlink{7.4:H5.5} is less than half the modulus,
so the fourth power there is bounded by a constant times the sum of
the fourth powers of the children. On the exceptional cubes of
\eqnlink{7.4:H5.4} use the supremum bound \eqnlink{7.4:H3.6}, and on the remaining slab
case use the preceding fourth moment estimate. We obtain
\[
 B_j\le C B_{j+1}
     +L^{-1+o(1)}|E|\big(g+R^{-1/96}+\delta^{1/4}\big) .
\]
As $N_0$ is fixed, each of the three error factors decays by a fixed
power of $L$ even after iteration. The lower bound \eqnlink{7.4:H3.4} for $B_0$
proves the first assertion of \eqnlink{7.4:H5.2}. The second follows directly
from \eqnlink{7.4:H3.7}.

\par\Needspace{93pt}\pdfbookmark[2]{Selecting circles and directions}{hmarks}
\subsection*{Selecting circles and directions}

Write $S_2=\sum_a\|F_a\|_2^2$ for the global sum at the final width
and set $\lambda_*^2=\min(1,B_{N_0}/(2S_2))$.
By \eqnlink{7.4:H5.2}, $L^{-o(1)}\le\lambda_*\le1$.
Below this threshold the fourth moment is at most
$\lambda_*^2 S_2\le B_{N_0}/2$. On the rest,
$|F_a|^4\le L^{o(1)}|F_a|^2$ by \eqnlink{7.4:H3.6}.

Intersect $\Omega\times I'$ with a half-open grid of side $h$.
Pair each resulting piece with a final angular window $a$ to obtain
a cell $P$. Denote the centre of its original cube by $(x_P,u_P,q_P)$,
set $r_P=2\sqrt{q_P}$ and use $\gamma_a$ for the last window centre.
In the following integral $P$ denotes the spatial and time part of
the cell. Assign the mass
\[
 \nu_P=L\int_{P\cap\{|F_a|\ge\lambda_*\}} |F_a|^2\,dZ .
 \tag{H6.1}\label{eq:7.4:H6.1}
\]
Discard cells of zero mass. The threshold estimates and \eqnlink{7.4:H5.2}
now give $|E|\lesssim_*\sum_P\nu_P\lesssim |E|$.

Finally partition $\phi$ smoothly at spacing $h$ with centres $\phi_j$,
writing $F_a=\sum_j F_{aj}=\sum_j T_{aj}f$ for the resulting splitting.
For nonempty pieces $|\sin\phi_j|\gtrsim M^{-1}$, since
$|\lambda|\gtrsim L/M$, $|\tau+i\lambda|\asymp L$ and $h=o(1/M)$.
The identity $\theta=\gamma-2\phi$ forces $\theta$ to be within
$O(h)$ of $\theta_{aj}=\gamma_a-2\phi_j$ on this support. Inserting a
cutoff equal to one on this arc in \eqnlink{7.4:H3.6} gives
\[
 \|T_{aj}\|_{\infty\to\infty}\lesssim M^C h .
 \tag{H6.2}\label{eq:7.4:H6.2}
\]

\par\Needspace{95pt}\pdfbookmark[2]{Input localization and the incidence graph}{hgraph}
\subsection*{Input localization and the incidence graph}

We will bound the number of marked circles from above by counting input
cells that carry a significant part of $f$. Recording a frequency as
well as a spatial location in each input cell will allow us to travel
back from that cell to a circle.

\paragraph{The incidence relation.}
For a marked $P$ with window $a$ and a label $j$, let $Y(P,j)$ be
the half-open grid cube of side $h$ in
$\mathbb C\times\mathbb R\times\mathbb C$ containing the following triple.
\[
 y=x_P+r_P e^{i\theta_{aj}},\qquad v=u_P+\omega(x_P,y),\qquad
 p=(\cot\phi_j-i)(y-x_P).                                      \tag{H6.3}\label{eq:7.4:H6.3}
\]
Denote its centre by $(y_Y,v_Y,p_Y)$. Thus $|p_Y|$ lies between a
positive constant and $CM$. At a fixed angle $\phi=\phi_j$, the
unrounded position and covector recover the circle data by
\[
 x=y-p e^{i\phi}\sin\phi,\qquad
 u=v-\omega(x,y),\qquad r=|p\sin\phi|,\qquad
 \gamma=\arg(p\sin\phi)+3\phi\pmod{2\pi}.                     \tag{H6.4}\label{eq:7.4:H6.4}
\]
Indeed $(\cot\phi-i)^{-1}=e^{i\phi}\sin\phi$. In particular the
formula for $\gamma$ includes the sign of $\sin\phi$. These formulas
and their inverses have derivative bounds $CM^C$ on our parameter
ranges, since $r$ stays bounded away from zero and
$|\sin\phi|\gtrsim M^{-1}$. The change $r\leftrightarrow q=r^2/4$
also has bounded derivatives in both directions. Thus at fixed $Y,j$
all admissible $P$ have centres in a box of width $CM^Ch$ in each of
the five parameters. This allows at most $CM^{C'}$ choices of $P$
by the grid spacing and the bounded multiplicity of the final windows.

\paragraph{Data attached to an input cell.}
Let $\zeta_Y(y,v)$ be a smooth bump supported in a box of width
$C_0h$ about $(y_Y,v_Y)$ and equal to one on the concentric half box.
Use a common bump at each position, independently of $p_Y$.
Apply to $\zeta_Y f$ a multiplier with symbol
\[
 \widetilde\chi(\lambda/K)
 \vartheta\left(\frac{2\xi-\lambda(iy_Y+p_Y)}{\Lambda K h}\right),
 \qquad \Lambda=C_1M^3 .                                      \tag{H6.5}\label{eq:7.4:H6.5}
\]
Here $\xi$ is dual to $y$ and $\lambda$ to $v$.
Choose $\widetilde\chi$ smooth, equal to one on the support of
$\chi$ in \eqnlink{7.4:H3.1}, supported in a fixed enlargement away from zero.
Take $\vartheta$ smooth, one on the unit disc and supported in the
disc of radius two. Choose $C_0$ sufficiently large and then $C_1$
sufficiently large depending on $C_0$. Call the result $f_Y$ and put
$m_Y=\|f_Y\|_2^2$. We have
\[
 \sum_Y m_Y\lesssim M^C |E|,\qquad
 \|f_Y\|_1+\|f_Y\|_\infty\lesssim 1,\qquad
 \|f_Y\|_\infty^2\lesssim M^C L^3h^2m_Y .                      \tag{H6.6}\label{eq:7.4:H6.6}
\]
In fact the two displayed symbol arguments in \eqnlink{7.4:H6.5} give an invertible
linear transformation. The $L^1$ norm of the convolution kernel thus
equals that for a fixed smooth compactly supported symbol, giving the
middle bound since $\|f\|_1,\|f\|_\infty\le1$. For fixed position and
frequency, admissible $p_Y$ lie in a disc of radius $C\Lambda h$, which
contains $O(\Lambda^2)$ grid points. By Plancherel this bounds the sum
of $m_Y$ at that position by $C\Lambda^2\|\zeta_Y f\|_2^2$. The
spatial cutoffs at distinct positions overlap boundedly. Finally
the Fourier support has volume $O(\Lambda^2 K^3 h^2)$, so the last
bound follows by Cauchy--Schwarz in the inversion formula.

\paragraph{Two estimates on edges.}
For $Z$ in the spatial and time cube of $P$ we claim
\[
 F_{aj}(Z)=T_{aj} f_{Y(P,j)}(Z)+O_J(L^{-J}) \quad(J>0).         \tag{H6.7}\label{eq:7.4:H6.7}
\]
For an arbitrary set of labels $\mathcal J$ at $P$ we also have,
over the entire space of $Z$,
\[
 L\left\|\sum_{j\in\mathcal J}T_{aj} f_{Y(P,j)}\right\|_2^2
 \lesssim M^C h\sum_{j\in\mathcal J}m_{Y(P,j)} .               \tag{H6.8}\label{eq:7.4:H6.8}
\]

To prove \eqnlink{7.4:H6.7}, set $Y=Y(P,j)$. In the physical kernel of $T_{aj}$
the coefficients of $\lambda,\tau$ in the phase are respectively
$u+\omega(x,y)-v$ and $q-|x-y|^2/4$. Where either exceeds $h$ in
absolute value, the kernel is bounded by
$C_N L^2(M^C/(Lh^2))^N$. Indeed in the variables
$(\lambda/K,\tau/H)$ the corresponding phase derivative has modulus
at least $Lh/M$, and each amplitude derivative costs at most
$CM^C/h$ by the angular cutoffs. Integrate by parts $N$ times.
As $Lh^2=L^{1/10}$ and $M=L^{o(1)}$, the bound decays faster than
any power of $L$. When both coefficients have modulus at most $h$,
$|y-x|=r_P+O(h)$ and $\arg(y-x)=\theta_{aj}+O(h)$ on the amplitude
support, so \eqnlink{7.4:H6.3} places $(y,v)$ where $\zeta_Y=1$.

It follows that we can replace $f$ by $\zeta_Y f$. We can also insert
a smooth horizontal cutoff supported in the triple of the horizontal
support box of $\zeta_Y$ and equal to one in its double, both on
$\zeta_Y f$ and on $f_Y$. For the latter the error is negligible by
the same physical kernel bound and $\|f_Y\|_1\lesssim 1$.
To compare the two truncated expressions, invert the horizontal
transform of $\zeta_Y f$ and use the complement of \eqnlink{7.4:H6.5}. At fixed
$\xi,\lambda,\tau$ the phase that depends on $y$ is
\[
 \Phi(y)=\xi\cdot y+\lambda\omega(x,y)-\tau|y-x|^2/4,\qquad
 2\nabla_y\Phi=2\xi-i\lambda x-\tau(y-x).
\]
Here $\nabla_y\omega(x,y)=-ix/2$. Consequently
\[
 \frac{2\nabla_y\Phi}{\lambda}
 =\frac{2\xi}{\lambda}-iy-(\cot\phi-i)(y-x).
\]
On the enlarged box, $iy+(\cot\phi-i)(y-x)$ differs from $iy_Y+p_Y$
by at most $C M^2 h$, since $|\phi-\phi_j|\lesssim h$ and
$|\sin\phi|\gtrsim M^{-1}$ throughout that angular interval.
Where the complementary symbol is nonzero and the central frequency
belongs to the original band, $|\nabla_y\Phi|\gtrsim\Lambda K h\gtrsim Lh$.
For $|\xi|$ larger than a sufficiently large multiple of $L$ one also
has $|\nabla_y\Phi|\gtrsim|\xi|$. Hence the gradient is bounded below
by $cLh(1+|\xi|/L)$.

The Hessian has size $O(L)$, higher derivatives vanish, and the smooth
amplitude in $y$ has derivatives of order $k$ bounded by $C_k h^{-k}$.
Thus the derivatives of order $k$ of $\nabla\Phi/|\nabla\Phi|^2$
are bounded by $C_k h^{-k}/(Lh(1+|\xi|/L))$, by the chain rule.
Using $\nabla\Phi\cdot\nabla_y/(i|\nabla\Phi|^2)$ on the exponential
and integrating by parts $N$ times bounds the $y$ integral by
$C_N(Lh^2)^{-N}(1+|\xi|/L)^{-N}$. The remaining frequency integrations
cost $O(L^4)$ for $N>2$ because $|\widehat{\zeta_Y f}|\lesssim1$.
These estimates also justify Fourier inversion by first truncating
in $\xi$ and then taking limits. This proves \eqnlink{7.4:H6.7}.

For \eqnlink{7.4:H6.8}, use Plancherel first in $(u,q)$. The angular supports in
$(\lambda,\tau)$ overlap boundedly as $j$ varies. For fixed $\lambda$
an individual label allows $\tau$ in an interval of length at most
$CM^2 Lh$, by $\tau=\lambda\cot\phi$. For each frequency pair the
horizontal operator has $L^2$ norm $O(L^{-1})$. Indeed the pure
quadratic phases are isometries, and the mixed phase alone gives
the stated norm by the scaled Fourier transform in \eqnlink{7.4:H3.1}.
The smooth amplitude in $y-x$ is supported on a bounded annular sector
of aperture $O(h)$. In coordinates along and perpendicular to its
central ray, dividing the transverse coordinate by $h$ gives a
uniformly smooth amplitude on a fixed bounded set. This follows
by differentiating the angle $\arctan(h v_2/v_1)$ in the rescaled
coordinates with $v_1$ bounded away from zero. Its Fourier transform
therefore has bounded $L^1$ norm, unchanged under rescaling.
Fourier inversion of the amplitude introduces only modulations.
Integrating the squared horizontal norm bound over the allowed $\tau$
and applying Plancherel in $\lambda$ to each input proves \eqnlink{7.4:H6.8}.

\paragraph{Pruning by edge weight.}
Join each $P$ to $Y(P,j)$ with an edge labelled $j$, allowing
parallel edges. We will obtain a nonempty subgraph with
$\gtrsim_* h^{-1}$ distinct labels at each vertex and with the
following upper bound for the number $n_P$ of its circle vertices.
\[
 n_P\lesssim_* L^3 h^2 |E| .                                 \tag{H6.9}\label{eq:7.4:H6.9}
\]
Choose $D=L^{o(1)}$ tending to infinity so that
\[
 |E|/D\le\sum_P\nu_P\le D|E|,\qquad
 \sum_Ym_Y\le D|E|,\qquad \lambda_*\ge D^{-1}.
\]
Enlarge $D$ within this class so the number of labels is at most
$D/h$, each label at $Y$ occurs at most $D$ times, and the constants
including powers of $M$ in \eqnlink{7.4:H6.2}, \eqnlink{7.4:H6.6} and \eqnlink{7.4:H6.8} are at most $D$.
Retain precisely the cells $Y$ with
$\|f_Y\|_\infty\ge D^{-6}$. Then \eqnlink{7.4:H6.6} gives
\[
 \#\{Y\text{ retained}\}\le D^{14} L^3 h^2 |E|,                \tag{H6.10}\label{eq:7.4:H6.10}
\]
since each such $m_Y$ is at least $D^{-13}L^{-3}h^{-2}$.

For any $P$, the rejected cells contribute at most
$(D/h)(Dh)D^{-6}=D^{-4}$ in absolute value when summing the main terms of \eqnlink{7.4:H6.7} over $j$.
We can delete up to $D^{-6}/h$ additional labels at $P$ at a cost at most
$(D^{-6}/h)(Dh)D=D^{-4}$. The sum of the negligible errors is
$o(D^{-1})$. On the set used to define $\nu_P$, the surviving sum
has modulus at least $|F_a|/2$. Integrate its square and use \eqnlink{7.4:H6.8}
to get, for every such choice of deletions,
\[
 \nu_P\le 4Dh\sum_{j\text{ surviving at }P}m_{Y(P,j)} .        \tag{H6.11}\label{eq:7.4:H6.11}
\]
The labels with $m_{Y(P,j)}<D^{-6}\nu_P$ contribute at most
$4D^{-4}\nu_P$ on the right. Thus more than $D^{-6}/h$ labels
at $P$ must lead to retained cells with $m_Y\ge D^{-6}\nu_P$,
since otherwise we could delete them all.

Give every edge meeting these last two requirements weight $\nu_P$,
and discard all other edges. Total edge weight is at least
$D^{-7}|E|/h$. Remove vertices of either kind whose current degree
is below $D^{-16}/h$, together with their incident edges, until
no such vertex remains. When removing a circle vertex each edge
costs $\nu_P$ and when removing an input vertex it costs at most
$D^6m_Y$. Consequently the entire weight lost is at most
\[
 \frac{D^{-16}}h\left(\sum_P\nu_P+D^6\sum_Ym_Y\right)
 \le (D^{-15}+D^{-9})|E|/h .
\]
This leaves some edges for large $L$. Every surviving vertex has at
least $D^{-17}/h$ distinct labels by the multiplicity bound. Summing
degrees gives $n_P D^{-16}/h\le (D^2/h)\#\{Y\text{ retained}\}$,
which proves \eqnlink{7.4:H6.9}.

\par\Needspace{95pt}\pdfbookmark[2]{Three changes of circle}{hthree}
\subsection*{Three changes of circle}

For a path $P,Y,P'$ denote the angles of its two labels by
$\phi,\phi'$. Put $s=\cot\phi$ and $t=\phi'-\phi$. With exact
incidences the transition between the two circles is
\[
 r'=r(\cos t+s\sin t),\qquad \gamma'=\gamma+3t,\qquad
 x'=x+d,\quad d=e^{i\gamma}(r e^{2it}-r'e^{it}),
\]
\[
 u'=u+\omega(x,d)+\tfrac12 rr'\sin t .                        \tag{H7.1}\label{eq:7.4:H7.1}
\]
Here angles can be lifted to the line. In fact \eqnlink{7.4:H6.4} gives
$r'/r=\sin\phi'/\sin\phi>0$ and the angle increment $3t$ since
both angles belong to the same quadrant. Subtracting $y-x'$ from
$y-x$ gives
$d=e^{i(\gamma-2\phi)}(r-r'e^{it})$, which equals the stated
expression by $e^{-2i\phi}(s+i)=s-i$. The last coordinate changes by
$-\omega(d,y)=\omega(x,d)+\omega(y-x',y-x)$, giving \eqnlink{7.4:H7.1}.
With rounded incidences these formulas hold to accuracy $O(M^Ch)$
by \eqnlink{7.4:H6.4}, since the two triples \eqnlink{7.4:H6.3} differ by $O(h)$.

To analyse all paths from a fixed starting vertex, translate that
vertex on the left to the origin of the group, rotate so its angle
is zero, and dilate so its radius is one. Apply these operations also
to all endpoints, adding the rotation to their angles and multiplying
their radii by the dilation factor. The group dilation with factor $b$ acts by $(x,u)\mapsto (bx,b^2u)$. Formula \eqnlink{7.4:H7.1} is unchanged because
the displacement and height increment act by right multiplication by
$(d,rr'\sin t/2)$. The coordinate changes and their inverses have
bounded derivatives on the sets in question, since the initial group
coordinate stays bounded and the radius stays comparable to one.

Starting at $(x,u,r,\gamma)=(0,0,1,0)$, perform \eqnlink{7.4:H7.1} successively
with three pairs $(s_j,t_j)$. Denote the resulting real coordinates by
\[
 \Psi=(\operatorname{Re}x,\operatorname{Im}x,u,r,\gamma),\qquad
 J=\det\frac{\partial\Psi}{\partial(s_2,s_3,t_1,t_2,t_3)} .
\]
We apply the formulas as polynomial and trigonometric expressions
even at parameters away from the actual paths.

\paragraph{A full-rank configuration.}
We verify $|J|=96$ at $s_1=s_2=s_3=1$ and
$t_1=t_2=t_3=\pi/2$. At these parameters the successive radii
$r_j$ are one. Holding $s_1$ fixed, we may use $r_2,r_3$ instead of
$s_2,s_3$ as the two radial variables, since their Jacobian is
triangular with diagonal $r_1\sin t_2,r_2\sin t_3$, both one here.
Writing $r_0=1$, the displacements and central coordinate are
\[
 d_j=e^{3i\sum_{k<j}t_k}(r_{j-1}e^{2it_j}-r_j e^{it_j}),\qquad
 u=\tfrac12\sum_j r_{j-1}r_j\sin t_j+\sum_{k<j}\omega(d_k,d_j).
\]
In order, $d_j=-1-i,-1+i,1+i$. Variation of $r_1$ changes the first
two displacements by $-i,i$ per unit and variation of $r_2$ changes
the last two by $-1,1$. Both variations leave their sum unchanged
to first order. Also
\[
 \partial_{r_2}u=1+\omega(-1,1+i)+\omega(-1+i,1)=2.
\]
Use the output $r=r_3$ to eliminate the $r_3$ column of the determinant
and then use $\partial_{r_2}u$ to eliminate the $r_2$ column.
The derivatives of $x$ with respect to the three angles are
$-5-2i,-5+2i,-1+2i$, respectively. Indeed the derivative acting on
$d_j$ at fixed radii gives $e^{3i\sum_{k<j}t_k}(1-2i)$, and the later
terms add $3i\sum_{k>j}d_k$. Dependence of $r_1$ on $t_1$ gives no
correction to $x$ by the cancellation just checked. As each angular
derivative of $\gamma$ is three, subtracting successive angular
columns gives horizontal differences $4i$ and $4$. Thus the absolute
determinant is $2\cdot 3\cdot 4^2$.

\paragraph{Small determinants.}
For $A\ge 2$ and $0<\eta<1$, we claim
\[
 \left|\{(s_j,t_j)_{j=1}^3: |s_j|\le A,\ |t_j|\le 2\pi,\quad
                    |J|\le\eta\}\right|\le C A^C\eta^c          \tag{H7.2}\label{eq:7.4:H7.2}
\]
for fixed $c>0$. By \eqnlink{7.4:H7.1} and the expression for $u$, $J$ is a
nonzero polynomial in the $s_j$ with trigonometric polynomial
coefficients in the $t_j$. In one ordinary variable of degree at most
$n\ge1$, if the modulus is at most $\eta$ on a set of length $a>0$
in $[-A,A]$, choose $n+1$ points there with pairwise spacing at
least $a/(4n+4)$. Each choice removes length at most $2a/(4n+4)$,
so there is room for the next. In the Lagrange interpolation formula
each denominator is at least $(a/(4n+4))^n$ in modulus and each
numerator has coefficients bounded by $C_n(1+A)^n$. Thus every
coefficient is bounded by $C_n(1+A)^n\eta/a^n$. For a trigonometric
variable of order $n$, retain at least a quarter of the set in an
interval of length $\pi$ and multiply by $e^{int}$ to obtain an
ordinary polynomial of degree at most $2n$ at points $e^{it}$.
Choose $2n+1$ separated angles as above. The chord lengths are at least $2/\pi$ times their angular separations,
so the same conclusion applies with degree $2n$ and $A$ replaced
by one.

In several variables choose a coefficient in the first variable
which is a nonzero function of the rest. On slices where this
coefficient exceeds $\sqrt\eta$ in modulus, the one-variable estimate
bounds the slice length by $C(1+A)\eta^{1/(2n')}$, where $n'\ge1$
bounds the ordinary degree after any conversion. By induction the
exceptional slices have parameter measure at most $CA^C\eta^{c'/2}$
for some $c'>0$ and cost at most $O(A)$ in length each. The induction
starts with a fixed nonzero constant, for which the estimate holds
by increasing $C$. Fubini gives \eqnlink{7.4:H7.2}.

\paragraph{The contradiction.}
Choose a surviving $P$. At every vertex fix a single incident edge
for each available label. Following these choices for six steps from
$P$ gives at least $L^{-o(1)}h^{-6}$ different sequences of labels.
Indeed every prefix determines the current vertex and has at least
$L^{-o(1)}h^{-1}$ continuations. Thicken each angular label to an
interval of length $ch$ about its mesh centre. For sufficiently small
fixed $c$ the resulting six-dimensional boxes have disjoint interiors.
The angles have a common lift in an interval of length less than
$\pi$, and $|\sin\phi|\gtrsim M^{-1}$ throughout, since $hM=o(1)$.
Apply $(\phi,\phi')\mapsto(\cot\phi,\phi'-\phi)$ separately to each
pair. This map is one-to-one there with absolute determinant
$|\sin\phi|^{-2}\ge1$. The resulting union $U$ has volume
$\gtrsim_*1$ in the box of \eqnlink{7.4:H7.2} with $A=O(1+M)$.

Each point of $\Psi(U)$ is within $CM^C h$ of a normalized final
circle vertex, modulo $2\pi$ in the angular coordinate. Indeed
varying the angle labels by $O(h)$ changes the parameters by
$O(M^2h)$, the individual rounding errors were bounded after
\eqnlink{7.4:H7.1}, and the derivatives in all three compositions are polynomially
bounded in $1+M$. Only boundedly many lifts occur. Thus \eqnlink{7.4:H6.9} yields
\[
 |\Psi(U)|\lesssim_* n_P h^5\lesssim_* L^3h^7|E|
 \lesssim_* L^{-3/20}.
\]

Conversely put $\eta=\min(1/2,(|U|/(2CA^C))^{1/c})$ in \eqnlink{7.4:H7.2}.
Then $\eta\gtrsim_*1$ and at least half the measure of $U$ remains
where $|J|\ge\eta$. Some slice at fixed $s_1$ has five-dimensional
measure at least $|U|/(4A)$ there. On this slice the first two
derivative norms of $\Psi$ on the whole box are bounded by some
$B\ge1$, $B\lesssim_*1$. At every retained point the least singular
value of the derivative is at least $\eta/B^4$ by the determinant
bound. Partition the box into cubes of side $c_0\eta/B^5$, clipped
at the boundary. Their number is $L^{o(1)}$, so one contains retained
measure $\gtrsim_*1$. For small absolute $c_0$, the derivative on
this convex cube differs from its value at one retained point by
at most $\eta/(2B^4)$. Integrating along each segment gives a lower
Lipschitz bound $\eta/(2B^4)$, hence injectivity. Change of variables
on the retained part gives $|\Psi(U)|\gtrsim_*1$, contradicting
the upper bound as $L\to\infty$. This rules out \eqnlink{7.4:H3.4} and proves
the local fourth-moment estimate \eqnlink{7.4:H3.2}.
\hfill$\square$

\par\Needspace{93pt}\pdfbookmark[2]{A maximal estimate on one interval}{hmax}
\subsection*{A maximal estimate on one interval}

For one choice of the two multipliers in \eqnlink{7.4:H3.1}, let
$Tf(X)=\sup_{q\in I}|F(X,q)|$. We claim that for $2<p<\infty$ there
is a $b_p>0$ such that
\[
 \|Tf\|_p\lesssim_p L^{-b_p}\|f\|_p. \tag{H8.1}\label{eq:7.4:H8.1}
\]
We use the gap between $I$ and the complement of $I'$ to pass to
the supremum. Choose a smooth compactly supported multiplier equal
to one on the possible support of $\tau/L$ and write $k$ for its
inverse Fourier transform. Convolution in $q$ by $Lk(Lq)$ reproduces
$F$. H\"older's inequality against the absolute kernel and rapid decay
give, for $a=2,4$ and every $N$,
\[
 |Tf(X)|^a\lesssim_N L\int_{I'}|F(X,q)|^a\,dq+
 L^{-N}\int_{\mathbb R}|F(X,q)|^a\,dq .
\]
Indeed the kernel for $q\in I$ is bounded by $CL$ everywhere and
by $C_N L^{-N}$ when the input variable lies outside $I'$.

By \eqnlink{7.4:H3.3}, $T$ is uniformly bounded on $L^2$ and $L^\infty$ since
$H\le L$. For $L=1$ the $L^2$ estimate also follows by averaging
translations on the compact radius interval of the cutoff, then using
the bounded $L^1$ norms of the projection kernels. On the unit box
$\Omega=[0,1)^3$ we obtain from \eqnlink{7.4:H3.2} and \eqnlink{7.4:H3.3}
\[
 \int_\Omega |Tf|^4\lesssim L^{-c}|E|
 \quad\text{if } |f|\le\mathbf1_E,\quad |E|\le1 .
\]
Here the error contributes at most $C_NL^{-N}|E|^2$.

\paragraph{Two thresholds.}
Suppose $|\operatorname{supp}f|\le1$. For each $t>0$ split $f$ at
absolute values $a_0t$ and $Rt$, where $0<a_0<1$ is small enough
for the first part to have maximal function at most $t/3$, and
$R=L^{c/8}$. Divide the middle part by $Rt$ and use the fourth moment.
Apply the $L^2$ bound to the last part. Thus
\[
 |\{X\in\Omega:Tf(X)>t\}|\lesssim
 L^{-c/2}|\{|f|>a_0t\}|+t^{-2}\int_{|f|>Rt}|f|^2 .
\]
Integration against $pt^{p-1}dt$ gives
\[
 \|Tf\|_{L^p(\Omega)}^p\lesssim_p
 (L^{-c/2}+L^{-c(p-2)/8})\|f\|_p^p .
\]
For the last term the inner integral runs from zero to $|f|/R$
and has exponent $p-3>-1$. Denote the resulting power saving in the
norm by $L^{-a_p}$, with $a_p>0$.

\paragraph{Summing spatial boxes.}
The operator is invariant under left translations. In the coordinates
$Y=(y,v)$ relative to the output point its kernel is given by
\[
 F(X,q)=\int f(XY)k_q(Y)\,dY,\qquad
 k_q(y,v)=\frac{\rho(|y|)}{4\pi}
 H\check\psi\big(H(q-|y|^2/4)\big)K\check\chi(-Kv).
\]
Here the checks denote inverse Fourier transforms in one variable.
This follows by inverting \eqnlink{7.4:H3.1} or by projecting the circle measure
in $u$ and $q$ directly. The horizontal support is bounded. For
$X\in\Omega$ only finitely many unit horizontal input squares are
needed, with number independent of $L$. In each square use central
intervals $[j,j+1)$, $j\in\mathbb Z$. For input in any one such box the
norm into $L^p(\Omega)$ is also at most $C_N L(1+|j|)^{-N}$ when
$|j|$ is large. Indeed $|v|\asymp |j|$ there, since the shear is
bounded, so rapid decay absorbs $K$ and H\"older bounds the integral on
a set of volume one. Taking the smaller bound, and using
$\min(A,B)\le A^{1-\theta}B^\theta$ with
$0<\theta<a_p/(1+a_p)$ and $N\theta>2$, gives a bound
$C_p L^{-b_p}(1+|j|)^{-2}$ for all $j$, with
$b_p=a_p(1-\theta)-\theta>0$.

The left translates of $\Omega$ by integer triples tile the group.
First choose the horizontal integer pair and then the central integer,
allowing for the shear. The same is true of the translates of each
fixed input box by these triples. For fixed relative box, sum the
translated estimates in $p$th powers. Minkowski's inequality then
allows summation over the finite horizontal list and over $j$, proving
\eqnlink{7.4:H8.1}.

\par\Needspace{93pt}\pdfbookmark[2]{A single difference for all dilations}{hdiff}
\subsection*{One difference of averages at each scale}

Write $\delta_s(x,u)=(sx,s^2u)$ and $|X|_*=|x|+\sqrt{|u|}$.
These dilations are group automorphisms, with Jacobian $s^4$.
Let $\mathcal H f$ be the supremum of averages of $|f|$ on
$X\{Y:|Y|_*<r\}$, $r>0$. These balls have volume $C r^4$.
The gauge is unchanged by inversion, and
$|XY|_*\le 2(|X|_*+|Y|_*)$ by $|\omega(x,y)|\le |x||y|/2$.
Thus a ball meeting one of larger or equal radius is contained in
a fixed enlargement of the larger one. For a compact subset of
$\{\mathcal H f>t\}$ take a finite cover by witnessing balls and
retain disjoint balls greedily in decreasing order of radius. Their
fixed enlargements cover the set, giving measure $\lesssim\|f\|_1/t$.
The superlevel set is open by continuity of each average for locally
integrable data. Take compact exhaustions, apply the resulting estimate
to $f\mathbf1_{\{|f|>t/2\}}$ at height $t/2$ and integrate in $t$
to get $\|\mathcal H f\|_p\lesssim_p\|f\|_p$ for $1<p<\infty$.

Choose a nonnegative smooth probability density $\varphi$ supported
where $|Y|_*<1$. Set
\[
 S_s f(X)=\int f(XY)\varphi_s(Y)\,dY,\qquad
 \varphi_s=s^{-4}\varphi\circ\delta_{1/s}.
\]
For $s\le r\le2s$ the kernel of $A_r S_s$ is bounded by $Cs^{-4}$
and supported in $|Y|_*<6s$, by translation of the density and
the gauge inequality. Thus $|A_r S_s f|\lesssim\mathcal H f$.

For $s=2^\ell$ write $T^s f(X)=T(f\circ\delta_s)(\delta_{1/s}X)$,
which has the same norm as $T$. Expand $A_r(f-S_s f)$, for
$r/s\in[1,2]$, by the two dyadic frequency partitions in \eqnlink{7.4:H3.1}
after dilation. Its absolute value is at most the sum of
$T^s(f-S_s f)$ over all pieces. For smooth compactly supported
data this expansion converges by Fourier inversion, since at each
horizontal position the original function of $u,q$ is smooth and
compactly supported. For each pair $H,K$ choose
$\varepsilon=(2L)^{-6}$ and write
\[
 f-S_s f=(f-S_{\varepsilon s}f)+D_\ell f,\qquad
 D_\ell=S_{\varepsilon 2^\ell}-S_{2^\ell}.
\]

\paragraph{The smooth kernel error.}
We have $T^s(f-S_{\varepsilon s}f)\lesssim L^{-2}\mathcal H f$.
By dilation it suffices to take $s=1$. The difference kernel is
\[
 \int\big(k_q(Y)-k_q(YZ^{-1})\big)\varphi_\varepsilon(Z)\,dZ .
\]
This follows by the change of variables $Y\mapsto YZ$ in the
composition. Wherever either term is nonzero the horizontal variable
is bounded. Right multiplication by $Z^{-1}$ changes both coordinates
by $O(\varepsilon)$ there. The first derivatives of $k_q$ are bounded
by $C_N L^3(1+|v|)^{-N}$ from the displayed formula, uniformly in $q$.
The difference kernel is therefore bounded by
$C L^{-2}(1+|Y|_*)^{-6}$. Integrate on the unit ball and on dyadic
annuli outside it, using the fourth power volume growth. This proves
the asserted bound.

\paragraph{The entire interval of intermediate scales.}
We estimate the difference directly, retaining both endpoints. For
$2\le p<\infty$,
\[
 \sum_{\ell\in\mathbb Z}\|D_\ell f\|_p^p
 \lesssim_p (1+\log L)\|f\|_p^p.                              \tag{H8.2}\label{eq:7.4:H8.2}
\]
To see this, first observe that
\[
 \|D_\ell D_k^*\|_{2\to2}\lesssim
 \min\big(1,2^{-|\ell-k|}/\varepsilon\big).
\]
The bound by a constant is immediate from the $L^1$ norms. By
taking adjoints suppose $\ell\le k$ and $2^\ell\le\varepsilon 2^k$.
The kernel of $D_\ell$ has integral zero, $L^1$ norm at most two,
and support in the ball of radius $2^\ell$. Each adjoint density at
scale $t=2^k$ or $\varepsilon 2^k$ is $\varphi_t^*(Y)=\varphi_t(Y^{-1})$.
For $|Z|_*\le2^\ell$,
\[
 \int|\varphi_t^*(Z^{-1}Y)-\varphi_t^*(Y)|\,dY\lesssim 2^\ell/t.
\]
Dilating to $t=1$ reduces this to the mean value theorem on a fixed
bounded set, where the coordinate changes are $O(2^\ell/t)$.
Subtract the untranslated density in the product kernel using
the zero integral. Integrate first in $Y$ and then against the absolute
smaller kernel in $Z$. This proves the claimed bound by the triangle
inequality for averages of translations on $L^2$.

For a finite set of indices let $D f=(D_\ell f)_\ell$. The entries of
$DD^*$ have the bounds just proved, whose sum in the difference index
is $O(1+\log(1/\varepsilon))$ by splitting at
$\lceil\log_2(1/\varepsilon)\rceil$. Convolution on $\ell^2$ thus
bounds $\|DD^*\|$ by $C(1+\log L)$, proving \eqnlink{7.4:H8.2} for $p=2$.
The norm of $D$ into the product $L^\infty$ space is at most two.
Interpolation on the product of Haar measure and counting measure,
then exhaustion of the indices, proves \eqnlink{7.4:H8.2}.

Since the supremum is bounded by the $\ell^p$ norm, \eqnlink{7.4:H8.1} and \eqnlink{7.4:H8.2}
now give
\[
 \big\|\sup_\ell T^{2^\ell}(D_\ell f)\big\|_p
 \lesssim_p L^{-b_p}(1+\log L)^{1/p}\|f\|_p .
\]
There are $O(1+\log L)$ choices, including the signs, for each dyadic
maximum $L$. Both this estimate and the smooth kernel error are
summable. Adding the single bound for $A_r S_s$ proves the assertion
on smooth compactly supported functions. Uniform approximation gives
the bound for continuous compactly supported inputs by Fatou's lemma.
The open majorants of \hyperref[sec:7.1]{Problem 7.1} apply to these
positive averages as well, giving the bound on measurable inputs.
In particular a null set has maximal indicator zero almost everywhere,
which also justifies the essential supremum estimate. \hfill$\square$

\problem{7.6}{Sharpness on Métivier groups}

\paragraph{Background.}
Roos, Seeger and Srivastava determined the closure of the local improving region on the higher Heisenberg groups and established a corresponding polygon of bounds on Métivier groups \cite[Theorems~1.1 and~1.2]{RSSHeis}. They left open whether their fourth inequality is necessary in higher central dimension. We show that sharpness depends on the matrices defining the group law. When the fourth side is distinct, the proof recovers a common invariant subspace from configurations that approach equality on that side.

Use the group law and averages of \hyperref[sec:7.4]{Problem~7.4}.
Assume $d>2$, $m\ge2$, and $\sum_i\theta_iJ_i$ invertible for every
$\theta\in\mathbb R^m\setminus\{0\}$. This is the Métivier condition.
Put $a=1/p$, $b=1/q$, $N=d+m$ and
$M_{\rm loc}f=\sup_{1\le t\le2}|A_tf|$.
The polygon in \cite[Theorem~7.5]{RSsurvey} is the part of $[0,1]^2$
specified by
\[
 b\le a,\qquad Na\le d-1+mb,\qquad (m+1)a\le Nb,
 \qquad (d+3m+1)a\le(N-1)(1+b).
\]

\begin{originalproblem}
For every such group, is this polygon equal to the closure of the set
of $(a,b)$ for which $M_{\rm loc}:L^p(G)\to L^q(G)$ is bounded?
\end{originalproblem}

\begin{theorem}
Equality holds if and only if there is a real subspace
$U\subset\mathbb R^d$ of dimension $m+1$ such that $J_i U\subset U$
for every $i$. Otherwise the closure strictly contains the polygon.
In particular, the answer is negative for every even $m$.
\end{theorem}

\paragraph{Known inclusion.}
Taking $\Lambda=0$ in \cite[Theorem~1.2(ii)]{RSSHeis} gives strong type throughout the interior of the polygon.
An invertible skew matrix forces $d$ even by taking determinants of its transpose, so their $n=d/2$ is at least two. The smallness condition there follows by compactness of the unit sphere of combinations. To check the coordinates, successive vertices in the survey are
\[
 (0,0),\quad ((d-1)/d,(d-1)/d),\quad
 \frac{(N-1,m+1)}{d+2m},\quad
 \frac{(N-1)(N,m+1)}{N^2+(N+1)m+1}.
\]
Substitution gives the four displayed lines. Here $m\le d-1$ since $J_i x$ are linearly independent in $x^\perp$ for any $x\ne0$. At $m=d-1$ two lines coincide.

\paragraph{Three elementary obstructions.}
The first inequality $b\le a$ holds for any two-step group. A
nonnegative, nonzero, compactly supported continuous input and its widely
separated left translates have disjoint supports and disjoint local
outputs. Taking a sum of $n$ such inputs gives $n^{1/q}\lesssim n^{1/p}$.
The next two inequalities follow from the tests in \cite[\S\S6.2 and~6.4]{RSSHeis}. For the second, take input the indicator of $|y|,|v|\le C\delta$ in horizontal and central variables. At $1<|x|<2$, $|u|\le\delta$, choose $t=|x|$. For $|\omega-x/t|<\delta$ one has $|x-t\omega|\le2\delta$ and $|u-tB(x,\omega)|=|u+B(x,x-t\omega)|\le C\delta$. This cap has measure comparable to $\delta^{d-1}$, so $\delta^{d-1+mb}\lesssim\delta^{Na}$. For the third, take input $||y|-1|\le C\delta$, $|v|\le C\delta$. The output at $t=1$ is one on $|x|,|u|\le\delta$ by the triangle inequality and boundedness of $B$. Hence $\delta^{Nb}\lesssim\delta^{(m+1)a}$. Let $\delta\downarrow0$ in both.

\subsection*{The fourth side}
Suppose $U$ is a common invariant subspace of the $J_i$ of dimension $k\ge1$. Even without the Métivier hypothesis, every bound must satisfy
\[
 (d+k+2m)a\le d+k-2+(d-k+2m)b .
\]
In particular, $k=m+1$ proves the missing inequality exactly and settles the question for every group with such a subspace. This extends the two-plane construction in \cite[\S6.5]{RSSHeis}.

\paragraph{Proof.}
Write subscripts $U$ and $\perp$ for orthogonal components. Use the indicator of
\[
 |y_U|\le C\delta,\qquad |y_\perp|\le C\sqrt\delta,\qquad |v|\le C\delta .
\]
Test on $5/4<|x_U|<7/4$, $|x_\perp|\le\sqrt\delta$, $|u|\le\delta$, with $t=|x_U|$ and $e=x_U/t$. Parametrize the cap by
\[
 \omega=e\sqrt{1-|z|^2-|w|^2}+z+w,
 \quad z\in U\cap e^\perp,\quad w\in U^\perp,
 \quad |z|\le\delta,\quad |w|\le\sqrt\delta .
\]
The surface Jacobian is $(1-|z|^2-|w|^2)^{-1/2}$ up to normalization, hence the measure is comparable to $\delta^{k-1+(d-k)/2}$. The inequality $1-\sqrt{1-s}\le s$ gives $|y_U|\lesssim\delta$ for $y=x-t\omega$, while $|y_\perp|\lesssim\sqrt\delta$. Skew symmetry makes $U^\perp$ invariant as well, so
\[
 |u-tB(x,\omega)|=|u+B(x,y)|
 \le |u|+\|B\|\big(|x_U||y_U|+|x_\perp||y_\perp|\big)\lesssim\delta .
\]
Consequently $\delta^{k-1+(d-k)/2+((d-k)/2+m)b}\lesssim\delta^{(k+(d-k)/2+m)a}$. Comparing powers proves the test.

For example, identify $\mathbb R^{4n}$ with $n$ quaternion coordinates and take $J_1,J_2,J_3$ to be left multiplication by the three imaginary units on each coordinate. Each is orthogonal with square $-I$, hence skew. The anticommutation relations imply $(\sum_i\theta_i J_i)^2=-|\theta|^2 I$. One coordinate is the required four-plane. The condition also holds trivially if $m=d-1$. For even $m$ it is impossible since a restriction to an invariant $(m+1)$-plane would be invertible and skew in odd dimension. The converse below proves in particular that sharpness fails for every even $m$ in the stated range.

\subsection*{Necessity of the algebraic condition}
We use two facts proved independently in Problem 7.7 below, namely the characterization by a compact set $K$ of normalized incidence counts and the two frequency estimates for $F_{jk}$. The proof there uses only the elementary small-ball test above, so there is no dependence on the present converse.

\paragraph{Consequences for Problem 7.6.}
When $m<d-1$, sharpness of the polygon is equivalent to membership in $K$ of the vector
\[
 \frac{(d+3m+1,\ N-1,\ N-1)}{d+3m+1+2(N-1)} .
\]
Indeed this vector imposes the fourth side. Conversely if the polygon is sharp, the midpoint of that side lies strictly inside the coordinate triangle but on the boundary of the intersection. Compactness forces equality for some triple. The resulting affine function is nonnegative on the whole side and vanishes at its midpoint, so vanishes at both endpoints. Its line is therefore the fourth side, and normalization gives the vector above. 
\par\Needspace{93pt}\pdfbookmark[2]{From sharpness to dense incidences}{sub10}
\subsection*{From sharpness to dense incidences}
Suppose $m<d-1$ and the polygon is sharp. We prove that there exist scales $h\downarrow0$, sets $E,F$ in fixed bounded boxes in $\mathbb R^N$ and measurable, finite-valued radii $t:F\to[1,2]$ satisfying
\[
 |E|=h^{d+3m+1+o(1)},\qquad |F|=h^{N-1+o(1)} .
\]
For some $\delta=h^{2+o(1)}$, the pairs $Y=(y,v)\in E$, $X=(x,u)\in F$ satisfying
\[
 \big||x-y|-t(X)\big|\le\delta,\qquad
 |v-u-B(x,y)|\le\delta
\]
have measure at least $h^{o(1)}|E||F|$. All limits here are along a sequence. A positive quantity is $h^{o(1)}$ if its logarithm divided by $\log h$ tends to zero.

\paragraph{Choice of sets.}
Take configurations converging to the triple just obtained, denoting their original mesh by $\sigma$ to distinguish it from the thickness $\delta$. Set
\[
 h=\exp\left(-\frac{A+H+Z}{d+3m+1+2(N-1)}\right).
\]
As in the necessity proof, let $E$ be the union of balls of radius $C_2\sigma$ about the input grid points and $F$ the union of balls of radius $\sigma/4$ about the output grid points. The former have bounded overlap and the latter are disjoint. Set $t(X)$ on each output ball equal to its centre's chosen radius. The formulas for $A,H$ give the claimed volumes. The cap argument and the formula for $Z$ give
\[
 \int_F A_{t(X)}\mathbf1_E(X)\,dX
 \gtrsim |F|\frac{\sigma^{d-1}I}{\# Q}
 = h^{2(N-1)+o(1)} .
\]
In particular, no relation between $\sigma$ and $h^2$ has been assumed.

\paragraph{Selection of the two frequency scales.}
Apply the projections $F_{jk}$ of the proof in Problem 7.7 with $f=\mathbf1_E$. The notation $F_{jk}$ denotes the cut-off average there, while $F$ is the output set. Put
\[
 D_{jk}=\int_F |F_{jk}(X,t(X)^2/4)|\,dX,
 \qquad L=\log_2(h^{-2}),\qquad n=\max(j,k).
\]
Since a Métivier pencil has $l=d$, the two bounds proved there imply
\[
 D_{jk}\lesssim\min\left\{
 2^{mj+k}|E||F|,\ 
 2^{-(d-2)n/2}|E|^{1/2}|F|^{1/2}\right\}.
\]
In the second bound we dropped a gain $2^{-(j-k)}$ when $j>k$. The sum of the $D_{jk}$ majorizes the preceding integral. Indeed this holds first for smooth inputs by Fourier inversion. Smooth approximations supported in a fixed larger box converge to $\mathbf1_E$ in $L^2$. The sum on the right passes to the limit by the summable second bound applied to the difference of inputs. On the left each fixed radius is an $L^2$ contraction by translation invariance and Minkowski, and only finitely many radii are selected at each stage.

The tail $n>2L$ is $O((1+L)2^{-(d-2)L}|E|^{1/2}|F|^{1/2})$, since there are $2n+1$ pairs at level $n$. This is $h^{2(N-1)+d-2+o(1)}$, negligible because $d>2$. Among the remaining $O((1+L)^2)$ pairs one satisfies $D_{jk}\ge h^{2(N-1)+o(1)}$. For that pair, taking logarithms in the two bounds yields
\[
 mj+k\ge(m+1)L-o(L),\qquad n\le L+o(L).
\]
Indeed $|E||F|=h^{2d+4m+o(1)}$. Since $m\ge1$, both $j=L+o(L)$ and $k=L+o(L)$ follow.

\paragraph{Localization in physical space.}
Before taking absolute values, the kernel of this projection at $s=t(X)^2/4$ is, up to a dimensional constant,
\[
 \rho(|x-y|)|x-y|^{2-d}\,
 2^{mj+k}\Phi\big(2^j(u+B(x,y)-v)\big)\,
 \Psi\big(2^k(s-|x-y|^2/4)\big),
\]
where $\Phi,\Psi$ are inverse transforms of the smooth frequency cutoffs. This follows by inverting the two frequencies in the integral formula for $F_{jk}$. These functions are Schwartz, the radial amplitude is bounded, and $|s-|x-y|^2/4|\ge\big|t(X)-|x-y|\big|/4$. Thus, with
\[
 W(X,Y)=\max\{\big||x-y|-t(X)\big|,\ |v-u-B(x,y)|\},
 \qquad M=2^{\min(j,k)},
\]
the mean of $(1+MW)^{-2}$ over $F\times E$ is at least $D_{jk}/(C2^{mj+k}|E||F|)=h^{o(1)}$. Denote that mean by $b_h$. Where $W>\delta=M^{-1}(2/b_h)^{1/2}$ the integrand is at most $b_h/2$. Since it is at most one everywhere, the desired fraction of pairs is at least $b_h/2$, and $\delta=h^{2+o(1)}$ as claimed.

\par\Needspace{93pt}\pdfbookmark[2]{Extracting a common invariant subspace}{sub11}
\subsection*{Extracting a common invariant subspace}
We finish the necessity argument using the thick incidences just
obtained. All statements with $o(1)$ refer to the sequence $h\downarrow0$.
Here $h^{o(1)}$ denotes a positive quantity whose logarithm divided by
$\log h$ tends to zero. In particular a fixed positive multiplicative
constant has no effect on a displayed exponent.

Write $\mathcal R\subset F\times E$ for the good pairs and put
$\eta=|\mathcal R|/(|F||E|)=h^{o(1)}$. Thus for $(X,Y)\in\mathcal R$,
\[
 \big|\,|x-y|-t(X)\big|\le\delta,\qquad
 |v-u-B(x,y)|\le\delta,\qquad \delta=h^{2+o(1)}.
\]
We use the two size assumptions $|E|=h^{d+3m+1+o(1)}$ and
$|F|=h^{d+m-1+o(1)}$.

\paragraph{A simplex with many common neighbors.}
Choose $X_0,\ldots,X_d$ independently with normalized Lebesgue measure
on $F$. The expected fraction of $Y\in E$ incident to every $X_i$ is
at least $\eta^{d+1}$, by Fubini and Jensen applied to the fraction of
neighbors of $Y$. Let $M$ have rows $(x_i-x_0)^\top$ for $1\le i\le d$.
For any $D>0$ the part of that expectation with $|\det M|\le D$ is at
most
\[
 C_d' D\,\delta^m/|F| ,
 \tag{9}\label{eq:7.6:9}
\]
where the constant can also depend on $m$.
To prove it, fix $Y$ and reorder the $d$ differences successively, choosing
at each step a remaining vector of largest distance from the span already
chosen. Ties are harmless. The first $d-1$ differences are independent
outside a null set by absolute continuity of the horizontal projections.
For any one of the at most $d!$ possible orders fix the first $d$ points
including $X_0$. Write $r_1,\ldots,r_{d-1}$ for the successive distances
and use the orthonormal basis obtained by Gram--Schmidt and completion.
In coordinate $i<d$ the last difference has absolute component at most $r_i$
by the ordering. Its last component has magnitude at most
$D/(r_1\cdots r_{d-1})$. Thus its horizontal volume is at most $2^d D$.
For each horizontal position, incidence to $Y$ leaves at most $C_m\delta^m$
of central volume by the second inequality defining $\mathcal R$.
Integrating the remaining variables and adding the orders proves \eqnlink{7.6:9}.

Take $D=\eta^{d+1}|F|/(2C_d'\delta^m)$. Some tuple therefore satisfies
\[
 |\det M|\ge D=h^{d-m-1+o(1)},\qquad
 |\{Y\in E:(X_i,Y)\in\mathcal R\ \text{for all }i\}|
 \ge \tfrac14\eta^{d+1}|E| .
\]
Denote this common set by $E_0$. The horizontal positions $y$ with a
positive-measure central section of $E_0$ form a measurable set $P_0$.
Incidence to $X_0$ bounds each section by $C_m\delta^m$, so
\[
 |P_0|\ge h^{d+m+1+o(1)} .
\]

\paragraph{The polar ellipsoid.}
Fix $y_*\in P_0$. Subtract the squared distance relations for $X_i$ and
$X_0$ to eliminate $|y|^2$, then subtract their value at $y_*$. The
errors are $O(\delta)$ since all radii and positions are bounded.
Subtract the central relations first at $X_i,X_0$ to eliminate $v$ and
then at $y,y_*$ to eliminate $u_i-u_0$. This gives
\[
 |M(y-y_*)|\le C\delta,\qquad
 |M J_j(y-y_*)|\le C\delta\quad(1\le j\le m).
 \tag{10}\label{eq:7.6:10}
\]
In particular $P_0$ lies in the ellipsoid cut out by the first inequality.
If $M=U\operatorname{diag}(s_i)V^\top$ is a singular value decomposition,
its semiaxes are $r_i=C\delta/s_i$, with orthogonal directions given by
the columns of $V$. Their product satisfies
\[
 h^{d+m+1+o(1)}\ \lesssim\ |P_0|\ \lesssim\
 \prod_i r_i=\frac{(C\delta)^d}{|\det M|}
 \le h^{d+m+1+o(1)}.
\]
Consequently the fraction of the containing rectangular box occupied
by $P_0$ is $h^{o(1)}$. Also $r_i\gtrsim\delta$ since $M$ is bounded.

In the coordinates $y=y_*+V\operatorname{diag}(r_i)z$, the allowed
$z\in[-1,1]^d$ have measure $h^{o(1)}$. By \eqnlink{7.6:10}, for each $j$
they satisfy
\[
 \left|\operatorname{diag}(r_i)^{-1}V^\top J_j V
              \operatorname{diag}(r_i) z\right|\le 1 .
\]
If a matrix entry has magnitude $L>0$, the corresponding row restricts
the associated coordinate, with the others fixed, to an interval of
length at most $2/L$. Fubini shows that every entry is bounded by the
reciprocal of a quantity $h^{o(1)}$, up to a dimension constant.

\paragraph{The effect of the sphere.}
In the box, fixing all but the $i$th physical coordinate in the basis $V$,
the condition on $|x_0-y|^2$ confines the square of that coordinate
relative to $x_0$ to an interval of length $O(\delta)$. The preimage
under squaring has length at most $C\sqrt\delta$, since
$\sqrt{a+b}-\sqrt a\le\sqrt b$ for $a,b\ge0$. The volume fraction thus
forces $r_i\le h^{1+o(1)}$ for every $i$. Moreover the distance to
$x_0$ is at least $1-\delta$, so for each $y\in P_0$ some coordinate
relative to $x_0$ has magnitude at least $1/(2\sqrt d)$. At least one
index has this property on a fraction $1/d$ of $P_0$. On that portion
the same one-dimensional preimage has length $O_d(\delta)$ by the
mean value theorem on each half-line. Hence at least one $r_i$ is
at most $h^{2+o(1)}$.

Pass to a subsequence so that $V$ tends to an orthogonal matrix $V_0$
and $\log r_i/\log h\to a_i$ for each $i$. We have shown
\[
 1\le a_i\le2,\qquad \sum_i a_i=d+m+1,\qquad \max_i a_i=2 .
\]
When $a_i=2$ and $a_k<2$, the ratio $r_k/r_i$ grows by a fixed positive
power of $1/h$. The matrix bound following \eqnlink{7.6:10} forces
$(V_0^\top J_j V_0)_{ik}=0$ for every $j$. By skew symmetry the transposed
entries vanish as well. The span of the columns with $a_i=2$ is therefore
a nonzero common invariant subspace. Its dimension is at most $m+1$
since $\sum_i(a_i-1)=m+1$. For any nonzero vector $z$ in this span,
$z,J_1z,\ldots,J_mz$ are linearly independent. Indeed the last $m$
vectors are perpendicular to $z$ and a dependence among them contradicts
the M\'etivier condition. The dimension is exactly $m+1$.

\paragraph{Conclusion for Problem 7.6.}
Together with the explicit test on an invariant plane, this proves that
the polygon is sharp up to endpoints if and only if there is a common
invariant subspace of dimension $m+1$. For $m=d-1$ the whole horizontal
space serves, so the argument requiring a nondegenerate fourth side is
unnecessary. In particular the universal assertion is false. On
$\mathbb R^4=\mathbb H$ take $J_1,J_2$ to be left multiplication by the
quaternion units $\mathbf i,\mathbf j$. A real combination has square
$-(\theta_1^2+\theta_2^2)I$, hence the group is M\'etivier.
An invariant three-plane would carry an invertible skew-symmetric
three-by-three restriction of $J_1$, impossible since transposition
negates its determinant. Thus its improving region strictly exceeds
the stated polygon. \hfill$\square$

\problem{7.7}{Arbitrary two-step groups}

\paragraph{Background.}
Ryu and Seeger proved sharp diagonal bounds in horizontal dimension $d\ge3$ without the Métivier hypothesis. They asked how the ranks of the defining matrices affect local improvement \cite[Theorem~1.1 and \S7.3]{RyuSeegerTwo}. We obtain explicit bounds from the least rank of a nonzero combination of independent matrices. On $q=p'$ these are sharp for one central variable when $d\ge3$.

Let $G=\mathbb R^d\times\mathbb R^m$ have the group product of
\hyperref[sec:7.4]{Problem~7.4}, with $d\ge2$ and $m\ge1$. Write
$N=d+m$, $a=1/p$, $b=1/q$, and $M_{\rm loc}f=\sup_{1\le t\le2}|A_t f|$.

\begin{originalproblem}
Without the Métivier hypothesis, determine up to endpoints the pairs
$(a,b)\in[0,1]^2$ for which $M_{\rm loc}$ maps $L^p(G)$ to $L^q(G)$.
\end{originalproblem}

To state the answer, define a set $K$ using only the matrices and finite
configurations of points. Choose an integer $R$ so large that $[-R,R]^N$
contains in its interior the unit box $[-1/2,1/2]^N$ and the points
$X(-t\omega,0)$ for $X$ in that box, $1\le t\le2$, $\omega\in S^{d-1}$.
For dyadic $\delta\downarrow0$ take any nonempty subsets $P,Q$ of $\delta\mathbb Z^N\cap[-R,R]^N$. At each $X=(x,u)\in Q$ choose a radius $t_X\in[1,2]\cap\delta\mathbb Z$. Count pairs $X\in Q$, $Y=(y,v)\in P$ satisfying
\[
 \big||x-y|-t_X\big|\le C_0\delta,\qquad
 |v-u-B(x,y)|\le C_0\delta .
\]
Take $C_0=100(N+1)^2(R+1)(1+\|B\|)$, to allow for rounding both points and the radius. If the count $I$ is positive, form three numbers
\[
 A=\log\frac{C_1}{\delta^N\#P},\qquad
 H=\log\frac{C_1}{\delta^N\#Q},\qquad
 Z=\log\frac{C_1\#Q}{\delta^{d-1} I}.
\]
Choose a single $C_1$ large enough that all three are at least one. This is possible since at fixed $X$ the horizontal points lie in a shell of volume $O(\delta)$ even after thickening by one grid cell. For each such point only $O(1)$ central coordinates are possible. Let $K$ consist of all limits of $(A,H,Z)/(A+H+Z)$ with $A+H+Z\to\infty$. It is a compact subset of the unit simplex by a diagonal subsequence argument.

\begin{theorem}
If $J_1,\ldots,J_m$ are linearly dependent, the full strong type set
is $p=q>d/(d-1)$. If they are independent, its closure consists of
exactly the points $0\le b\le a\le1$ satisfying
\[
 \alpha a-\gamma b\le\zeta
 \quad\text{for all }(\alpha,\gamma,\zeta)\in K .
\]
Every interior point gives a strong type estimate.
For independent matrices and $d\ge3$, put
$l=\min_{|\lambda|=1}\operatorname{rank}(\sum_i\lambda_i J_i)$.
On the line $q=p'$ strong type holds for
\[
 0\le a-b<\min\left\{\frac{d-2}{d+2m},\frac{l}{l+2m}\right\}.
\]
When $m=1$, this range is sharp up to the endpoint.
\end{theorem}

The counts defining $K$ can be enumerated at each mesh size without
knowing $p,q$. Evaluating their limits may be difficult. The general
criterion gives no formula solely in terms of the ranks.

\paragraph{Dependent matrices.}
A nontrivial linear relation makes one central coordinate stationary after an invertible linear change, as in the slicing argument of \cite[\S2]{RyuSeegerTwo}. Tensor a fixed compactly supported nonnegative continuous input in the other variables, with nonzero output, by the indicator of an interval of length $h$ in that coordinate. A bound would imply $h^b\lesssim h^a$ as $h\downarrow0$, excluding all $b<a$. The diagonal strong range is exactly $p>d/(d-1)$. For $d=2$ this was proved above. For $d\ge3$, the full supremum is bounded on every two-step group for $d/(d-1)<p<\infty$ by \cite[Theorem~1.1]{RyuSeegerTwo}, and total mass one gives $p=\infty$. The zero bracket case also follows by applying the Euclidean theorem \cite{Stein76,Bourgain86} on each slice. To see the local necessity in all dimensions use the horizontal input
\[
 |y|^{1-d}\big(\log(1/|y|)\big)^{-1}\mathbf1_{\{0<|y|<1/4\}}
\]
times the same central cutoff as in Problem 7.4. At $p=d/(d-1)$ its radial integral in the $p$th power is a constant times $\int_0^{1/4}dr/(r\log^p(1/r))<\infty$. At $t=|x|$ the angular density is comparable to $s^{d-2}\,ds$ near $x/|x|$, giving the same divergent integral as before. Finite support includes all smaller Banach exponents.

\paragraph{Independent matrices.}
For $d\ge3$, independence gives $l\ge2$ by skew symmetry. We first
examine the two restrictions on $a-b$ along $q=p'$.
The first restriction is always necessary by the small-ball test of Problem 7.6. For the second, suppose all matrices vanish on a common subspace of dimension $d-l>0$. Write $x=(x_1,x_0)$ with $x_0$ in that subspace and $x_1$ in its orthogonal complement. Use the indicator of $|y_1|\le C\delta$, $|y_0|\le4$, $|v|\le C\delta^2$. Test at $|x_1|\le\delta$, $|x_0|\le1$, $|u|\le\delta^2$, $t=1$. The directions with $|\omega_1|\le\delta$ have measure comparable to $\delta^l$ by the parametrization $(w,\sqrt{1-|w|^2}\,\theta)$, $\theta\in S^{d-l-1}$, whose Jacobian is bounded above and below near $w=0$. On them $|B(x,\omega)|\lesssim\delta^2$. Thus $l+(l+2m)b\ge(l+2m)a$. For $m=1$ the kernel always supplies this subspace if $l<d$. When $l=d$ the first restriction is stronger.

\subsection*{Proof of the improving estimates}
It suffices to bound output on a fixed unit box with input on a larger fixed box. Indeed left translates of $[-1/2,1/2)^N$ by integer vectors tile the group up to boundaries. First select the unique horizontal translate and then the unique central translate, taking account of the fixed shear at that horizontal point. The inputs needed there lie in the same left translate of a larger box, by compactness of the product of the closed unit box with the averaging supports. These larger translates have bounded overlap, since only boundedly many horizontal integers are possible and, for each, only boundedly many central integers. Left invariance, summation in $\ell^q$ and $\|c\|_{\ell^q}\le\|c\|_{\ell^p}$ give the claim.

Write $s=t^2/4$, choose $\rho\in C_c^\infty((0,\infty))$ equal to one near $[1,2]$, and extend $F(x,u,s)=\rho(2\sqrt s)A_{2\sqrt s} f(x,u)$ by zero to $s\le0$. Use smooth dyadic decompositions at frequencies $2^j$ in $u$ and $2^k$ in $s$, $j,k\ge0$, with a low pass at zero index. They may be obtained by differencing consecutive dilates of a smooth cutoff equal to one near the origin. Write $F_{jk}$ for the projected function. We claim, on the indicated boxes, that
\[
 \big\|\sup_{1/4\le s\le1}|F_{jk}|\big\|_2
 \lesssim 2^{-(d-2)k/2-l(j-k)_+/2}\|f\|_2,
 \qquad
 \|F_{jk}\|_\infty\lesssim 2^{mj+k}\|f\|_1 .
\]
Here $z_+=\max(z,0)$. With Fourier phase $e^{-ix\cdot\xi}$, transform in $u,s$. Substituting $y=x-2\sqrt s\,\omega$ gives, before the cutoffs, a dimensional constant times
\[
 \int e^{i\lambda\cdot B(x,y)-i\tau |x-y|^2/4}
 \rho(|x-y|)|x-y|^{2-d}\widehat f_u(y,\lambda)\,dy .
\]
Indeed $ds=|x-y|\,d|x-y|/2$ and the shift in the input is $+B(x,y)$. The amplitude is bounded. Integration over the two frequency supports gives the second claim. For the first remove pure quadratic factors of modulus one. The amplitude depending on $x-y$ has integrable Fourier transform by smooth compact support. Fourier inversion and the triangle inequality therefore reduce to the phase $x^\top D y$ with $D=\sum_i\lambda_i J_i+(\tau/2)I$.

Since $D^\top D=(\sum_i\lambda_i J_i)^\top(\sum_i\lambda_i J_i)+(\tau^2/4)I$, all singular values are at least $|\tau|/2$. At least $l$ are also $\gtrsim|\lambda|$ by continuity of the $l$th singular value and compactness on the unit sphere. On bounded boxes the $L^2$ operator norm for this phase is at most a constant times $\prod_i(1+s_i(D))^{-1/2}$. To see this, rotate both boxes using a singular value decomposition and enlarge to fixed product intervals, extending the input by zero. In each coordinate use one-dimensional Plancherel with rescaling for $s_i\ge1$ and Cauchy--Schwarz on the intervals otherwise. Fubini gives the product. Hence the horizontal norm is $O(2^{-dk/2-l(j-k)_+/2})$. Invert in $\tau$, taking absolute values before the supremum, and use Minkowski and Plancherel in $u$ for each $\tau$. Its frequency interval costs $O(2^k)$, proving the claim.

Interpolate these estimates after linearizing the supremum, with weight $\eta=a-b$ on the $L^1\to L^\infty$ estimate. For $q=p'$ this gives the desired pair. The base-two exponent in the norm bound is at most
\[
 \big((m+1)\eta-(d-2)(1-\eta)/2\big)k
 +\big(m\eta-l(1-\eta)/2\big)(j-k)_+ .
\]
Both coefficients are negative. The $k+1$ indices $j\le k$ cost only a summable polynomial factor. Sum first for smooth compactly supported inputs, where Fourier inversion converges locally uniformly, and then extend by density. This proves the claimed range.

\paragraph{The exceptional dimension.}
For independent matrices and $d=2$ there is exactly one central variable, reducible to the normalization of Problem 7.4. We need just one strict improvement below. In the preceding notation, estimate \eqnlink{7.4:H8.1} of \hyperref[sec:7.4]{Problem 7.4} gives for $p=4$ and some $c>0$
\[
 \big\|\sup_{1/4\le s\le1}|F_{jk}|\big\|_4
 \lesssim 2^{-c\max(j,k)}\|f\|_4 .
\]
This is the cut-off circular average in \eqnlink{7.4:H3.1} with inhomogeneous dyadic projections in central frequency and squared-radius frequency, splitting the nonzero bands into signs. Summation over the at most four sign choices has constant cost. Interpolating with the preceding kernel bound $2^{j+k}$ with sufficiently small positive weight $\eta<c/(2+c)$ gives a summable estimate at $a=(1-\eta)/4+\eta$, $b=(1-\eta)/4$. Thus in every independent case the strong type set has interior, by interpolation with two distinct diagonal points. Interpolation throughout uses finite linearizations with constants independent of the selected parameters.

\par\Needspace{93pt}\pdfbookmark[2]{The incidence criterion}{sub12}
\subsection*{A geometric criterion for the entire closure}
It remains to identify the closure for independent matrices. We use the
set $K$ of normalized incidence counts defined above.

\paragraph{Necessity.}
Use an input equal to one on the union of balls of radius $C_2\delta$ about $P$ and zero outside balls of twice that radius, with values between zero and one. For each pair counted at $X$, the direction $(x-y)/|x-y|$ is defined for small $\delta$. All directions within $\delta$ of it, at the selected radius, land in the input balls for any centre within $\delta/4$ of $X$, provided $C_2$ is a sufficiently large fixed constant. This follows by the two incidence inequalities and the bounded first derivatives of the group law on the boxes. These caps have bounded multiplicity for fixed $X$, since a direction restricts $y$ to a ball of radius $(C_0+2)\delta$ and then restricts $v$ to another such ball up to a fixed factor. Integrating over the disjoint output balls gives
\[
 \delta^{N+d-1} I\lesssim (\delta^N\#P)^a(\delta^N\#Q)^{1-b}.
\]
Take logarithms, divide by $A+H+Z$ and pass to limits. The same inequalities hold on the closure by continuity.

\paragraph{Sufficiency.}
At any interior point of the proposed region every displayed constraint is strict, since $(\alpha,\gamma)=(0,0)$ forces $\zeta=1$. Compactness then gives an $\epsilon>0$ such that
\[
 Z-Aa+Hb\ge\epsilon(A+H+Z)-C .
\]
Otherwise a sequence of unbounded denominators contradicts the strictly positive minimum of $\zeta-\alpha a+\gamma b$ on $K$ by choosing $\epsilon$ smaller than that minimum. Exponentiating gives
\[
 \delta^{N+d-1}I\lesssim(\delta^N\#P)^{a+\epsilon}(\delta^N\#Q)^{1-b+\epsilon}.
\]
Take nonnegative continuous inputs $f,g$ supported strictly inside the box. On the grid, for arbitrary choices of radii, weight each pair by $f(Y)g(X)$. Write each factor as an integral of its superlevel indicators and apply the last estimate to those sets. If $U$ is the $L^p$ norm of the sampled $f$ for grid mass $\delta^N$, its superlevel mass is $\le\min(C,U^p s^{-p})$. The integral of this minimum to power $a+\epsilon$ over $s>0$ is $O(U)$ by splitting at $U$, since $p(a+\epsilon)>1$. The same argument applies to $g$ with $q'$ and $1-b+\epsilon$. Thus the weighted sum times $\delta^{N+d-1}$ is bounded uniformly by the product of the sampled norms.

At each grid output choose a maximizing mesh radius for $A_t f(X)$. Round every actual input point on that sphere to a nearest grid point. Where $f$ is nonzero this is inside the box for small $\delta$. The rounded pair is counted, and the set of directions assigned to any one $Y$ has measure $O(\delta^{d-1})$ by horizontal projection. Replacing $f$ by its sampled value costs at most its modulus of continuity at $\sqrt N\delta$ per average. Replacing the continuous maximum by the mesh maximum also costs $o(1)$ uniformly, by uniform continuity in the compact parameter domain. Riemann sums now give $\int M_{\rm loc} f\,g\lesssim\|f\|_p\|g\|_{q'}$. Apply the localization argument and density. For measurable inputs one can use the same positive majorants as in Problem 7.1. The proposed region is closed and convex with nonempty interior by necessity and the strict improvement proved above. Every point is therefore a limit of interior points, proving the characterization.

\paragraph{The higher-step question at the end of Section 7.}
For the analogous means on a stratified group with first layer of dimension $d\ge2$, a necessary condition remains $p>d/(d-1)$. Indeed in exponential coordinates the projection to the first layer is a homomorphism since every commutator has higher degree, and Lebesgue measure is Haar by the triangular product law. Take the horizontal singularity used above times a compact cutoff equal to one on the higher coordinates reached by the translated spheres from a fixed compact box of centres with $1<|x|<2$ and $1\le t\le2$. Such a cutoff exists by compactness and continuity. The same angular integral diverges on that box. This observation gives no general sufficiency theorem in higher step.

\problem{8.1}{A counterexample from quadratic phases}

\paragraph{Background.}
Sogge's local smoothing problem concerns the gain in regularity from
integrating the wave over a time interval~\cite{Sogge91}. Wolff proved
sharp estimates up to an arbitrarily small loss for large $p$ in the
plane~\cite{Wolff00}. Bourgain and Demeter obtained a range in every
dimension~\cite{BD15}, and Guth, Wang and Zhang settled the planar
case~\cite{GWZ}. For discrete samples from an arbitrary set, Beltran,
Roos, Rutar and Seeger proved the proposed threshold sharp for radial
data~\cite[Theorem~1.1]{BRRS25}. For a related conjecture when the Minkowski and Assouad dimensions coincide see \cite[Conjecture~0.2.4]{Wheeler24}. We construct nonradial waves that
refocus repeatedly at the sample times.

Write $N=2^j$, $U_t=e^{it|D|}$ and let $P_N$ denote the survey's $P_j$,
with multiplier $\phi(|\xi|/N)$, where $\phi$ is smooth, nonzero and
compactly supported in $(0,\infty)$. We use $\|f\|_{L_s^p}=\|(1-\Delta)^{s/2}f\|_p$ and $\nu_E^\sharp$ as defined in \hyperref[sec:5.1]{Problem~5.1}.

\begin{originalproblem}
Given a nonempty $E\subset[1,2]$, $2\le p<\infty$ and $d\ge2$, is the following estimate uniform over all integers $j\ge1$ and all $1/N$-separated $T\subset E$?
\[
 \left(\sum_{t\in T}\|U_tP_N f\|_p^p\right)^{1/p}
 \lesssim_{E,p,s}\|f\|_{L_s^p},
 \qquad s>\kappa_E(p)=\frac1p\nu_E^\sharp\big((d-1)(p/2-1)\big).
\]
\end{originalproblem}

\begin{theorem}
In every dimension $d\ge2$ the estimate holds for every $E$ when $p=2$ or $2d/(d-1)\le p<\infty$. For each $2<p<2d/(d-1)$ there is a countable compact $E\subset[1,2]$ for which it fails at some $s>\kappa_E(p)$, even on Schwartz functions.
\end{theorem}

\paragraph{Counterexample.} We use frequencies close to a single direction, where the phase is approximately quadratic.

Write $n=d-1$, $a=n(p/2-1)\in(0,1)$. Our Fourier convention is $e^{ix\cdot\xi}$ in inversion. Choose integers $b\ge2$ and $A$ such that
\[
 (1-a)b\ge1+3a,\qquad A>2b+8,\qquad (1-a)A\ge(5-a)b .
 \tag{S1}\label{eq:8.1:S1}
\]
Such integers exist by choosing $b$ first. We construct $E$ with
\[
 \nu_E^\sharp(a)=1-\frac{5-a}{A}
\]
and, along a sequence of $N$, $1/N$-separated sets $T_N\subset E$ and Schwartz functions $f_N$ for which
\[
 \frac{\displaystyle\sum_{t\in T_N}\|U_tP_N f_N\|_p^p}
      {\|f_N\|_p^p}\ \gtrsim\ N^{1-(5-2a)/A}.
 \tag{S2}\label{eq:8.1:S2}
\]
For example, $d=2$, $p=3$, $b=5$, $A=48$ give $p\kappa_E(p)=43.5/48$, whereas \eqnlink{8.1:S2} requires $ps\ge44/48$.

\paragraph{Choice of phases.} Let $Q$ run over powers of two starting at a sufficiently large fixed power. At each stage put $N=Q^A$, $L=Q^2$. There exists $\theta_Q\in[0,1]$ for which
\[
 S_\theta(y)=\sum_{l=1}^L e^{ily-2\pi i\theta l^2},\qquad
 \frac1{2\pi}\int_0^{2\pi}|S_{\theta_Q}(y)|^4\,dy\le 2L^2 .
 \tag{S3}\label{eq:8.1:S3}
\]
Indeed average the integral in $\theta$ over $[0,1]$. By orthogonality the result counts quadruples satisfying $l_1+l_2=l_3+l_4$ and $l_1^2+l_2^2=l_3^2+l_4^2$. Their products also agree, so the unordered pairs coincide. There are at most two choices of the second ordered pair for each first pair. Fix one such phase at each stage, once and for all.

\paragraph{One fixed set at all resolutions.} Choose $0<c<1/(1000n)$. Define
\[
 T_N=\left\{1+\frac{\ell+\theta_Q}{Q^b}+\frac{k}{N}:
 1\le\ell\le Q^{b-1},\quad 0\le k\le\lfloor cQ^{A-b-4}\rfloor,\quad
 \ell,k\in\mathbb Z\right\}.
 \tag{S4}\label{eq:8.1:S4}
\]
Put $E=\{1\}\cup\bigcup_Q T_{Q^A}$. Each of the $Q^{b-1}$ strings has length at most $cQ^{-b-4}$, and their left endpoints have spacing $Q^{-b}$. Thus $T_N$ is $1/N$-separated and $\#T_N\asymp Q^{A-5}$. All its points are in $[1,1+2/Q]$. It follows that $E$ is compact and contained in $[1,2]$. If maximal separated sets are required, one can enlarge each $T_N$ in $E$, which only increases the left side in \eqnlink{8.1:S2}.

\paragraph{Checking the covering exponent.} Write $\nu=1-(5-a)/A$. We have $\nu\ge 1-(1-a)/b\ge a$ by \eqnlink{8.1:S1}. For a single stage $T_N$ put $h=|I|\in[\delta,1]$ and $W=Q^{-b-4}$. The following bounds hold with constants independent of $Q,I,\delta$.

If $\delta\ge Q^{-b}$, the whole stage lies in a length $2/Q$ interval. Consequently
\[
 h^{-a}N(T_N\cap I,\delta)
 \lesssim \delta^{-a}+\delta^{-1}Q^{-(1-a)}
 \lesssim\delta^{-\nu}.
\]
Here we used $h^{-a}\min(h,2/Q)\lesssim Q^{-(1-a)}$ and $b(1-\nu)\le1-a$. In these covering expressions the two-argument $N(\cdot,\cdot)$ denotes a covering number, as in Problem 5.1.

If $W\le\delta<Q^{-b}$, each string needs at most one interval and $I$ meets at most $C(1+\min(Q^{b-1},hQ^b))$ strings. Therefore
\[
 h^{-a}N(T_N\cap I,\delta)
 \lesssim\delta^{-a}+Q^{b-1+a}\lesssim\delta^{-\nu}.
\]
The bound for the second term follows by maximizing $h^{-a}\min(Q^{b-1},hQ^b)$ at $h=Q^{-1}$ and using $b-1+a\le b\nu$.

For $\delta<W$, let $\delta_*=\max(\delta,Q^{-A})$. If $h<Q^{-b}$ at most two strings meet $I$, and each needs $\lesssim1+\min(h,W)/\delta_*$ intervals, using the point count below the grid spacing. For $h\ge Q^{-b}$ the count of strings is $\lesssim\min(Q^{b-1},hQ^b)$ and each needs $\lesssim W/\delta_*$ intervals. Thus, respectively, the weighted counts are bounded by
\[
 C\left(\delta^{-a}+\frac{Q^{-(b+4)(1-a)}}{\delta_*}\right),
 \qquad C\frac{Q^{b-1+a}W}{\delta_*}=C\frac{Q^{-(5-a)}}{\delta_*}.
\]
Since $(b+4)(1-a)\ge5-a$ and $Q^{-(5-a)}\le \delta_*^{1-\nu}$, both bounds are $O(\delta^{-\nu})$.

There are only $O(\log(2/\delta))$ stages with $Q\le 2/\delta$. All remaining stages, together with $1$, fit in one interval of length $\delta$. Subadditivity of covering numbers therefore gives $\nu_E^\sharp(a)\le\nu$. For the reverse inequality take $\delta=Q^{-A}$ and $I=[1,1+2/Q]$. A length-$\delta$ interval contains at most two points of $T_N$, giving a weighted count $\gtrsim Q^{A-5+a}$. Taking the upper limit proves equality.

\subsection*{Constructing Euclidean test functions}

Choose $\rho>0$ with $\phi(\rho)\ne0$ and put
\[
 R=\rho N,\qquad H=(4\pi R Q^b)^{1/2},\qquad
 \xi_{\mathbf l}=(R,H\mathbf l),\qquad
 \mathbf l\in\{1,\ldots,L\}^n .
\]
Let $\chi$ be a fixed Schwartz function with nonnegative smooth Fourier transform supported in $|\eta|\le c_0$, normalized by $\chi(0)=1$. Take $c_0$ sufficiently small, independently of $Q$. Define
\[
 f_N(x)=\chi(x)e^{iRx_1}\prod_{j=1}^n S_{\theta_Q}(Hx_{j+1})
       =\chi(x)\sum_{\mathbf l}
          e^{ix\cdot\xi_{\mathbf l}-2\pi i\theta_Q|\mathbf l|^2}.
 \tag{S5}\label{eq:8.1:S5}
\]
For every $2\le r\le4$,
\[
 \|f_N\|_r^r\lesssim_r L^{nr/2}. \tag{S6}\label{eq:8.1:S6}
\]
Indeed by \eqnlink{8.1:S3} and H\"older the normalized $r$-moment of each periodic sum is $\lesssim L^{r/2}$. Its $r$-th power after dilation by $H$ has integral $\lesssim L^{r/2}$ over any unit interval, since at most $H/(2\pi)+2$ periods suffice and $H\ge1$. Integrate the product over unit cubes, using the supremum of $|\chi|^r$ on each cube. These suprema are summable by rapid decrease.

The annular cutoff and wave evolution do not destroy the constructive interference. Taylor's formula gives, uniformly in the chosen indices,
\[
 |\xi_{\mathbf l}|=R+2\pi Q^b|\mathbf l|^2+
 O_{d,\rho}\left(Q^{2b+8-A}\right).
 \tag{S7}\label{eq:8.1:S7}
\]
In fact the quadratic term is $H^2|\mathbf l|^2/(2R)$, and the remainder is bounded by $CH^4|\mathbf l|^4/R^3$. By \eqnlink{8.1:S1} it tends to zero. For $t$ in \eqnlink{8.1:S4} the quadratic phase left after subtracting the initial phase is, modulo $2\pi$,
\[
 2\pi(t Q^b-\theta_Q)|\mathbf l|^2
 \equiv 2\pi k Q^b|\mathbf l|^2/N \pmod{2\pi}.
\]
Its displayed representative has absolute value at most $2\pi cn$ because $|\mathbf l|^2\le n Q^4$. On the set
\[
 X_Q=\{x\in[-1,1]^d:
 \operatorname{dist}(Hx_j,2\pi\mathbb Z)\le c/L\quad (2\le j\le d)\},
\]
the transverse spatial phase is also within $nc$ of $2\pi\mathbb Z$. Each transverse interval contains a constant times $H$ complete periods for large $Q$, so $|X_Q|\gtrsim L^{-n}$.

For completeness, after factoring $e^{ix\cdot\xi_{\mathbf l}+it|\xi_{\mathbf l}|}$ out of the evolution of the corresponding modulated bump, its remaining factor is
\[
 (2\pi)^{-d}\int e^{ix\cdot\eta+it(|\xi_{\mathbf l}+\eta|-|\xi_{\mathbf l}|)}
 \phi(|\xi_{\mathbf l}+\eta|/N)\widehat\chi(\eta)\,d\eta .
\]
For $x\in[-1,1]^d$ and $t\in[1,2]$ the phase in this integral has magnitude at most $(\sqrt d+2)c_0$. The multiplier tends uniformly to $\phi(\rho)$ since $H^2|\mathbf l|^2/R^2=O(Q^{b+4-A})$ and $|\eta|\le c_0$. Since $(2\pi)^{-d}\widehat\chi(\eta)\,d\eta$ is a probability measure, the factor differs from $\phi(\rho)$ by at most $|\phi(\rho)|/10$ for small $c_0$ and then large $Q$. After dividing the full sum by $e^{iR(x_1+t)}\phi(\rho)$, each term on $X_Q$ has real part at least $1/2$ by \eqnlink{8.1:S7} and the two phase estimates. Thus for every finite $r\ge1$ and every $t\in T_N$,
\[
 \|U_tP_N f_N\|_r^r\gtrsim_r L^{n(r-1)} .
 \tag{S8}\label{eq:8.1:S8}
\]

\paragraph{Contradiction.} Since $p\le4$, divide the sum of \eqnlink{8.1:S8} at $r=p$ by \eqnlink{8.1:S6}. The result is bounded below by
\[
 Q^{A-5}L^{n(p/2-1)}=Q^{A-5+2a},
\]
which proves \eqnlink{8.1:S2}. The Fourier support of $f_N$ lies in $\rho N/2\le|\xi|\le 2\rho N$ for large $Q$. Hence $\|f_N\|_{L_s^p}\lesssim_s N^s\|f_N\|_p$. Indeed after multiplication by a fixed enlarged annular cutoff in $\xi/N$, the symbol $N^{-s}(1+|\xi|^2)^{s/2}$ has uniformly bounded smooth seminorms in $\xi/N$, so its kernel is uniformly integrable by integration by parts. Choose
\[
 ps=1-\frac{5-a}{A}+\frac{a}{2A}.
\]
Then $s>\kappa_E(p)$, yet \eqnlink{8.1:S2} exceeds the proposed upper bound for the $p$-th powers by a factor growing at least as $N^{a/(2A)}$. This disproves \hyperlink{cite.RSsurvey}{(8.2)}.

\par\Needspace{300pt}
\paragraph{The other diagonal exponents.} At $p=2$ use Plancherel. For any $1/N$-separated subset $T$ of $E$, the smooth annular cutoff gives
\[
 \sum_{t\in T}\|U_t P_N f\|_2^2=\#T\|P_N f\|_2^2
 \lesssim_{\varepsilon,s}N^{\beta+\varepsilon-2s}\|f\|_{L_s^2}^2.
\]
Indeed $\#T\le 2N(E,1/N)\lesssim_\varepsilon N^{\beta+\varepsilon}$. This proves the assertion for $s>\beta/2$.

For $2d/(d-1)\le p<\infty$ we use the full-interval estimate in the
October 2026 preprint \cite[Theorem~1.1]{OAIwave26}. In this range, for $\varepsilon>0$,
\[
 \|e^{-it|D|}g\|_{L^p(\mathbb R^d\times[1,2])}
 \lesssim_\varepsilon\|g\|_{L^p_{(d-1)/2-d/p+\varepsilon}} .
\]
Conjugation gives the other sign. Here is the sampling argument. For $F(t)=U_tP_N f(x)$ take disjoint intervals $[t_i-1/(2N),t_i+1/(2N)]\cap[1,2]$ at the separated sample points, ignoring common endpoints. The fundamental theorem of calculus, averaged over starting points of each interval, and H\"older give
\[
 \sum_i |F(t_i)|^p\lesssim_p
 N\int_1^2\big(|F(t)|^p+|N^{-1}\partial_t F(t)|^p\big)\,dt .
\]
Apply the cited estimate to $P_N f$ and $iN^{-1}|D|P_N f$. By the same smooth annular kernel bound, their Sobolev norms of order $(d-1)/2-d/p+\varepsilon$ are $\lesssim N^{(d-1)/2-d/p+\varepsilon-s}\|f\|_{L^p_s}$. Taking the $p$-th root gives the required bound because $\nu_E^\sharp(a)=a$ when $a\ge1$, so $\kappa_E(p)=(d-1)(1/2-1/p)$. Take $\varepsilon<s-\kappa_E(p)$. The counterexamples above use no result from this preprint. \hfill$\square$

\problem{8.3}{Off-diagonal fractal local smoothing}

\paragraph{Background.}
For the full interval the predicted powers agree with the
$L^p$--$L^q$ local smoothing conjecture of Beltran and
Saari~\cite[Conjecture~1.1]{BS22} after accounting for the time mesh.
Beltran, Roos, Rutar and Seeger proposed the extension to general time
sets and proved the $p=2$ case~\cite[Theorem~1.5 and Conjecture~1.6]{BRRS25}.
Under a uniform Assouad covering bound, Lee, Roncal, Zhang and Zhao
obtained further estimates~\cite[Theorem~1.4]{LRZZ25}. We vary both
exponents in the example of \hyperref[sec:8.1]{Problem 8.1} while keeping
the argument of $\nu_E^\sharp$ fixed.

\begin{originalproblem}
In the notation of \hyperref[sec:8.1]{Problem~8.1}, let $E\subset[1,2]$ be nonempty. The conjecture asserts that for every $N=2^j$, $j\ge1$, and every $1/N$-separated set $T\subset E$ one has
\[
 \left(\sum_{t\in T}\|U_tP_N f\|_q^q\right)^{1/q}
 \lesssim_{E,p,q,s} N^s\|f\|_p,\qquad 1<p\le q<\infty,\quad q>p',
\]
whenever
\[
 s>s_E(p,q)=\frac{d+1}{2}\left(\frac1p-\frac1q\right)
 +\frac1q\nu_E^\sharp\!\left(\frac{q(d-1)}2
 \left(1-\frac1p-\frac1q\right)\right).
\]
\end{originalproblem}

\begin{theorem}
In every dimension $d\ge2$ there exist $2<p<q<\infty$, a countable compact $E\subset[1,2]$ and $s>s_E(p,q)$ for which the estimate fails. It holds for every nonempty $E\subset[1,2]$ if $1<p\le2$ and $p'<q<\infty$.
\end{theorem}

\paragraph{Counterexample with distinct exponents.}
Fix $0<a<1$, $n=d-1$ and $p_0=2+2a/n$. Use \eqnlink{8.1:S1}--\eqnlink{8.1:S5} for $p_0$ from Problem 8.1, including the same $E$, separated times and test functions. Now choose
\[
 0<\sigma<\frac{a}{A(d+1)},\qquad
 q=p_0+\sigma,\qquad p=\frac{q}{1+\sigma}.
\]
Then $2<p<p_0\le4$ since $\sigma<2a/n$, and $q>p>p'$. The key point is that the argument of the Legendre--Assouad function stays fixed. Indeed
\[
 \frac{q(d-1)}2\left(1-\frac1p-\frac1q\right)
 =\frac n2(q-q/p-1)=a,\qquad q/p-1=\sigma .
\]
\par\Needspace{290pt}
Thus the proposed threshold satisfies
\[
 q\,s_E(p,q)=\frac{d+1}{2}\sigma+1-\frac{5-a}{A}.
\]
Use \eqnlink{8.1:S8} with exponent $q$ and \eqnlink{8.1:S6} with exponent $p$, raising the latter to the power $q/p$. We obtain
\[
 \frac{\displaystyle\sum_{t\in T_N}\|U_tP_N f_N\|_q^q}{\|f_N\|_p^q}
 \gtrsim Q^{A-5}L^{n(q/2-1)}
 =N^{1-(5-2a-n\sigma)/A}.
\]
The difference between this power and $q\,s_E(p,q)$ is
\[
 \frac{a+n\sigma}{A}-\frac{d+1}{2}\sigma>\frac{a}{2A}.
\]
Consequently $s=s_E(p,q)+a/(2Aq)$ satisfies the strict hypothesis of Conjecture 8.3 and violates its conclusion for arbitrarily large $j$.

\paragraph{The range $1<p\le2$.}
Suppose $q>p'$ is finite. Put
\[
 \alpha=\frac{q(d-1)}2\left(1-\frac1p-\frac1q\right),\qquad
 \eta=\frac{s-s_E(p,q)}{2}>0 .
\]
The definition of the limsup gives
$L_{1/N}(E,\alpha)\le C_{E,\alpha,\eta}N^{\nu_E^\sharp(\alpha)+q\eta}$
for all $N\ge2$, after increasing the constant at the bounded scales.
By estimate \eqnlink{5.1:W} in the proof of \hyperref[sec:5.1]{Theorem~5.1},
\[
 \left(\sum_{t\in T}\|U_t P_N f\|_q^q\right)^{1/q}
 \lesssim (1+\log N)^{1/2}
 N^{(d+1)(1/p-1/q)/2} L_{1/N}(E,\alpha)^{1/q}\|f\|_p .
\]
Since $(1+\log N)^{1/2}\lesssim_\eta N^\eta$, the exponent on the
right is at most $s_E(p,q)+2\eta=s$, as required.
The planar maximal estimate for $p>2$ used only one
witnessing radius at each centre. In the example above, the sum gains
a contribution from many different times at the same points. \hfill$\square$

\clearpage
\renewcommand{\running}{Bibliography}
\phantomsection\label{sec:biblio}\pdfbookmark[1]{Bibliography}{biblio}
\begingroup
\renewcommand{\refname}{\sffamily\color{ink}\fontsize{20}{23}\selectfont Bibliography}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{doi:\nolinkurl{#1}}}}
\urlstyle{same}
\small
\linespread{1.08}\selectfont
\raggedright

\endgroup

\end{document}